\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=1in,bottom=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amsfonts,amssymb}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{172735}
\definecolor{teal}{HTML}{12565C}
\definecolor{subtle}{HTML}{435566}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\fancypagestyle{start}{\fancyhead{}}
\newcommand{\R}{\mathbb{R}}\newcommand{\Z}{\mathbb{Z}}\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}\newcommand{\Prob}{\mathbb{P}}\newcommand{\1}{\mathbf{1}}
\newtheoremstyle{main}{7pt}{7pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.55em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{result}[theorem]{Theorem}
\newtheorem{supplement}[theorem]{Theorem}
\allowdisplaybreaks[1]
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}

\usepackage{booktabs,tabularx,array,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode,colorlinks=true,allcolors=teal,bookmarksnumbered=true,
 bookmarksdepth=2,bookmarksopen=false,pdfauthor={Thomas Coverdale},
 pdftitle={Infinitely many programmable first-order phase transitions and universal latent heat records in a planar magnet},
 pdfsubject={Equilibrium statistical mechanics and computation}]{hyperref}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\paperpart}[2]{\par\clearpage\pdfbookmark[0]{#2}{part#1}\noindent
  {\sffamily\small\bfseries\color{teal}#1\quad\MakeUppercase{#2}\par}\smallskip}
\newcommand{\leanhash}{0fef100207b3a51a3184f2c27ded93e254b6f1f8300718a2386276af07108ebd}
\newcommand*{\LeanReleaseURL}{https://github.com/thomasrcoverdale-debug/Physics-Lean/releases/download/thermal-records-v1.0.0/Thermal-Records-Lean.zip}
\newcommand{\leanfile}{\href{\LeanReleaseURL}{\texttt{Thermal-Records-Lean.zip}}}
\begin{document}
\pdfbookmark[0]{Infinitely many programmable first-order phase transitions and universal latent heat records in a planar magnet}{opening}
\thispagestyle{start}
\begin{center}
{\color{ink}\resizebox{.966\linewidth}{!}{%
\begin{tabular}{@{}c@{}}
\fontsize{21}{25}\selectfont\bfseries Infinitely many programmable first-order phase transitions\\[4pt]
\fontsize{21}{25}\selectfont\bfseries and universal latent heat records in a planar magnet
\end{tabular}}\par}
\medskip
{\large Thomas Coverdale\par}
\smallskip
{\small\href{mailto:thomasrcoverdale@gmail.com}{thomasrcoverdale@gmail.com}\enspace\textcolor{subtle}{$\cdot$\enspace 26 December 2026}}
\end{center}

\begin{abstract}
We construct a finite-state classical magnet on the square lattice
that undergoes infinitely many first-order phase transitions at zero
field as it cools toward zero temperature. The interaction is
translation invariant, with finite integer nearest-neighbor energies.
At each sufficiently late transition the magnetization reverses,
with jump magnitude tending to its full range of two.

For any sign sequence computable in polynomial time on unary input,
we construct one interaction with exactly one transition per sign
change and no others at sufficiently low temperatures. We give sharp
asymptotics for their locations and latent heats. Deciding from the
two bond tables whether transitions recur at arbitrarily low positive
temperatures is $\Pi^0_2$-hard and hence undecidable.

One fixed magnet has a universal latent heat record. In each adjacent
pair of equal inverse-temperature intervals, record the first
interval's share of their combined latent heat. For every grid origin
and spacing, every two-sided sequence in $[0,1]$ is a limit of
translates. On rational grids every stationary law occurs as a
subsequential empirical limit. We characterize joint records for jumps
and squared jumps and recover the limit sets from finite squares.

Raising one bond cost by one ends all sufficiently late jumps.
In separate families the thresholds for following the program and
for magnetic locking can each fail to be limit-computable.
\end{abstract}

\section*{Which transitions can a magnet undergo?}
At zero field the latent heat per site is $j(\beta)=P'_+(\beta,0)-P'_-(\beta,0)$.
For any polynomial-time unary sign program $s_n$, Theorem~\ref{eq:thmA} gives
a fixed interaction satisfying, for all large $n$,
\[
 \boxed{\displaystyle
 \#\{\beta:\ |e^\beta-n|\le\tfrac12,\ j(\beta)>0\}
       =\mathbf 1_{\{s_{n-1}\ne s_n\}}.}
\]
The magnetization goes from near $s_{n-1}$ to near $s_n$ at the
crossing. Taking $s_n=(-1)^n$ gives a transition in every late interval.
Theorem~\ref{app:recur} maps a machine to a magnet with transitions
arbitrarily close to zero temperature exactly when the machine runs forever on input zero.

\paragraph{One magnet for all records (Theorems~\ref{scan:main}--\ref{scan:joint}).}
Fix $B_i=B_0+i\Delta$, where $B_0\in\R$ and $\Delta>0$. For late $i$ put
\[
 H_1(B_i)=\sum_{B_i\le\beta<B_{i+1}}j(\beta),\qquad
 D_1(B_i)=\frac{H_1(B_i)}{H_1(B_i)+H_1(B_{i+1})}\quad (0/0:=0).
\]
For every $x\in[0,1]^\Z$ there are $i_m\uparrow\infty$ such that
$D_1(B_{i_m+b})\to x_b$ on each finite set of offsets, with both heat
sums eventually positive. The same magnet works for every grid and,
separately, for every positive integer power of $j$.

\vfill
\noindent\rule{.4\linewidth}{.4pt}\par\nobreak
\begingroup\footnotesize\noindent\textsc{Formal verification.}\enspace
\leanfile\ covers 24 result groups. The audit of 1,740 modules and
28,382 declarations found only \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. See \hyperref[lean:guide]{Section S4}.\par
\noindent{\sffamily\scriptsize\color{subtle}SHA-256}\quad{\ttfamily\footnotesize\leanhash}\par\smallskip
\noindent\textsc{AI use declaration.}\enspace
Thomas Coverdale directed the research through prompts. OpenAI's ChatGPT and Codex developed the mathematics, wrote the proofs and manuscript, produced the Lean formalization and reviewed the arguments and references. The author makes no claim of independent verification of the proofs or citations.\par\endgroup
\clearpage
\pdfbookmark[1]{From a sign program to a phase transition}{background}
\markboth{Introduction}{}
\section*{From a sign program to a phase transition}

Rare marks in a lattice row let a finite controller estimate $e^\beta$
and select a sign. This weak preference shifts the coexistence field
of a ferromagnet. When that field crosses zero, the phases exchange
stability. The difficulty is to prove that the pressure has a corner
even though every computational error has finite energy.

\paragraph{Why the jump is genuine.}
A smooth function can approximate a corner arbitrarily well.
Section~\ref{mach:root} controls errors in the sign estimate and its
derivative. Section~\ref{poly:reduction} eliminates the hidden variables
while retaining correlations between overlapping computations. The
resulting interaction decays more slowly as the magnet cools.
Section~\ref{phase:section} controls the two competing phases at this
changing decay rate. Oppositely pinned states bound the pressure
secants on the two sides of the crossing, forcing distinct one-sided
slopes \eqref{phase:jump}.

\paragraph{What the record measures.}
In the fixed magnet of Section~\ref{sec:scans}, along switching cells,
\[
 \beta_n=\log n+O(n^{-3/2}),\qquad
 j(\beta_n)\sim R(1/2)\,n^{-260042.5},
\]
where $R(1/2)>0$ is defined in \eqref{act:cal}. The magnetic jump tends
to two while the latent heat vanishes. Universality concerns fractions
of diminishing amounts. Theorem~\ref{pr:main} recovers the limit sets
from finite squares of side $n^{400000}$. This sufficient bound gives
no practical measurement scale. Raising $\Gamma_-$ from $260044$ to
$260045$ locks the magnetization positive and ends both kinds of jump
(Theorem~\ref{scan:collapse}).

\paragraph{Other mechanisms for repeated transitions.}
Van Enter and Shlosman~\cite[Theorem~2]{VS} proved infinitely many
first-order transitions for continuous spins with nested wells.
Rufino et al.~\cite{RNCM} report infinitely many first-order thermal transitions
in a kagome Ising antiferromagnet with infinite first- and third-neighbor
couplings. They report that when these couplings are finite and the
second-neighbor coupling is sufficiently small, the first transitions
become sharp crossovers. In our square-lattice model all
energies are finite and the positive slope jumps persist.
Marcoux et al.~\cite{Marcoux} simulated successive ordering in
limit-periodic tilings. Planar nonselection at zero temperature
\cite{B,CS} and the characterization of ground-state sets under
uniform chaos~\cite{G} concern limiting states. Nonselection alone
does not determine the number or size of thermal jumps.

\paragraph{Prescribing jump data.}
Kucherenko, Quas and Wolf~\cite{KQW} prescribe transition locations
for continuous potentials on a symbolic shift. Kucherenko and
Quas~\cite[preprint, Theorem~1 and Corollary~18]{KQ} also allow
control of jump sizes. For $\beta_j>\alpha>0$, $a_j>0$ with
$\sum_j\beta_j a_j<\infty$, set $F(t)=\sum_j a_j(\beta_j-t)_+$ for
$t>\alpha$. This convex Lipschitz function has slope jump
$\sum_{\beta_j=t}a_j$ by dominated convergence. Supporting-line
intercepts lie between $\sum_{\beta_j>t}\beta_j a_j$ and
$\sum_{\beta_j\ge t}\beta_j a_j$. Corollary~18 therefore realizes $F$
as the pressure of a continuous potential on a finite-alphabet full
shift. Our balanced example satisfies the summability condition since
$\sum_n n^{-260042.5}\log n<\infty$. The extra
requirement here is to realize the jumps and reversals together with
fixed integer nearest-neighbor energies.

\paragraph{One fixed interaction.}
Universal Hamiltonian simulation~\cite{KC} varies the size and a
parameter. Here the observer moves along one equilibrium curve.
The empirical result has a symbolic precedent in maximal
oscillation~\cite{Sig}. A different question asks whether a given
interaction has transitions at arbitrarily low positive temperatures.
Theorem~\ref{app:recur} proves that this problem is $\Pi^0_2$-hard.

\clearpage

\pdfbookmark[1]{Controllers, notation and row update}{notation}
\markboth{Notation and construction}{}
\section*{Which quantities are fixed?}
\noindent
\begin{tabularx}{\linewidth}{@{}p{.22\linewidth}X@{}}
\toprule
\textbf{Results}&\textbf{Controller and parameters}\\
\midrule
\ref{eq:thmA}--\ref{eq:thmC}, Appendix~\ref{ro:field}&
The private-string construction compiles a program before the energy
scales are set. The law in \ref{eq:thmB} or the target mean in
\ref{eq:thmC} may change the program.\\[3pt]
\ref{act:sharp}--\ref{act:power}&
Two bond constructions. The universal guarantee quantifies over all
programs within the cap.\\[3pt]
\ref{scan:main}--\ref{pr:main}&
One balanced program. At the critical table only the observation
changes. The cost experiment varies $\Gamma_-$ alone.\\[3pt]
\ref{inv:joint}, \ref{inv:indexed}&
The first uses a target-dependent program at common costs. The second
uses a separate fixed private-string table and indexed windows.\\[3pt]
\ref{spec:realize}, \ref{env:scalar}--\ref{env:effective}&
One program realizes biased histories and all designated marked
samples. Its costs agree with the balanced example.\\[3pt]
\ref{sp:endpoint}--\ref{ext:main}&
A fixed program defines two endpoints as the preferred-cost gap varies.
The realizing programs depend on the desired endpoints.\\
\bottomrule
\end{tabularx}

\subsection*{One update of the hidden row}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 box/.style={draw=teal!70,fill=teal!4,rounded corners=2pt,inner sep=5pt,align=center,font=\small},
 arr/.style={->,thick,teal!85!black},lbl/.style={font=\footnotesize,align=center,text=subtle}]
 \node[box] (a) at (-4.3,0) {letter $i-1$};
 \node[box] (b) at (0,0) {letter $i$};
 \node[box] (c) at (4.3,0) {letter $i+1$};
 \node[box] (p) at (0,1.15) {local rule at $i$};
 \node[box] (q) at (0,2.4) {new delimiter, data and tape at $i$};
 \draw[arr] (a.north) |- node[lbl,pos=.72,above]{left copy} (p.west);
 \draw[arr] (c.north) |- node[lbl,pos=.72,above]{right copy} (p.east);
 \draw[arr] (b.north) -- (p.south);
 \draw[arr] (p.north) -- (q.south);
 \node[lbl,anchor=east] (r) at (-2.9,2.4) {reset at a\\delimiter};
 \draw[arr] (r.south) -- (p.north west);
 \node[lbl,anchor=west] at (3.45,2.4) {upper row};
 \node[lbl,anchor=west] at (5.28,0) {lower row};
\end{tikzpicture}
\end{center}
\noindent
The displayed inputs are reduced letters. Each proposed copy is
a local variable charged for disagreement across a horizontal bond.
The vertical bond checks the proposed update. Errors have finite
cost. Section~\ref{mach:root} gives the complete rule, including
malformed inputs.

\subsection*{Notation}
\noindent\begin{tabularx}{\linewidth}{@{}lX@{}}
$\beta,h,P$ & Inverse temperature, dimensionless spin source, pressure per site.\\
$r,X,M,D$ & $e^{a\beta},\,e^{-b\beta},\,b/a,\,(M-1)/2$. Cell $n$ has $|r-n|\le1/2$.\\
$S_n,\mathsf M$ & Square sides for the pressure test in Section~\ref{sec:pressure} and the spin test in Appendix~\ref{ro:field}.\\
$H,s_n,g,g_0$ & Cap exponent, target sign, reference and frozen display means.\\
$\delta,\delta_c$ & Preferred-cost gap in units of $a$ and its universal threshold $2(M-H)$.\\
$L,\ell,B_i$ & Heat exponent, moment order and inverse-temperature grid point.\\
$H_\ell(B_i),D_\ell(B_i)$ & Sum of jump powers and fraction for adjacent bins. The index $i$ locates the bin.\\
$U_\ell,V_\ell$ & Normalized future tail and normalized bin mass in Section~\ref{sec:scans}.\\
\end{tabularx}

\paragraph{A constraint on joint records (Theorem~\ref{scan:joint}).}
Each of $D_1$ and $D_2$ separately realizes every two-sided sequence
in $[0,1]$ as a limit of translates. In a joint limit they cannot agree
at two consecutive interior values. Equation~\eqref{scan:pair} gives
the exact test.\par
\medskip\noindent{\small\textbf{Proofs and verification.}
The technical supplement begins on p.~\pageref{supp:start}.
The \hyperref[lean:guide]{Lean guide} links the numbered results to
their proofs, including the reduction from a program to two integer
bond tables in Theorem~\ref{app:recur}.\par}

\paperpart{I}{Construction and thermal records}
\section{Programming equilibrium transitions}\label{eq:equilibrium}

The mechanism uses two statistics of a random interval in a row of the
lattice. Its length sets the precision of a measurement. The fraction of
marked sites in it estimates the inverse of \(1+e^{a\beta}\). A finite
local rule converts this estimate into a sign. A ferromagnet amplifies the
small preference for that sign into a jump of nearly two in the
magnetization. The derivative of this small
preference sets the scale of the energy discontinuity.

\subsection{Individual transitions}

Consider a full shift on \(\mathbb Z^2\) with a finite alphabet, a spin
coordinate \(\sigma=\pm1\), and three integer tables giving the site,
rightward and upward bond energies. Write \(\mathcal H_\Lambda\) for
their sum in a square with free boundary. With dimensionless probe \(h\),
the pressure is
\[
 P(\beta,h)=\lim_{\Lambda\uparrow\mathbb Z^2}
 \frac{1}{|\Lambda|}\log\sum_{\xi\in\mathcal A^\Lambda}
 \exp\!\left(-\beta\mathcal H_\Lambda(\xi)+h\sum_{i\in\Lambda}\sigma_i\right).
\]
Periodic boundaries give the same limit. At \(h=0\), let
\(\Delta_h P\) and \(\Delta_\beta P\) denote right derivative minus left
derivative. The latter is the energy density drop. Let
\(m(\beta)=\partial_hP(\beta,0)\) where defined.

\begin{theorem}[Individual transitions]\label{eq:thmA}
Let a deterministic finite controller on a single one-sided tape return \(s_j\in\{-1,1\}\)
on unary input \(j\ge0\) within \(C(1+j)^p\) steps, with \(C,p\) positive
integers. There is a finite alphabet and a family of tables as above,
fixed up to the integer scales \(a,b\). One may take \(H=2p\) and any
\(a\ge1\), \(b>a\max\{3,H\}\), including arbitrarily large \(b\) coprime
to \(a\). Set
\[
 r=e^{a\beta},\quad M=b/a,\quad X=e^{-b\beta}=r^{-M},\quad
 D=(M-1)/2,\quad A=10000M-D,\quad K=10^6 b\beta .
\]
In every sufficiently late cell \(n-\tfrac12\le r\le n+\tfrac12\)
there is exactly one simultaneous thermal and magnetic jump if
\(s_{n-1}\ne s_n\), and neither jump otherwise. Along switching cells,
\begin{equation}\label{eq:jumps}
 \beta_n=\frac{\log n}{a}+o(n^{-D}),\qquad
 \Delta_hP(\beta_n,0)=2-o(1),\qquad
 n^A\Delta_\beta P(\beta_n,0)\longrightarrow\frac{3a}{\sqrt2}.
\end{equation}
Every fixed magnetic threshold \(0\le\tau<2\) detects all sufficiently
late jumps. Elsewhere on the cold tail the pressure is differentiable
in \(\beta\) and \(C^2\) in \(h\) near zero, with
\(\partial_h^2P(\beta,0)>0\). The magnetization differs by at most
\(2e^{-3K}\) from \(s_{n-1}\) before the crossing and \(s_n\) after it,
or from the common sign throughout a nonswitching cell. In particular
the sign at \(r=n+\tfrac12\) is \(s_n\).
\end{theorem}

\paragraph{The finite tables.}
A reduced letter consists of a delimiter bit, a data bit and a tape cell.
The full letter adds the spin, two proposed copies of the left and right
reduced letters, three private bits and a string of \(10001\) private
bits. Both bond tables include \(-J\sigma_i\sigma_j\), \(J=10^6b\).
The horizontal bond charges \(100b\) for each incorrect copy
across it.

For a lower bit \(u\), upper bit \(v\) and private lower bit \(i\),
the vertical charge is
\[
 B_d(u,v,i)={\bf1}_{u\ne v}\bigl(100b+d(1-u)\bigr)+i(100b+du).
\]
Use \(d=b\) for the delimiter and \(d=a\) for the data. The third
private bit \(z\) costs \(10bz\) and requests a reset. The upper tape
cell costs \(100b\) if it disagrees with the deterministic update from
the lower reduced letter, its two copies and \(z\), and zero otherwise.
These rules specify finite costs even on malformed tapes.

For the site charge let \(G=\pm1\) be the displayed sign, with default $-1$ during work. Charge \(b\) per one in the private string, with
one exception. Reserve the first bit and use the other \(10000\) bits as
gates. If the gates are all ones, charge the distinguished bit \(b{\bf1}_{\sigma\ne G}\) regardless of its value.
Summing the string gives
\[
 (1+X)^{10001}(1+\varepsilon\sigma G),\qquad
 \varepsilon=\left(\frac{X}{1+X}\right)^{10000}\frac{1-X}{1+X}.
\]
Thus the entire temperature dependence comes from fixed integer energies.

\paragraph{The computation in a row.}
First omit the factor \(1+\varepsilon\sigma G\). Summation over the
private bits gives a normalized update from one row to the next, up to
spin-independent scalars. For the bit with charge \(B_d\), the odds of
a flip from zero are \(X^{100}e^{-d\beta}\) and from one are \(X^{100}\).
The two independent stationary rows of bits have densities
\[
 p_0=\frac{X(1+X^{100})}{1+X+2X^{101}},\qquad
 q=\frac{y(1+X^{100})}{1+y+2yX^{100}},\qquad y=r^{-1}.
\]
A delimiter starts a segment ending just before the next delimiter.
Only its left endpoint reads a reset. With frozen binary tracks,
correct copies and faithful updates, a reset sweeps out arbitrary
earlier work. The delayed head counts the segment length $l$ and
the number $k$ of ones. Successive passes test $j^H\le l$ and
$(j+1)k\le l$. The resulting display is
\[
 F(l,k)=s_{\max\{j\in\N\mid j^H\le l,\ (j+1)k\le l\}} .
\]
Here $0\in\N$. For $k=0$ only the length cap is active. It bounds the
simulated run by $O(\sqrt l)$ for the stated $H$. Section~\ref{mach:table}
specifies the states, resolves competing moves and proves the uniform
$O(l^7)$ settling time for the radius-one rule.

\paragraph{Proof of Theorem~\ref{eq:thmA}. Reduction to a spin system.}
Let \(g\) be the stationary display mean without feedback. A site samples
the length of its segment with the size bias
\[
 \Pr(\mathsf N=l)=l p_0^2(1-p_0)^{l-1},\qquad
 k\mid \mathsf N=l\sim{\rm Bin}(l,q),\qquad g_0=\mathbb E F(\mathsf N,k).
\]
Two estimates connect this calculation to the equilibrium pressure.
First, \(|g-g_0|+|g'-g_0'|=O(X^2)\). Second, up to a differentiable
field-independent scalar, the pressure is that of the log weight
\begin{equation}\label{eq:weak}
 K\sum_{\langle i,j\rangle}\sigma_i\sigma_j+
 (h+f)\sum_i\sigma_i+\sum_S\Psi_S(\sigma_S),\qquad f=\varepsilon g,
\end{equation}
where the finite supports satisfy
\[
 \sum_{S\ni0}e^{X^{101}\operatorname{diam}_1(S)/4}
 \bigl(\|\Psi_S\|_\infty+\|\partial_\beta\Psi_S\|_\infty\bigr)
 \le X^{17000}.
\]
Here and below estimates hold for all sufficiently large \(\beta\).

The two estimates have different proofs. For the first,
use common independent random updates, first to refresh the bits and
then to blank the tapes. In each block of height
$\lceil X^{-101}\rceil$, the last 100 short slabs have height
$\lceil X^{-11}\rceil$ each. Inspect only a local strip during these
slabs. One clean slab suffices. The repeated attempts give a
summable bound even after differentiation
(Sections~\ref{mach:coupling}--\ref{mach:sample}).

For the second estimate take the logarithm of
$\E\prod_i(1+\varepsilon\sigma_iG_i)$ in the reference process.
The first-order contribution is $f\sum_i\sigma_i$. Distinct marked
sites can query the same random updates. Group their intersecting
histories before taking the logarithm. The deletion estimate in
Section~\ref{poly:deletion} controls the remaining terms, including
repeated one-site supports. For comparison see the abstract convergence
criteria of Fern\'andez and Procacci~\cite{FP}. The proof here uses
its own estimates on the histories. The scalar in \eqref{eq:weak}
is given by \eqref{poly:pressure} with the spin bonds still included.

\paragraph{Location and slope.}
Put \(t=n^D(a\beta-\log n)\) and let \(\Phi\) be the standard normal
distribution function. Uniformly for bounded \(t\),
\begin{align*}
 W(t)&=\int_0^\infty u e^{-u}\Phi(t\sqrt u)\,du,&
 W'(t)&=\frac{3}{4\sqrt2}(1+t^2/2)^{-5/2},\\
 g&=s_{n-1}+(s_n-s_{n-1})W(t)+o(1),&
 \frac{g'}{a n^D}&=(s_n-s_{n-1})W'(t)+o(1).
\end{align*}
Indeed \(\mathsf N/n^M\) has limiting density \(u e^{-u}\). Conditional on
\(\mathsf N/n^M\) in a compact subset of \((0,\infty)\), the standardized
binomial cutoff for \(k\le \mathsf N/(n+1)\) tends to \(t\sqrt u\).
Indeed, with $l\sim un^M$ the standardized threshold is
\[
 \frac{\sqrt l(1/(n+1)-q)}{\sqrt{q(1-q)}}
 =\frac{\sqrt l(r-n)}{(n+1)\sqrt r}+o(1).
\]
The correction from the private-bit odds is $O(\sqrt{l/r}\,X^{100})$.
The Bernoulli normal approximation has error $O((lq(1-q))^{-1/2})$.
The next two cutoffs are at standardized distances of order
$n^{D-1}$ and the cap is inactive on these length intervals.
This proves the value limit uniformly for bounded $t$, by taking
convergent subsequences in $t$ and using the length limit.
For the derivative, differentiate the joint law. Its logarithmic derivative
is
\[
 2p_0'/p_0-(\mathsf N-1)p_0'/(1-p_0)+
 \frac{q'}{q(1-q)}(k-\mathsf N q).
\]
After division by \(a n^D\) the length term vanishes in mean square
and the binomial term tends in law to \(-\sqrt u\,Z\) conditionally,
with \(Z\) standard normal. Bounded second moments justify removing
the length cutoffs. Integration up to \(Z=t\sqrt u\) gives \(W'\).
Outside this central region, \(\mathbb E(1/\mathsf N)=p_0\) and Chebyshev's
inequality bound the probability of the wrong bin by
\(O(r^{3-M}/\operatorname{dist}(r,\mathbb Z)^2)+o(1)\), including the
vanishing cap error. Thus any zero of \(g+o(1)\) must lie in a
switching cell with \(t=o(1)\).

\paragraph{Coexistence and heat.}
A uniform pressure error cannot establish a jump. For example,
$\sqrt{u^2+\eta^2}$ is within $\eta$ of $|u|$ and smooth for
$\eta>0$. We therefore apply Proposition~\ref{phase:theorem} to
\eqref{eq:weak}. For comparison, see the finite-range contour
argument in~\cite[Chapter~7]{FV} and the long-range analyses
in~\cite{Zah,BZ}. Here the decay exponent tends to zero on cooling.
The boundary comparison compensates every term meeting the exterior
by subtracting its constant exterior value in proportion to the
exterior support. The proof controls moments of the support
diameter uniformly. It gives a
continuous coexistence field $h_*$, unique in $(-1,1)$, with
\[
 |h_*+f|\le X^{17000}+3e^{-3K}.
\]
At coexistence the two pinned trials have opposite magnetizations
within $2e^{-3K}$ of saturation. Away from it, the favored boundary
estimate holds on every domain with connected complement. Exponential comparison of pin
probabilities for the same exterior color on different domains, with
bounds on derivatives of finite log ratios, yields thermal
differentiability and two continuous field derivatives in this
model. At fixed $\beta$, condition on all microscopic letters on
one checkerboard color. The remaining letters are independent,
with spin variances uniformly positive on any compact field
interval. The resulting uniform strong convexity passes to the bulk
pressure. Hence the susceptibility is strictly positive.

Endpoint preferences force a zero of \(h_*\) in each switching cell.
Every such zero has \(t=o(1)\), so \(s_n f'=(2aW'(0)+o(1))n^{-A}\)
also holds between any two candidate zeros. At a first zero use the
trial pinned to \(s_n\) and at a second use the opposite trial.
The resulting lower and upper bounds on the same pressure secant
are incompatible. Their field contributions differ by
\((2-o(1))|f'|\), while the errors from defective bonds and weak
interactions are \(O(Je^{-3K}+X^{17000})\) uniformly up to fixed
factors because the endpoint separation tends to zero. At a single zero these pinned trials bound the thermal
jump from below. Free trials at the neighboring endpoints bound it
from above, with bond error \(O(JX^{16000})\) by comparison with the
uniform states. Taking the volume limit before shrinking the secants
gives \(\Delta_\beta P=(2+o(1))|f'|\). The common scalar cancels.
Since \(4W'(0)=3/\sqrt2\), this proves \eqref{eq:jumps}. Continuity of
\(h_*\) now gives the claimed order of the signs.\hfill\(\square\)

\subsection{Stationary laws along the temperature axis}

Throughout, a measurable Gibbs selection is a family of
translation-invariant zero-field Gibbs probabilities whose value on
each finite cylinder is measurable in $\beta$. We use the box formulation of the Gibbs condition. The marginal
on every square equals its finite-volume Gibbs distribution averaged
over exterior configurations sampled from the same probability measure.

\begin{theorem}[Word frequencies and equilibrium averages]\label{eq:thmB}
Let \(\nu\) be a stationary binary law for which \(\nu([v])\) is the
limit of rational approximants computable uniformly in the finite word
\(v\) and approximation index. No rate or ergodicity is required.
Put \(p_+=\nu(s_0=1)\) and \(\rho=\nu(s_0\ne s_1)\). One construction
in Theorem~\ref{eq:thmA} with \(H=4\) realizes the following limits for every
\(a\ge1\), \(b>4a\). Fix the table and take any
\(I_B=[B,B+w]\) with \(0<w=w(B)\le1\) and
\[
 \frac{w e^{aB}}{\log(B+2)}\longrightarrow\infty .
\]
Sample the signs of equilibrium magnetizations at
\(\beta=a^{-1}\log(n+\tfrac12)\) in \(I_B\). The frequency of each
consecutive word \(v\) tends to \(\nu([v])\). The number \(N(B,w)\)
of thermal jumps in \(I_B\) is eventually finite and equals the number
of magnetic jumps exceeding any fixed \(\tau\in(0,2)\). Moreover
\begin{equation}\label{eq:statistics}
 \frac{N(B,w)}{e^{a(B+w)}-e^{aB}}\longrightarrow\rho,\qquad
 e^{a(A-1)B}\sum_{\beta\ge B}|\Delta_\beta P(\beta,0)|
 \longrightarrow\frac{3a\rho}{\sqrt2(A-1)} .
\end{equation}
The series converges absolutely on the cold tail. Measurable selections
\(\mu_\beta\) of translation-invariant Gibbs states exist. For every
such selection and every finite cylinder event \(E\),
\begin{equation}\label{eq:microscopic}
 \frac1w\int_{I_B}\mu_\beta(E)\,d\beta
 \longrightarrow p_+\delta_{\omega_+}(E)+(1-p_+)\delta_{\omega_-}(E),
\end{equation}
where \(\omega_\pm\) are distinct constant ground configurations of the
full alphabet. In particular the window average of the spin tends to \(2p_+-1\).
\end{theorem}

\begin{proof}[Proof outline]
At stage \(l\) minimize
\(\sum_{k=1}^{m_l}4^{-k}\sum_{|v|=k}|\nu_w([v])-u_l(v)|\)
over nonempty cyclic words \(w\) of length at most
\(m_l=\lfloor\log_2(l+2)\rfloor\). Here \(\nu_w\) uses a uniform
cyclic starting point with repeated wrapping, and \(u_l\) is the clipped
rational estimate. As in the finite-word approximation of Avigad~\cite{A}, periodic laws approximate any stationary law on
finitely many words by concatenating long blocks in rational proportions.
The weighted tail beyond length \(k\) is at most \(2^{-k}\).
Thus the minimizers converge on all cylinders.

A tape program retains the last completed cycle while computing the
next one. On \(2^j\le n<2^{j+1}\) it repeats the available cycle,
whose period is at most \(\lfloor\log_2(j+2)\rfloor\). The completed
stage tends to infinity even for arbitrarily slow approximations.
This delay permits a quadratic unary time bound. In \([R,e^a R]\)
the loss from incomplete periods and word overlaps is
\(O(\log\log R)\). With \(R=e^{aB}\) the window hypothesis absorbs
this loss. Crossing positions in \(r\) differ from their integers
by \(o(1)\). Summation by parts with weights \(1/n\) and \(n^{-A}\)
therefore gives the spin average and \eqref{eq:statistics}, using
\(\sum_{n\le R}{\bf1}_{s_{n-1}\ne s_n}=\rho R+o(R)\) for the heat tail.

For \eqref{eq:microscopic} we need the actual Gibbs marginal.
Use the finite-volume entropy comparison of
Section~\ref{mach:entropy}. The conditional variation errors
telescope over a cone of depth $O(X^{-101})$ starting with the
same incoming law. The coupling then removes the incoming row.
Restrict first to a fixed relative interior of each interval
$[\log n/a,\log(n+1)/a]$. There the display and spin agree with
$s_n$ with probability tending to one. The two bits vanish locally,
the tape settles, and the correct copies and zero-cost private
labels are unique there. The resulting constant letters minimize
every local energy. The omitted end strips have relative length
$2\eta$ per full interval if we cut an $\eta$ fraction from
each end. At most two partial intervals contribute another
$O(e^{-aB}/w)=o(1)$ of the window. Let $\eta\downarrow0$ after
taking $B\to\infty$. Averaging the frequencies proves the assertion
for the full alphabet.
\end{proof}

\subsection{Which averaged responses are possible?}

Call a real limit-computable if a computable sequence of rationals
converges to it, with no required modulus. Allow a finite full shift in
any finite dimension, with a rational energy and a rational observable taking values in
\([-1,1]\) on a fixed finite cube, summed over translates. Couple \(h\)
to the observable. Assume \(m\) is measurable, \(|m|\le1\), and
\(m(\beta)=\partial_hP(\beta,0)\) almost everywhere on a cold tail.

\begin{theorem}[Range of the averages]\label{eq:thmC}
For each of the averages
\[
 U(B)=\int_B^{B+1}m(\beta)\,d\beta,\quad
 V(T)=\frac1T\int_0^T m(1/t)\,dt,\quad
 V_c(T)=\frac1{(1-c)T}\int_{cT}^T m(1/t)\,dt
\]
the possible limits as \(B\to\infty\) or \(T\downarrow0\) are exactly
the limit-computable reals in \([-1,1]\). This holds for every fixed
real \(0<c<1\). For each prescribed value, a single planar nearest-neighbor integer
table with a binary spin attains it simultaneously for all three means
and all such \(c\), for every measurable Gibbs selection of the planar table.
\end{theorem}

\begin{proof}[Proof outline]
For sufficiency use Theorem~\ref{eq:thmB} with \(p_+=(1+L)/2\) for target \(L\),
for instance with the mixture of the two constant words. The exceptional
crossings are countable on the cold tail. The identity
\(V(1/B)=B\int_B^\infty m(\beta)\beta^{-2}\,d\beta\)
transfers the unit mean limit to \(V\) by summation over unit intervals,
with weight variation costing \(O(B^{-1})\). The identity
\(V(T)=(1-c)V_c(T)+cV(cT)\) proves the band limit. Conversely,
iterating this identity shows that convergence of a single band implies
convergence of \(V\) to the same value.

For background on effective pressure approximation see Hedges and Pavlov~\cite{HP}. For necessity, \(F_j(h)=\int_j^{j+1}P(\beta,h)\,d\beta\) is computable
at rational fields. Tiling with finite boxes bounds discarded interactions
by a computable surface error, and the energy bound controls quadrature.
The field Lipschitz constant is one, so dominated convergence gives
\(F_j'(0)=U(j)\) for all sufficiently late integers \(j\).
Left and right secants at widths \(1/(n+1)\), with pressure errors at
most \(1/(n+1)^2\) included in the bounds, give collapsing rational
brackets. For output \(k\) search pairs \(r\ge k+1,n\) until all
\(r\le j<2r\) have bracket width below \(1/(j+1)\).
Some sufficiently late \(r\) works, so no cold cutoff is needed.
Writing \(q_j\) for the lower endpoints, \(q_r\) recovers a convergent
unit mean. For physical averages the rational number
\(2r\sum_{j=r}^{2r-1}q_j/(j+1)^2\) differs from \(V_{1/2}(1/r)\)
by at most \(4/r\) on sufficiently late blocks. It recovers the limit
whenever \(V\) or any one \(V_c\) converges. In particular the search
needs no numerical information about \(c\).
\end{proof}

\section{A sharp threshold for feedback through a bond}\label{act:section}

The first construction separates the computation from the feedback
by adding a long private string to each site. We now remove the string.
When a data bit changes along a vertical bond, a second excitation
can pay for that change. Its energy depends on the lower display and
spin. This creates a dependence between the feedback and later
computations. It also makes the relative energies of the two display
signs observable in the location and heat of a transition.

\subsection{Two finite tables}

Use the same compiled tape at an integer cap exponent $H>3$.
For a unary running time $C(1+j)^p$ it suffices to take
$H\ge 2\max(1,p)$. Let $a,b$ be positive integers with
$M=b/a>\max(25,H+3)$. Keep the Ising bonds, copies, reset,
delimiter and tape charges of Section~\ref{eq:equilibrium}. Remove the site interaction
and its private string. For the other bit, choose one of the two costs
in the following table by a binary index at the lower site.
\[
\begin{array}{c c | c c}
\text{lower data}&\text{upper data}&\text{first cost}&\text{second cost}\\ \hline
0&0&0&100b\\
0&1&100b+a&E\\
1&0&100b&E\\
1&1&0&100b+a
\end{array}
\]
For each display sign $d$, choose $10000b\le\Gamma_d\le10100b$.
If the lower spin and its display agree, set $E=\Gamma_d$. In the
four-cost family set $E=B_d>\Gamma_d$ when they disagree.
In the second family each such disfavored cost can depend arbitrarily
on the two endpoint spins and both reduced letters, subject to the
lower bound $18000b$. These costs may be real. If the tape-cell
alphabet has size $q_Y$, then $Q_Y=4q_Y$ counts the reduced letters.
A spin, three reduced letters, and three binary indices give exactly
$16Q_Y^3$ states per site in either family. For a given compiled controller, this alphabet is fixed
before the costs and the scales are chosen.

Write $d_0$ for the sign with the smaller preferred cost, choosing
$+1$ at a tie. To distinguish energy scales from pressure put
\[
 p_0^*=\min_d\Gamma_d/a,\qquad
 \delta=|\Gamma_+-\Gamma_-|/a,\qquad
 \delta_c=2(M-H),\qquad L_*=p_0^*-D+5\delta/4 .
\]
Below, $t=n^D\log(r/n)$ is the displacement within the $n$th cell
and $j(\beta)=\Delta_\beta P(\beta,0)$ is its thermal slope jump.

\begin{theorem}[Universal reproduction and its sharp endpoint]\label{act:sharp}
Fix an admissible cap, scales and preferred costs. In the four-cost
family fix $B_\pm$ as well. In the second family quantify over the
allowed endpoint costs on each realized alphabet. The following
guarantee for every program realized at that cap holds if and only if
$\delta\le\delta_c$. Each sufficiently late switching cell has
exactly one simultaneous magnetic and thermal jump. Nonswitching
cells have no magnetic jump, and the sign at $r=n+1/2$ is $s_n$.
Every magnetic jump in the cold tail has a positive thermal jump
and has magnitude $2+o(1)$. Away from these points the zero-field
susceptibility is finite and strictly positive.
For the four-cost family the pressure is also thermally differentiable
off those points, so these are all the thermal jumps.

For $\delta>\delta_c$, if $d_0$ has positive limiting frequency,
the magnetization eventually has sign $d_0$ throughout the cold
tail and there are no magnetic jumps. In particular a compiled
alternating program witnesses failure at the same cap.
\end{theorem}

\noindent
The cold cutoff may depend on the realization and costs.
The endpoint is accessible with integer costs. For example take
$\Gamma_+=10000b$, $\Gamma_-=10000b+2(b-Ha)$ and
$B_+=B_-=10101b$. The table reproduces the alternating word.
Increasing only $\Gamma_-$ by one makes both kinds of jump disappear
from the sufficiently cold tail of this very program.

\subsection{The heat at equality}

For $v=0,1$ and $x>0$, with $\phi=\Phi'$ the standard normal density, put
\[
 I_v(x)=\int_v^\infty u\Phi(-x\sqrt u)\,du,\qquad
 J_v(x)=\int_v^\infty u^{3/2}\phi(x\sqrt u)\,du .
\]
Let $z_i=\mathbf1_{\{s_i=d_0\}}$. The normalized weight of the
earlier signs and the critical calibration are
\begin{align}
 b_n^*&=n^{-2H}\sum_{0\le l<n^H} l\,z_{\lfloor l^{1/H}\rfloor},
       &0\le b_n^*\le\tfrac12,\label{act:prefix}\\
 I_1(x(\xi))&=1-\xi,\quad 0\le \xi\le\tfrac12,
       &R(d)=aJ_1(x(d/2)),\quad 0\le d\le1.\label{act:cal}
\end{align}
Here $x(\xi)>0$ is unique since $I_1$ decreases continuously from
infinity to zero. It increases with $\xi$, so $R$ is positive and
strictly decreasing.

\begin{theorem}[Location and thermal slope]\label{act:power}
For either family, along switching cells let $t_n$ be the displacement
of the simultaneous jump at $\beta_n$. For equal preferred costs,
$t_n=o(1)$ and $n^{L_*}j(\beta_n)\to 3a/(2\sqrt2)$.
For positive gaps through the threshold we have
\[
\begin{array}{c|cc}
 & -d_0s_n n^{-\delta/4}t_n & n^{L_*} j(\beta_n)\\ \hline
 0<\delta<\delta_c &(3/4)^{1/4}+o(1)& 3a(4/3)^{5/4}+o(1)\\
 \delta=\delta_c & x(b_n^*)+o(1)& aJ_1(x(b_n^*))+o(1).
\end{array}
\]
The equality formula holds for arbitrary earlier signs, including
programs without an asymptotic sign frequency.
\end{theorem}

\paragraph{Proof of Theorems~\ref{act:sharp} and~\ref{act:power}. The reference update.}
Sum over the data index and temporarily omit the activated weight.
Putting $u_0=X^{100}$, $y=r^{-1}$ and $Z=1+u_0+u_0y$ gives the
reference update
\[
 Z^{-1}\begin{pmatrix}1+u_0&u_0 y\\u_0&1+u_0y\end{pmatrix}.
\]
It refreshes with probability $u_0(1+y)/Z$, drawing a one with
probability $q=1/(1+r)$. The stationary display mean $g$ and its
$\beta$-derivative are again approximated by the frozen
size-biased sampler, now at this exact $q$, with error $O(X^2)$.
For a lower bit $e$ the relative extra weight on a flip in the
four-cost table is $e^{-\beta E}/(u_0 y^{1-e})$. Its conditional
mean given the lower row is $e^{-\beta E}/Z$ because the reference
flip probability cancels the denominator. Writing
\[
 C_d=\frac{e^{-\beta\Gamma_d}-e^{-\beta B_d}}{2Z},
 \qquad A_0=\frac{1+d_0g}{2},
\]
the coefficient of the spin in the first-order contribution is
$f=d_0[(C_++C_-)A_0-C_{-d_0}]$.

For the second table use the proxy $B_d=18000b$ in $f$ and absorb
the difference into a weak interaction on the vertical edge.
The blocked query determines both reduced letters at the ends
of a marked edge. Thus the expansion uses connected
sets of updates including the upper endpoint. Intersections of the queried
sets are retained when products are grouped. This is essential because
one insertion changes the data available to later insertions.
The sum with a marked site and the common complex disk estimate
control the terms of order at least two and their derivatives.
After regrouping edges by their endpoint sets, the bound in
\eqref{eq:weak} for the weak interaction applies. This gives the
two-phase comparison of Section~\ref{eq:equilibrium}. In the four-cost model analytic
continuation of the local exponents also gives thermal regularity
at zero field off coexistence. See Sections~\ref{poly:reduction}
and~\ref{phase:regular} for the distinction between the two families.

\paragraph{Where the threshold enters.}
At a zero of the coexistence field, the weak correction forces
$A_0=C_{-d_0}/(C_++C_-)$ up to a negligible error. For equal preferred
costs this ratio tends to $1/2$ and the central profile of Section~\ref{eq:equilibrium}
applies with half its spin-field amplitude. For $\delta>0$ the ratio
is $n^{-\delta}(1+o(1))$. The sign $d_0$ must then occur in a small
tail of the sampling law. Put
\[
 \ell_n=n^{M-\delta/2},\qquad
 x=-d_0s_n t n^{-\delta/4},\qquad
 v=\mathbf1_{\{\delta=\delta_c\}} .
\]
For $0<\delta\le\delta_c$, on a switching cell with $x$ in a
compact subinterval of $(0,\infty)$, the two sampling estimates are
\begin{align*}
 n^\delta A_0 &= v b_n^* + I_v(x) + o(1),\\
 A_0'/(a n^{D-5\delta/4}) &=d_0s_n J_v(x)+o(1).
\end{align*}
Here are details of the limiting operation. The replacement
argument for \eqref{sp:cap} below uses only the cutoff, $H\ge4$
and the reference probabilities. It works for either preferred sign,
with an $O(n^{-2M})$ error in value and first derivative. Thus at
$l\ge n^H$ use just the test $k\le l/(n+1)$ for $s_n$ and its
complement for $s_{n-1}$. For $u=l/\ell_n$ in a compact subinterval
of $(0,\infty)$ the length weight multiplied by $n^\delta$ is
$(u+o(1))/\ell_n$. The lower cutoff tends to $v$ on this scale.
Writing $Z_l=(k-lq)/\sqrt{lq(1-q)}$, the standardized boundary is
\[
 \frac{\sqrt l(r-n)}{(n+1)\sqrt r}
 =-d_0s_n x\sqrt u\,(1+o(1)).
\]
Thus the probability of the preferred sign tends to
$\Phi(-x\sqrt u)$. The count score divided by $a n^{D-\delta/4}$
is $-(1+o(1))\sqrt u\,Z_l$. Truncation and the unit second moment
give the corresponding first-moment limit
$d_0s_n\sqrt u\,\phi(x\sqrt u)$. The length score divided by the
same scale vanishes.

To pass from compact intervals to the full integral, the scaled
length weights are bounded by $Cu/\ell_n$, the absolute length
scores by $C(1+u)$ and the normalized count scores in conditional
$L^2$ by $C\sqrt u$. For $x$ bounded away from zero on the weak
side, the binomial Bernstein bound gives
$\Pr(\text{preferred}\mid l)\le \exp(-c x^2 u)$, since the
relative displacement of the cutoff from $q$ is $O(1/n)$.
Cauchy--Schwarz retains half the exponent for the truncated score.
These bounds are summable on the $1/\ell_n$ mesh with uniformly
vanishing large-$u$ tails. They also bound the small-$u$ part by
integrals of positive powers. The $O(X^2)$ error in the sampler
vanishes after either normalization since $\delta\le 2M-2H$.

The short part $l<n^H$ has normalized mass
$O(n^{2H}/\ell_n^2)$, negligible when $\ell_n\gg n^H$.
At equality the two scales coincide. A failure to use the cap
requires $k/l>1/(\lfloor l^{1/H}\rfloor+1)\ge1/n$ whereas
$q\le1/(n+1/2)$. Chebyshev gives a normalized error bounded by
\[
 C n^{-2H}\sum_{l<n^H}l\min(1,n^3/l)=O(n^{3-H}).
\]
Here $D-\delta_c/4=(H-1)/2$. The normalized count
score $(k-lq)/n^{(H-1)/2}$ has conditional second moment
$lq(1-q)/n^{H-1}=O(1)$. It has mean zero against the capped sign
and Cauchy--Schwarz bounds the error on cap failure by $o(1)$.
The length score is bounded here and is divided by a divergent
scale. Finally the normalized length weight is
$(1+o(1))l/n^{2H}$ uniformly for $l<n^H$. This gives precisely
$b_n^*$ in the value and no extra leading derivative. The stronger
replacement bound \eqref{sp:cap} will be useful beyond equality.

If $x\to+\infty$, the exponential bound makes the long part
$o(1)$ on the normalized scale, whereas the short part is at most
$1/2+o(1)$. If $x$ tends to zero or lies on the strong side,
restrict to $1\le u\le3$. There the preferred probability is at
least $1/2-o(1)$, giving normalized mass at least $2-o(1)$.
For nonswitches the long part is either negligible or gives at
least the same lower bound. Thus every candidate root has $x$
in a fixed compact subinterval of $(0,\infty)$, and the opposite
ends of a switching cell bracket a root.
At an interior crossing
$I_0(x)=3/(4x^4)=1$ and $J_0(x)=3/x^5$. At equality the allowed
roots stay in a compact positive interval since $b_n^*\le1/2$.
The derivative estimate fixes the orientation. The two pressure
secants used in Section~\ref{eq:equilibrium} give uniqueness and the stated jump size.
Finally, for a positive prefix frequency $d$, the short lengths
alone supply a contribution of order $n^{-2(M-H)}$ to $A_0$.
It dominates the required $n^{-\delta}$ throughout every sufficiently
cold cell above the threshold. The alternating word has $d=1/2$.
This proves sharpness.\hfill$\square$

\section{A full shift in consecutive heat readings}\label{sec:scans}

We fix one balanced controller in the four-cost family, with
\[
 H=4,\quad a=1,\quad b=26,\quad
 (\Gamma_+,\Gamma_-)=(260000,260044),\quad B_\pm=262626.
\]
Thus $\delta=\delta_c=44$ and $L=L_*=260042.5$. Let
$d_N=N^{-1}\sum_{i<N}z_i$. Balance means $d_N\to1/2$.
Grouping \eqref{act:prefix} by $i=\lfloor l^{1/H}\rfloor$ gives
$2b_n^*=n^{-2H}\sum_{i<n}(2H i^{2H-1}+O((1+i)^{2H-2}))z_i$.
Partial summation gives $2b_n^*\to1/2$. Thus Theorem~\ref{act:power}
fixes the leading heat per switch, even as the switch frequency varies.

Fix any $\Delta>0$, any origin $B_0\in\mathbb R$ and write
$B_i=B_0+i\Delta$. Use only $i$ sufficiently large, always at zero
field. For each integer $\ell\ge1$ set
\[
 H_\ell(B)=\sum_{B\le\beta<B+\Delta}j(\beta)^\ell,\qquad
 D_\ell(B)=\frac{H_\ell(B)}{H_\ell(B)+H_\ell(B+\Delta)} .
\]
Use zero for $0/0$. The first sum is the energy density released in
discontinuities. The second moment admits a separate pressure
measurement in Section~\ref{sec:pressure}. The common constants are
\[
 C=R(1/2),\qquad c_\ell=a(\ell L-1),\qquad q_\ell=e^{-c_\ell\Delta}.
\]
To exhibit the full range before taking ratios, define
\begin{equation}\label{scan:transform}
 U_\ell(B)=\frac{\ell L-1}{C^\ell}e^{c_\ell B}
             \sum_{\beta\ge B}j(\beta)^\ell,\qquad
 V_\ell(B)=\frac{U_\ell(B)-q_\ell U_\ell(B+\Delta)}{1-q_\ell}
          =\frac{(\ell L-1)e^{c_\ell B}}{C^\ell(1-q_\ell)} H_\ell(B).
\end{equation}
A limit of translates of a sequence $y$ is a two-sided sequence
$\lim_{m\to\infty}(y_{i_m+j})_{j\in\mathbb Z}$ with $i_m\to\infty$,
where convergence means convergence on every finite set of coordinates.
For functions below, convergence means uniform convergence on each
compact interval, separately for each moment. The functions being
translated may have jumps.

\begin{result}[Universal scans at every fixed step]\label{scan:main}
There is one planar nearest-neighbor integer magnet with the parameters
above and $d_N\to1/2$ with the following properties.
For every $\Delta>0$, $B_0\in\mathbb R$ and integer $\ell\ge1$, the translate limit set
of each sequence $V_\ell(B_i)$ and $D_\ell(B_i)$ is the full shift $[0,1]^{\mathbb Z}$. Each pattern can be approximated
arbitrarily late with all its denominators positive. Every sequence in this shift occurs simultaneously as the limit of all the $V_\ell$ along one subsequence.

More precisely the joint locally uniform limits of the functions
$U_\ell(B_i+u)$, $u\in\mathbb R$, are exactly
\begin{equation}\label{scan:convolution}
 F_\ell(u)=c_\ell\int_0^\infty e^{-c_\ell v}g(u+v)\,dv,\qquad
 \ell\ge1,
\end{equation}
for a common measurable $g:\mathbb R\to[0,1]$.
Convergence is locally uniform separately for each moment. The same set is obtained with arbitrary real translation parameters
tending to infinity. For each $\ell$ alone it consists of all bounded
locally absolutely continuous functions with
$0\le F_\ell-F_\ell'/c_\ell\le1$ almost everywhere.
\end{result}

\begin{proof}
We construct a balanced sign sequence with long intervals of
prescribed local switch frequencies. We use $a=1$ throughout this section.

\emph{Schedule.}
Encode a unit $u\in\{1,\log 2\}$, step $(p/q)u$, origin $c/d$
times the step with $0\le c<d$, and a nonempty periodic list of
rational frequencies in $(0,1)$ by a natural number. Use
\[
 \pi(x,y)=
 \begin{cases}y^2+x&x<y,\\ x^2+x+y&x\ge y.\end{cases}
\]
To invert $v$, put $j=\lfloor\sqrt v\rfloor$, $i=v-j^2$ and return
$(i,j)$ for $i<j$ or $(j,i-j)$ otherwise. For period $P$ store
the unit flag, $p,q,c,d,P$, then $P$ pairs of numerators and
denominators. Pair the entries to the right with terminal zero.
Only flag one selects $\log 2$. Shifts by whole steps are absorbed
by rotating the list. On input $n$, put $m=\lfloor\log_2 n\rfloor$,
$k=\lfloor\log_2 m\rfloor$ and take the first coordinate of
$\pi^{-1}(\lfloor\sqrt k\rfloor)$ as code. The formulas apply to
every code. Use truncated natural subtraction, integer logarithm
zero at zero, quotient zero and remainder the dividend for divisor
zero. Each extracted field is bounded by the code.
Each prescribed list is therefore active for arbitrarily large $j$ on
\[
                 2^{j^2}\le m<2^{j^2+j}.
\]
In the logarithmic coordinate the preceding portion of the record
occupies a fraction tending to zero at the end of these intervals.

\emph{Reading a bin.}
Write $h=2^k$, $W=2^{m-k}$ and $r=\lfloor n/W\rfloor$.
The dyadic block has $h$ slots of width $W$. To locate each slot
on the temperature grid use
\[
 Q_m(z)=\sum_{i<z}\left\lfloor\frac{m^7}{m^3+i}\right\rfloor,\qquad
 A_m=mQ_m(m^3)+Q_m\!\left(\left\lfloor (r-h)m^3/h\right\rfloor\right).
\]
Take $U=m^7$ or $Q_m(m^3)$ according to the unit, then use the
nonnegative part of $\lfloor(A_m qd-cpU)/(pUd)\rfloor$ modulo the period.
The left sums for $\int_0^z(1+t)^{-1}dt$ on $0\le z\le1$, with mesh
$m^{-3}$, give $|A_m/m^7-\log n|\le3/m+1/h$ and
$|U/m^7-u|\le m^{-3}$ for late blocks. The accumulated unit error
over $O(m)$ bins tends to zero. Thus only arbitrarily narrow strips
at bin edges can have incorrect labels.

\emph{Writing the signs.}
For frequency $y$, alternate signs (plus on even $n$) in slot $r$
if $\lfloor(r+1)y\rfloor>\lfloor ry\rfloor$. Otherwise use a plus
half followed by a minus half, using the parity of
$\lfloor n/2^{\max(m-k-1,0)}\rfloor$ (even means plus).
Use integer quotients for the frequency test, multiplying by
the numerator before dividing by the denominator. Whole late slots are balanced. Since
$W/2^m=1/h\to0$, the limiting plus frequency is $1/2$.
For consecutive slots with the same $y$, the count of alternating
slots differs from $y$ times the number of slots by at most one.
Joins and partial slots thus cost $O(h+W)=o(2^m)$ switches per
dyadic block. In a bin starting at $B$, edge strips of width $\eta$
cost $O_\Delta(\eta e^B+1)$ cells. Letting $\eta$ decrease gives
switch discrepancy $o(e^B)$ on every subinterval of the bin,
uniformly for late repetitions of a fixed list.

Repeated halving, copying and doubling of unary counters give
$m,k,h$, parity and the leading quotient $\lfloor 2n/W\rfloor$
in $O(1+n)$ operations. The remaining bounded sums and tests use
polynomially many operations in $1+m$. The single-tape simulation
squares this linear budget, so $H=4$ suffices.

\emph{Alignment.}
For an arbitrary real grid repeat a block of $M$ bins with a
slightly larger spacing $\Delta'$ that is a rational multiple of
$\log 2$. Each repetition advances the relative starting phase by
$M(\Delta'-\Delta)$ modulo $\Delta$. Within
$\lceil\Delta/(M(\Delta'-\Delta))\rceil+1$ repetitions, a starting
point lies within that increment of the required grid. The error
over the whole block is at most twice the increment. Letting
$\Delta'\downarrow\Delta$ proves finite prescription on any real grid.

\emph{Continuous limits.}
For a translating origin $b\to\infty$ rescale the switch-counting
measure by placing mass $e^{-b}$ at $ne^{-b}$ for each switch.
Every sequence has a subsequence with locally uniformly converging
cumulative counts. The limit has density $w(t)\in[0,1]$ by the
unit mesh bound. Conversely prescribe the averages of $w$ between
successive points $t=e^v$ on finer logarithmic grids over increasing
compact intervals. Choose rational approximations and discrepancies
so the sum of the errors in cumulative counts tends to zero.
Use spacing $\Delta/d$ with $d\to\infty$ and block lengths divisible by $d$. In the alignment argument take the starting phase modulo $\Delta$ to align with a coarse grid point. Monotonicity
controls the gaps between nodes. This realizes every such density.

By Theorem~\ref{act:power} and balance, the jump in a switching cell $n$ is
$(C+o(1))n^{-L}$ and its position is $\log(n+o(1))$.
Weighting the limiting counts by $t^{-\ell L}$ gives the tail
limits locally uniformly away from zero. The discarded tails are
bounded by integrable powers. Setting $g(v)=w(e^v)$ gives
\eqref{scan:convolution} simultaneously for all moments.
Differentiating gives $F_\ell'=c_\ell(F_\ell-g)$ almost everywhere.
Conversely integrating this equation with the exponential factor
and using boundedness recovers the formula.

\emph{Removing the normalization.}
In a bin the limit of $V_\ell$ is the average of $g$ with density
$c_\ell e^{-c_\ell v}/(1-q_\ell)$, $0\le v<\Delta$. Taking $g=y_i$
on $[i\Delta,(i+1)\Delta)$ realizes the entire diagonal.
For a finite list $0<r_i<1$ solve
\begin{equation}\label{scan:solve}
             y_{i+1}=y_i\frac{1-r_i}{q_\ell r_i}.
\end{equation}
Rescale the positive list to have maximum one. Then
$y_i/(y_i+q_\ell y_{i+1})=r_i$, and sufficiently close approximations
keep every denominator positive. Density and diagonal extraction
give the endpoint values and all two-sided records.
\end{proof}

\paragraph{What the shift describes.}
The sequence of normalized tails on the grid has limits
$u_i=(1-q_\ell)\sum_{j\ge0}q_\ell^j y_{i+j}$.
Indeed the finite telescoping formula has remainder bounded by
$q_\ell^m\sup_i|u_i|$ after $m$ terms. The uniformly convergent
series gives a continuous map from the compact full shift. Its
inverse in \eqref{scan:transform} is continuous and commutes with
the shift. Thus its space of limits is topologically conjugate to the
full shift as well. These shifts have infinite topological entropy
since they contain copies of the full shift on any finite alphabet.
This entropy describes the collection of translated observations.
The Hamiltonian has no imposed dynamics. In particular all the raw
$H_\ell(B_i)$ tend to zero. In \eqref{scan:solve} some target
amplitudes may have to be extremely small. For instance, with
$\ell=\Delta=1$ a run of halves requires $y_i=e^{-260041.5}y_{i+1}$.
We fix the length and the smallest positive amplitude, go far enough
out to meet that tolerance, and only then increase the length.

\subsection{A stronger property of long scans}

Seeing every finite pattern need not say much about the fraction of
time it occupies. This distinction is central to maximal
oscillation in symbolic dynamics~\cite{Sig}. We next count from one fixed starting point, including
all intervening windows. For a bounded reading $y_i$, set all coordinates before
the start of the record to zero and put
\[
 \mathcal E_m(y)=\frac1m\sum_{i=1}^m
               \delta_{(y_{i+j})_{j\in\mathbb Z}} .
\]

\begin{result}[All stationary statistics from the start of the scan]\label{scan:historic}
For the same magnet, when $B_0,\Delta$ are rational, or are both
rational multiples of $(\log 2)/a$, the subsequential weak limits
of $\mathcal E_m(y)$ are exactly all shift-invariant probabilities
on $[0,1]^\mathbb Z$. This holds separately for $V_\ell$ and $D_\ell$ for each $\ell\ge1$. In particular the ordinary
averages of each reading have lower limit zero and upper limit one.
\end{result}

\begin{proof}
Take weak limits on the ambient real sequence space. Telescoping
against any bounded continuous test proves stationarity. The limit
gives full mass to the translate limit set, since the readings
are bounded and every neighborhood of that compact set contains
all sufficiently late translates.

For the converse, fix finitely many tests on blocks of length $h$.
Under a stationary law, averaging a test over all internal starts of
a length-$M$ sample gives its expectation after integration over the
sample. Approximate these integrals by a finite rational mixture of
such blocks. Concatenate the blocks in their rational proportions.
At most $O(h/M)$ of the starts see a join. Uniform continuity allows
a further approximation by interior rational entries.

For $V_\ell$ use this list periodically as the switch frequencies.
For $D_\ell$ solve \eqref{scan:solve} along many periods, rescale once
and approximate the resulting amplitudes by positive rationals. Close
the longer list periodically, losing at most $h$ starts per long period.
The relative error in the switch counts tends to zero along the late
repetitions of this fixed list. Partial summation against $n^{-\ell L}$
therefore approximates every prescribed amplitude, with vanishing
error. All denominators on the retained starts are bounded below in
normalized coordinates for this list.

End the prefix at a whole period just before the end of the encoded
interval. The proportion occupied by earlier intervals tends to zero
by the schedule in Theorem~\ref{scan:main}. Successively increasing
$M$ and the number of tests and decreasing the approximation error
gives weak convergence along a subsequence. The constant laws at
zero and one yield the two extremal averages, since each reading is
asymptotically in $[0,1]$.
\end{proof}

\subsection{A sharp transition from a full shift to no late jumps}

\begin{result}[An integer step destroys the full record]\label{scan:collapse}
Keep the balanced controller, $H=4$, $a=1$, $b=26$,
$\Gamma_+=260000$ and $B_\pm=262626$. Vary only the preferred
cost $\Gamma_-=260000+\delta$ for $0\le\delta\le2600$.
For every fixed grid and every positive integer moment, the limits of translates
of the fraction sequence $D_\ell$ are
\[
 \begin{cases}
 [0,1]^{\mathbb Z},&0\le\delta\le44,\\
 \{\mathbf 0\},&44<\delta\le2600.
 \end{cases}
\]
In the first range the empirical conclusion of
Theorem~\ref{scan:historic} holds on the grids specified there.
In the second range there are no sufficiently late magnetic or
thermal jumps. In particular changing the single cost from $260044$
to $260045$ takes the shift on the space of limiting observations
from infinite topological entropy to zero.
\end{result}

\begin{proof}
Here $\delta_c=44$ and the full interval of preferred costs is
admissible. Up to and including equality the switching cells are
the same for every fixed $\delta$ sufficiently far out. More precisely,
the eventual cutoff may depend on $\delta$. With $L=L_*(\delta)$
the individual limit along switches is
\[
 C_\delta=
 \begin{cases}
 3/(2\sqrt2),&\delta=0,\\
 3(4/3)^{5/4},&0<\delta<44,\\
 R(1/2),&\delta=44
 \end{cases}
\]
by Theorem~\ref{act:power} and the weighted prefix limit. In each case the locations in $r$ are $n+o(1)$
since $D-\delta/4\ge3/2$. The proofs of the two scan theorems
therefore apply with $C_\delta$ and $L_*(\delta)$. Their controller
repeats every rational frequency list independently of either constant.
For $\delta>44$ the preferred frequency $1/2$ gives locking by
Theorem~\ref{act:sharp}, and off-coexistence thermal regularity removes all
remaining jumps. The convention for an empty pair yields $\mathbf0$.
For the entropy assertion, restrict the full shift to any $k$
equally spaced symbols. Distinct length-$n$ words extended by zeros
give $k^n$ orbit segments separated at a fixed resolution depending
only on $k$. Hence the entropy is at least $\log k$ for every $k$.
A singleton has entropy zero.
\end{proof}

\subsection{What two uncalibrated records can rule out}

Each fraction record separately has every possible limit of translates.
Their simultaneous limits are more restrictive. The constraint can be
stated without the calibration $C$, the program or the cell indices.
For $x\in[0,1]$, let
\[
 \mathcal T_b(x)=\frac{e^b x}{1-x+e^b x},
 \qquad \tau=aL\Delta.
\]
This map adds $b$ to the log odds of an interior probability and fixes
zero and one.

\begin{result}[Exact joint law of the two fractions]\label{scan:joint}
In the balanced magnet at the critical cost, the simultaneous limits of
translates of $(D_1(B_i),D_2(B_i))$ on any fixed grid are precisely
\begin{equation}\label{scan:pair}
 \bigl(x_i,\ \mathcal T_{\tau+\xi_i-\xi_{i+1}}(x_i)\bigr)_{i\in\mathbb Z},
 \qquad 0\le x_i\le1,\quad -\tau\le\xi_i\le0 .
\end{equation}
On the grids of Theorem~\ref{scan:historic}, the joint empirical
limits are all stationary laws supported on this set.

In particular $D_2\ge D_1$ in every limiting pair. Write
$\mathcal L(x)=\log(x/(1-x))$ and $(x_i,y_i)$ for a limiting pair.
On any run of $m$ interior pairs,
\begin{equation}\label{scan:odds}
 \left|\frac1m\sum_{i=b}^{b+m-1}
   \bigl(\mathcal L(y_i)-\mathcal L(x_i)\bigr)-\tau\right|
 \le\frac{\tau}{m}.
\end{equation}
For a two-sided record of interior pairs these inequalities on every
finite interval are also sufficient.
\end{result}

\begin{proof}
For a nonempty bin $H_2/H_1$ is the mean jump size with weights
proportional to the jumps themselves. By Theorem~\ref{act:power}, balance and the location
law it equals
\[
       C e^{-aL B_i}\exp(\xi_i+o(1)),\qquad -\tau\le\xi_i\le0 .
\]
Indeed every jump in the bin lies between these two extreme scales
up to a uniform relative error tending to zero. Assign any $\xi_i$
in the same interval to an empty bin. Taking the ratio of this
formula for two consecutive bins gives \eqref{scan:pair} up to $o(1)$,
by continuity of $\mathcal T$ on compact sets. For an empty bin in
the pair both fractions agree at an endpoint, including when both
bins are empty. Extract a further subsequence for the $\xi_i$ to
get necessity. Telescoping gives \eqref{scan:odds}. Conversely the
two-sided partial sums of
$\mathcal L(y_i)-\mathcal L(x_i)-\tau$, based at zero, have diameter
at most $\tau$ by these inequalities. Negate and translate the sums
into $[-\tau,0]$ to obtain the required $\xi_i$.

For sufficiency in \eqref{scan:pair} take a finite list, approximating
$x_i$ first by interior values. Work in the limiting description
\eqref{scan:convolution}. After removing the common factor
$C^\ell e^{-c_\ell B_i}$, the heat moment in bin $i$ has the form
\[
        A_{\ell,i}=a\int_0^\Delta e^{-c_\ell v}g(i\Delta+v)\,dv .
\]
Thus $A_{2,i}/A_{1,i}$ is a weighted mean of $e^{-aLv}$.
In each bin, including one extra bin at the end, restrict $g$ to
a small interval near $-\xi_i/(aL)$, using an inward interval at
an endpoint. The ratio is as close as desired to $e^{\xi_i}$
regardless of the positive constant height used there. Choose
positive $A_{1,i}$ in the successive proportions of
\eqref{scan:solve} for $\ell=1$ and target $x_i$. Multiply them by
one sufficiently small constant so all can be realized by heights
at most one. This gives the desired pair list to arbitrary accuracy.
Grid alignment for the common $g$ was proved in
Theorem~\ref{scan:main}. Diagonalization gives the entire record.

For the empirical assertion, every limit is stationary and supported
on the set of translate limits by compactness. Conversely, approximate
the block statistics of a desired law by a finite rational mixture of
long blocks from its support. This is possible by partitioning the
finite block space into sets of small diameter and taking one
representative of each positive-mass part. For each representative
use the preceding construction with its extra bin. Concatenate these
profiles in the rational proportions and repeat the list periodically.
At most $O(h)$ starts per block are lost for a test on $h$ consecutive
pairs. Approximate each of the finitely many profiles by constant
rational switch frequencies on an equal subdivision of each bin.
The integrals converge, and all denominators of the prescribed
interior lists are positive. A common subdivision into $d$ parts
uses the grid $(B_0,\Delta/d)$, available in the same schedule.
The partial summation estimate in Theorem~\ref{scan:historic} on each
subinterval gives the two moments simultaneously. Adding subintervals
recovers the original bins. Taking ever longer blocks and ever finer
accuracy proves the empirical assertion.
\end{proof}

Two records can therefore each be consistent with the magnet
in isolation and be impossible together. For example, agreement of
the two fractions at interior values in two consecutive positions
violates \eqref{scan:odds}. Conversely the mean
log-odds difference on long interior runs determines $aL$ from the
spacing alone.

\section{A single limit using finite squares}\label{sec:pressure}

A finite partition function is analytic in real inverse temperature.
One cannot read its slope discontinuities directly. We give a finite
prescription for each cell, with an explicit side and an explicit
mesh in $\beta$. It needs no field, program output, crossing location
or derivative as input. The very large powers below serve to separate
the error estimates.

Use the balanced magnet of Theorem~\ref{scan:main} at its critical costs. For $n\ge2$ let
\[
 h_n=n^{-100000},\qquad S_n=n^{400000},\qquad
 I_n=[\log(n-1/2),\log(n+1/2)] .
\]
Here $h_n$ is an increment in $\beta$. The external field stays zero.
Let $G_n(t)$ be the pressure per site in a square of side $S_n$ at
inverse temperature $t$. Use free, periodic or fixed exterior conditions.
Take a finite grid in $I_n$ with every point of $I_n$ within
$h_n/n$ of a grid point. Form
\begin{align}
 D_hG(t)&=\frac{G(t+h)+G(t-h)-2G(t)}{h},\nonumber\\
 \widehat j_n&=\max\bigl(0,\ \max_{t\ {\rm on\ grid}}
                (2D_{h_n}G_n(t)-D_{2h_n}G_n(t))\bigr).\label{pr:filter}
\end{align}
Only five pressure values enter each test. In case of a tie choose the least maximizing grid point $\widehat\beta_n$ when the maximum is positive.

\begin{result}[Finite pressure readout]\label{pr:main}
Uniformly over the allowed boundaries, with $e_n$ the total jump
in cell $n$,
\[
        n^L|\widehat j_n-e_n|\longrightarrow0 .
\]
At late switches $|\widehat\beta_n-\beta_n|<2h_n$. For a nonswitch
$n^L\widehat j_n=o(1)$, so keeping exactly the cells with
$n^L\widehat j_n>1/2$ eventually recovers every switch and its
direction. Absolute errors at most $n^{-380000}$ in each pressure
value are allowed, independently at each evaluation.

In Theorems~\ref{scan:main}, \ref{scan:historic} and \ref{scan:joint} one may replace
the window sums by sums of the retained $\widehat j_n^\ell$ in cells
with $\log n\in[B,B+\Delta)$. The conclusions about individual and joint records
remain valid. The assertion concerns limit sets and empirical laws.
No relative error bound on a bin whose edge crosses a jump is
needed. The prescription uses one sequence of finite calculations as the
observation moves toward zero temperature.
\end{result}

\begin{proof}
Put $p_0^*=260000$, $M=26$ and $L=p_0^*+42.5$.
We detail the size of each background term. Suppress the argument
$t$ and write $P=P(t,0)$. The first-order reduction in the proof of
Theorem~\ref{act:sharp} and Section~\ref{poly:reduction} gives
\begin{equation}\label{pr:compare}
 P=\mathcal N+S+|f|+O(n^{-442000}),\qquad
 S=\sum_{d=\pm1}\frac{1+d g}{2}
            \frac{e^{-t\Gamma_d}+e^{-tB_d}}{2Z}.
\end{equation}
Here $\mathcal N$ is $2K$ plus the logarithm of the reference row
normalization per site. The latter normalization is a product of the
delimiter, data, copy, reset and tape row sums, each a fixed polynomial
in $X,y$ with constant term one. Thus $\mathcal N$ has bounded fourth
derivative. The term $S$ is the spin-independent part of the mean
insertion, obtained by averaging the two spin costs. For the remaining
pressure, the uniform spin of the favored sign gives the lower bound
$|f|-X^{17000}$ after subtraction of the aligned bond contribution.
For the upper bound replace the field contribution by $|f|$ and
count broken bonds. The set of broken bonds and one spin determine
all spins on a connected square, so the excess per site is at most
$2\log(1+e^{-2K})+X^{17000}$ in the limit. This proves
\eqref{pr:compare} since $X^{17000}=O(n^{-442000})$. The estimates
hold on the cell enlarged by $2h_n$ at each end.

The coexistence field $h_*$ satisfies $|h_*+f|=O(n^{-442000})$.
On the enlarged cell its only possible zero is the physical crossing
$\beta_n$. There $|f(\beta_n)|=O(n^{-442000})$ and the pinned slope
bounds give $\big||f'(\beta_n)|-e_n/2\big|=o(n^{-L})$.

For the curvature estimate used in the formal proof, the analytic insertion with a
marked bond has magnitude $O(X^{9899})$ on a complex disk of radius
comparable to $X^{210}$. The two Cauchy differentiations cost
$O(X^{-420})$. Thus the second derivatives of $S\pm f$ are
$O(X^{9479})=O(n^{-246454})$. The normalization $\mathcal N$ has
a cubic approximation with error $O(h_n^4)$ on a stencil.
If the stencil avoids coexistence, the sign of $h_*$ is constant
and selects one branch in \eqref{pr:compare} to the stated precision.
If it meets the crossing, linearize $S$ and $f$ there. In either case
the pressure is a cubic plus a cusp $(e_n/2)|t-\beta_n|$ to the
required accuracy, with no cusp on a nonswitch. Indeed, after
division by $h_n$ the errors are bounded by
\[
 O(n^{-300000}+n^{-342000}+n^{-346454})+o(n^{-L}).
\]
The surface estimate \eqref{ro:surface} applies to the bounded bonds
of this table. Finite side and rounding together add $O(n^{-280000})$
after the same division.

The filter $2D_h-D_{2h}$ annihilates cubics. Its value on the cusp is
\[
 e_n\big[2(1-v)_+-(1-v/2)_+\big],
 \qquad v=|t-\beta_n|/h .
\]
The bracket is at most one, vanishes for $v\ge2$, and is at least
$1-2/n$ at a nearest mesh point. Since $R\ge1$ by
\eqref{env:lipschitz}, the maximum gives the asserted accuracy,
cutoff and localization. This precision suffices for the direction
test in Theorem~\ref{spec:decode}.

On a fixed-width bin the power estimates cost $o(e^{-c_\ell B})$
by summation over cells. Using $\log n$ changes at most a bounded
number of edge cells, each costing $O(e^{-\ell LB})$. The normalized
errors vanish, also for tails by geometric summation. For the two
fractions, the retained jumps have relative errors $o(1)$, giving
the same weighted-mean constraints on the estimated bins. The
converse constructions in Section~\ref{sec:scans} use positive
denominators for each fixed approximating list. This avoids any
continuity assumption at an empty pair.
\end{proof}

\paragraph{An alternative real-variable estimate.}
One can avoid complex differentiation in the last readout step.
For $A=S$ or $f$ let $A_0$ replace $g$ by the frozen mean $g_0$.
The differentiated sampling estimate and the coefficients of the
two display signs give, uniformly on the enlarged cell,
\[
 |(A-A_0)'|=O(n^{-260000}X^2)=O(n^{-260052}).
\]
Conditional on length $l$, the logarithmic derivative of the
binomial mass is $-a(k-lq)$, with derivative $-a^2 lq(1-q)$.
For $l p_0^2(1-p_0)^{l-1}$ the score is
$2p_0'/p_0-(l-1)p_0'/(1-p_0)$. This and its derivative are
$O(1+lp_0)$ by the rational formula for $p_0$.
Since $\E\mathsf N^2=O(p_0^{-2})$, the combined score $s$ satisfies
$\E(s^2+|s'|)=O(1+q\E\mathsf N)=O(n^{25})$.
Geometric tails locally dominate both differentiated series, so
$|g_0''|=O(n^{25})$. The coefficient derivatives through order
two are $O(n^{-260000})$, giving $A_0''=O(n^{-259975})$.
After subtracting the actual tangent and dividing by $h_n$, the
error on a stencil is therefore
$O(h_n n^{-259975}+n^{-260052})=o(n^{-L})$.
This suffices for the same cusp calculation.

\paragraph{Extent of the prescription.}
Each cell and each fixed-width bin requires finitely many calculations.
Already $S_2=2^{400000}>10^{120000}$. The proof gives no effective
onset for the asymptotic accuracy.
A complete future tail remains an infinite sum. The powers in this
estimate are sufficient bounds. We make no assertion of experimental
feasibility.

\pdfbookmark[1]{A common convergence test for indexed observations}{rowtest}
\subsection*{A common convergence test for indexed observations}
\phantomsection\label{test:streams}
Theorems~\ref{inv:indexed} and~\ref{env:effective} each fix a different
magnet and let the observer select a row of windows. Both proofs use
the same convergence test. Enumerate programs $i$ on successive integer
inputs starting at zero. At tick $s$ allow $s$ steps on the current
input and advance one input on success. Let $q_{i,k}$ be the last
completed output after $k$ ticks, decoded as a rational in $[0,1]$,
initially zero. This array is total even for partial programs. Every
computable rational sequence in $[0,1]$ occurs up to an initial delay and
finite repetitions of each term, which preserve convergence and limits.

Row convergence belongs to $\Pi^0_3$ by the rational Cauchy test
\[
 \forall h\,\exists N\,\forall u,v\ge N\quad |q_{i,u}-q_{i,v}|<2^{-h}.
\]
For hardness take a test $\forall x\,\exists y\,\forall z\,P(d,x,y,z)$
with computable $P$. At stage $s$ let $h_s(x)$ be the least $y\le s$
passing all $z\le s$, or $s+1$ if none does. Output zero, then
$2^{-(x+1)}$ for the least $x\le s$ with $h_s(x)\ne h_{s-1}(x)$,
using a second zero if none changes or if $s=0$.

If a witness exists at $x$, the least one eventually stabilizes as
every smaller candidate fails. Otherwise $h_s(x)\to\infty$.
If all tests hold, every finite prefix of candidates settles, so the
outputs tend to zero. If the test fails at $x$, changes there force
excursions of size at least $2^{-(x+1)}$ infinitely often between zeros.
The program index is computable from $d$.

\paperpart{II}{Inverse laws and thresholds}
\section{What the thermal jumps determine}\label{sec:inverse}

At the critical gap the size of each jump reflects the population
of the preferred sign. The heat remaining below a temperature also
reflects how often the signs change. Convergence of these observations
forces convergence of the corresponding ordinary frequencies.

Assume $\delta=\delta_c$ and infinitely many switches. Put
$w_i=\mathbf1_{\{s_{i-1}\ne s_i\}}$ for $i\ge1$ and $w_0=0$. Define
\[
 d_N=\frac1N\sum_{i<N}z_i,\qquad
 \rho_N=\frac1N\sum_{i<N}w_i,\qquad
 Y_n=n^{L_*} j(\beta_n),\qquad
 Z(B)=e^{a(L_*-1)B}\sum_{\beta\ge B}|j(\beta)|.
\]
Here $Y_n$ is observed along the switching cells. Equivalently,
measure the thermal jump at every sufficiently late positive magnetic
jump. The four-cost family permits observation of thermal jumps alone.

\begin{theorem}[Inverse thermal laws]\label{inv:both}
In either family, $Y_n$ has a finite limit if and only if $d_N$
converges. If $d_N\to d$, the limit is $C=R(d)$.
In the four-cost family, $Y_n\to C$ and $Z(B)\to K_0$ with an
absolutely summable cold tail if and only if there exist $d,\rho$ with
\[
 d_N\longrightarrow d,\qquad \rho_N\longrightarrow\rho,\qquad
 C=R(d),\qquad K_0=\frac{\rho C}{L_*-1}.
\]
Thus the observations recover $d$ uniquely and give
$\rho=(L_*-1)K_0/C$. No restriction is placed on the gaps between
successive switches.
\end{theorem}

\begin{proof}
For $k\ge1$ define $a_i^{(k)}=(i+1)^k-i^k$ and
$U_k(n)=\sum_{i<n} a_i^{(k)} z_i$. Summing the integers from $i^H$
to $(i+1)^H-1$ in \eqref{act:prefix} gives the exact identity
\[
 2n^{2H} b_n^*=U_{2H}(n)-U_H(n).
\]
We first show that $b_n^*\to d/2$ on the full sequence precisely when
$d_n\to d$. The forward passage from ordinary to weighted means is
summation by parts. Write $S_j=\sum_{i<j}(z_i-d)=o(j)$.
The weighted sum of $z_i-d$ is
$a_{n-1}^{(k)}S_n-\sum_{1\le i<n}(a_i^{(k)}-a_{i-1}^{(k)})S_i$.
Since the increments increase and $na_{n-1}^{(k)}\le k n^k$, this
is $o(n^k)$. Also $0\le U_H(n)\le n^H$.

Conversely, for $k=2H$ the centered weighted sums
$W_n=U_k(n)-dn^k$ satisfy $W_n=o(n^k)$. Given $\eta>0$, take
$|W_n|\le D_\eta+\eta n^k$ for all $n$. With $b_i=1/a_i^{(k)}$,
which is nonincreasing, the inverse summation gives
\[
 |S_n|\le b_{n-1}|W_n|+\sum_{1\le i<n}(b_{i-1}-b_i)|W_i|
 \le D_\eta+\eta n .
\]
The last bound follows by telescoping the majorant, since
$b_i((i+1)^k-i^k)=1$. Divide by $n$ and let $\eta$ decrease to zero.

Only switching indices are observable. If $Y_n$ converges, each
accumulation point $b$ of $b_n^*$ at switches has
$R(2b)=\lim Y_n$ by Theorem~\ref{act:power}. Compactness and strict monotonicity
force a single such point. To pass between switches, let
$V_n=n^{2H}-n^H$ and $W_n^*=2n^{2H}b_n^*$. Between two consecutive
switches $i<j$ the indicator $z_l$ is constant on $[i,j)$, so
\[
 W_n^*-W_i^*=z_i(V_n-V_i),\qquad i\le n\le j .
\]
For $i>1$ the ratio $W_n^*/V_n$ lies between its two endpoint values.
As $V_n/n^{2H}\to1$, the convergence extends to all indices.
This proves the first equivalence, including recovery of $d$.
Infinitely many switches are needed to avoid an empty observation tail.

For the remaining assertion work in the four-cost family. Put
$L=L_*>1$ and let $e_n$ be the total absolute jump in the $n$th
half-open cell. Past a fixed index there are no other jumps and
\[
 n^L e_n=Cw_n+o(1).
\]
If $\rho_N\to\rho$, Abel summation with weights $n^{-L}$ gives
$\sum_{n\ge N}e_n=(C\rho/(L-1)+o(1))N^{1-L}$.
Indeed the centered partial sums are $o(N)$ and
$\sum_{n\ge N}n^{-L}\sim N^{1-L}/(L-1)$. A cutoff $e^{aB}$
can affect at most one boundary cell, of mass $O(e^{-aLB})$.
This proves the forward implication, including the case $\rho=0$.

For the inverse, put $B_n=a^{-1}\log(n-1/2)$ and
$T_n=\sum_{\beta\ge B_n}|j(\beta)|$ for all sufficiently large $n$.
Then $n^{L-1}T_n\to K_0$ and $T_n-T_{n+1}=e_n$. Set $V'_n=n^LT_n$.
The first difference identity
\[
 V'_{n+1}-V'_n+Cw_n
 =\big((n+1)^L-n^L\big)T_{n+1}+o(1)
 \longrightarrow L K_0
\]
uses only the derivative of $x^L$ at $1$ after rescaling.
Taking arithmetic means telescopes the left side. Its difference term
contributes $K_0$, hence $C\rho_N\to(L-1)K_0$. Positivity of $C$
completes the proof.
\end{proof}

\subsection{Two prescribed readings in a single integer magnet}

\begin{theorem}[Joint prescription]\label{inv:joint}
For any two limit-computable reals $m,\rho$ with
$0<\rho\le1-|m|$, there is a four-cost integer table with infinitely
many thermal jumps for which
\[
 C=R((1+m)/2),\qquad K_0=\rho C/(L_*-1).
\]
The same values $H=4$, $a=1$, $b=26$, $\Gamma_+=260000$,
$\Gamma_-=260044$ and $B_+=B_-=262626$ work throughout.
The finite controller depends on the targets.
\end{theorem}

\begin{proof}
Give the constant positive and negative words masses
$(1+m-\rho)/2$ and $(1-m-\rho)/2$. Split the remaining mass
$\rho$ equally between the two phases of the alternating word.
This is a stationary law. Its cylinder weights have uniform computable
rational approximants. Apply the schedule construction of Theorem~\ref{eq:thmB}.
The cyclic frequencies yield the ordinary prefix frequencies by
applying the window estimates on $[N/2,N)$ and summing the resulting
blocks. The sign $+1$ has frequency $(1+m)/2$ and the switch frequency
is $\rho>0$, so there are infinitely many switches. Reuse that
controller in the bond table at the stated integer costs. Theorem~\ref{inv:both}
gives both readings.
\end{proof}

\paragraph{Example with a noncomputable frequency.}
For a fixed effective numbering of partial recursive programs let
$h_i$ indicate halting on input zero and put
$\theta=\sum_{i\ge0}3h_i/4^{i+1}$. Bounded simulation approximates
$\theta$ from below. An effective error bound at arbitrary precision
would separate the two possible next digits, deciding halting.
The law with $m=\theta-1$ and $\rho=\theta$ therefore gives an
integer magnet whose two limiting heat measurements determine this
noncomputable parameter by $(L_*-1)K_0/C=\theta$. This statement
concerns exact limits. It supplies no finite-precision decision
procedure for halting.

\subsection{Computable observations in one fixed magnet}

A distinction in Theorem~\ref{eq:thmC} matters for interpretation. Its table may
depend on the requested limit. The observation windows can instead
carry the index of a computation while the physical table stays fixed.

\begin{theorem}[Indexed observations]\label{inv:indexed}
There exists one integer table of Theorem~\ref{eq:thmA} with $a=1$, $H=4$, sufficiently large integer $b$ and
a computably indexed array of disjoint unit windows
$[B_{e,k}, B_{e,k}+1]$. On each window form the spin integral and
the number of thermal jumps divided by $e^{B_{e,k}+1}-e^{B_{e,k}}$.
Each retained count is finite. For each observable the set of rows
$e$ for which the readings converge as $k\to\infty$ is
$\Pi^0_3$-complete under computable many-one reductions.
The row limits obtained range over exactly the limit-computable
values of $[-1,1]$ for spin and $[0,1]$ for normalized counts.
The assertions hold for every measurable Gibbs selection, with the ranges understood separately.
\end{theorem}

\begin{proof}
Use the rational array on p.~\pageref{test:streams}. For row $m=2i$
or $2i+1$ at tick $k$, set $j=2^m(2k+1)$, $p=2(j+1)$ and $q=q_{i,k}$.
The factorization of $j$ recovers $(m,k)$. For even $m$, start a
length-$p$ cycle with $\lfloor pq\rfloor$ pluses. For odd $m$, start
with $\lfloor pq/2\rfloor$ copies of $(+,-)$. Fill the rest with minuses.
The even cycle has at most two switches. In the odd cycle each plus
contributes two. Thus the mean spin and cyclic switch frequency are
within $2/p$ of $(2q-1,0)$ and $(q-1,q)$, respectively.

As in Theorem~\ref{eq:thmB}, a machine computes successive cycles,
replacing the current one at computable ticks $t_j\ge 2^p$ spaced at
least four ticks apart. On unary input $n\ge1$, simulate
$\lfloor\log_2 n\rfloor$ ticks and read position $n$ modulo the current
period, initially using a constant sign. Halving, simulation and the
modular scan take $O(n^2)$ steps on one tape.

Set $B_{m,k}=(t_j+1)\log 2$ and $R=e^{B_{m,k}}$. The unit windows
are disjoint and $[R,eR]\subset [2^{t_j},2^{t_j+4})$.
Theorem~\ref{eq:thmA} identifies jumps with switches up to $O(1)$
endpoint terms. Incomplete periods cost $O(p/R)=o(1)$ after
normalization. For spin, summation by parts with weights
$\log(1+1/n)$ gives the same error since centered partial sums are
$O(p)$. The local estimates in the proof of Theorem~\ref{eq:thmB} add
$o(1)$ for every selection. As $j\ge 2k+1$, one finite shift in $k$
puts every window in the cold regime. For fixed $b$ this shift is
a constant in the indexing algorithm.

Thus even rows give the full spin range and odd rows the full count
range. Vanishing errors transfer both limits and Cauchy tests from
the computable targets. On row $2i+1$ each observable converges exactly
when $q_{i,k}$ does, giving both reductions.
\end{proof}

\section{Reading the program from temperature alone}\label{sec:spectrum}

Use the critical four-cost model with $d_0=+1$. Put $k=2H$,
$L=L_*$ and $\gamma=D-\delta_c/4=(H-1)/2>1$. The direction test,
forward limits and bound in Theorem~\ref{env:scalar} hold at all
admissible scales. The converse uses the costs of Theorem~\ref{inv:joint}
($k=8$, $\gamma=3/2$, $L=260042.5$) with a different controller from
Section~\ref{sec:scans}.

\begin{result}[Direction from the position]\label{spec:decode}
For a sufficiently cold thermal jump, round $r_n=e^{a\beta_n}$ to the
nearest integer $n$. Its displacement and size satisfy
\begin{equation}\label{spec:marks}
 u_n=n^\gamma(a\beta_n-\log n)=-s_n x(b_n^*)+o(1),
 \qquad Y_n=n^L j(\beta_n)=R(2b_n^*)+o(1).
\end{equation}
The rounding and the sign $s_n=-\operatorname{sgn}u_n$ remain correct
under errors in $\beta_n$ of at most $\eta n^{-\gamma}/a$ for any fixed
$0<\eta<x(0)$. With infinitely many switches, a complete list of late
jump locations determines the entire word after the first such jump.
\end{result}

\begin{proof}
Theorem~\ref{act:power} gives \eqref{spec:marks}. By \eqref{act:cal},
$0<x(0)\le x(b_n^*)\le x(1/2)$. An error of at most $\eta$ in $u_n$
therefore preserves its sign eventually, and the perturbed $r_n$
differs from $n$ by $O(n^{1-\gamma})=o(1)$. By Theorem~\ref{act:sharp},
the recorded cells are exactly the switches. Each recovered sign
persists until the next recorded cell.
\end{proof}

\subsection{The simultaneous limits of words, positions and heat}

On $\Omega=\{-1,+1\}^{\mathbb N_0}$ let $\sigma$ denote the left shift.
For integer $N>0$ form the measures
\[
 \Lambda_N=\frac1N\sum_{i\ge1}\delta_{(i/N,\sigma^i s)},\qquad
 \mathcal J_N=\frac1N\sum_{n\ {\rm switching}}\delta_{(r_n/N,u_n,Y_n)} .
\]
Use a fixed sufficiently late cutoff in the second sum. Test the first
measure on cylinders times continuous functions of scale, and the second
on continuous functions of all three coordinates. Tests vanish outside
a compact subinterval of the positive scale axis.

\begin{result}[Complete description of the scaling limits]\label{spec:realize}
From every sequence $N\to\infty$ one can extract a subsequence with
$\Lambda_N\to dt\,\nu_t$, where $\nu_t$ is a measurable family of
shift-invariant probability measures on $\Omega$. Put
\[
 z(t)=\nu_t(s_0=+1),\qquad w(t)=\nu_t(s_0\ne s_1),\qquad
 p(t)=\frac{k}{t^k}\int_0^t v^{k-1}z(v)\,dv,\qquad
 X_t=x(p(t)/2).
\]
Along the same subsequence,
\begin{align}
 2b_{\lfloor Nt\rfloor}^*&\longrightarrow p(t),\label{spec:p}\\
 \mathcal J_N&\longrightarrow
 dt\,\frac{w(t)}2
 \left(\delta_{(-X_t,R(p(t)))}+\delta_{(X_t,R(p(t)))}\right),\label{spec:measure}\\
 N^{L-1}\!\!\sum_{e^{a\beta}\ge Nt}|j(\beta)|
 &\longrightarrow \int_t^\infty v^{-L}w(v)R(p(v))\,dv .\label{spec:tail}
\end{align}
The two function limits are locally uniform for $t>0$.
Conversely, one fixed integer magnet realizes \emph{every} such
measurable family along subsequences with $s_{N-1}=-1$, $s_N=+1$.
For the numerical limits the complete constraints are
\[
 0\le z\le1,\qquad 0\le w\le2\min(z,1-z),\qquad
 tp'=k(z-p)\quad\text{a.e.},
\]
with $z,w$ measurable and $p$ bounded and locally absolutely continuous.
\end{result}

\begin{proof}
Let $C_v(m)$ count starts of the word $v$ at indices $0\le i<m$.
Extract diagonally so that $C_v(\lfloor Nx\rfloor)/N$ converges for
every $v$ and rational $x\ge0$. The increments over an interval of
length $h$ lie in $[0,h+1/N]$, so convergence is locally uniform and
the limits have densities in $[0,1]$. The empty word has density one.
Summing over final letters preserves counts, and summing over initial
letters shifts the range by one. Thus off one null set the densities
are consistent cylinder probabilities defining stationary laws $\nu_t$.
Use a fixed stationary law on the exceptional set. This measurable
family gives the asserted test limits by step approximation.

Stationarity gives each directed change mass $w/2$, proving the
constraints on $z,w$. Conversely weights $z-w/2,1-z-w/2,w$ on the
constant plus and minus words and the stationary alternating law
realize any admissible pair. Integrating $(t^kp)'=kt^{k-1}z$ from zero
recovers the displayed $p$ uniquely by boundedness.

For $n=\lfloor Nt\rfloor$, the prefix identity of
Theorem~\ref{inv:both} gives $2n^kb_n^*=U_k(n)-U_H(n)$.
After division by $N^k$, the second term vanishes locally uniformly.
The first tends to $\int_0^t kv^{k-1}z(v)\,dv$ since its weights
integrate $kv^{k-1}$ over mesh intervals. Monotonicity and continuity
of the limit give uniform convergence on compact intervals by finite
partitions. Dividing by $(n/N)^k$ proves \eqref{spec:p}.

Apply \eqref{spec:marks} at the two directed changes starting at $n-1$.
Replacing $(n-1)/N$ by $r_n/N$ costs $o(1)$ by uniform continuity.
This gives \eqref{spec:measure}. Weight by $(n/N)^{-L}$ on compact
intervals away from zero, whose endpoints carry no limiting mass.
Beyond $AN$ the scaled tail is $O(A^{1-L})$ by boundedness of $Y_n$.
Monotonicity again gives local uniformity in \eqref{spec:tail}.

\paragraph{One controller for every family.}
A writer enumerates all rectangular binary arrays with $B$ rows of
length $P$, each infinitely often, by including a spare integer in
the enumeration. A reader starts at $A=1$ with a single plus sign.
Using the latest completed array, it repeats each row $A$ times in
order, advances the writer one elementary step and restarts at
$A(1+BP)$. Thus every array occurs at arbitrarily large starts.

To answer unary input $n$, stop at letter $n$. Store $A$ in unary,
accumulating its next value by adding one per emitted letter.
Rewinding rows and restoring the repetition counter cost at most a
constant times the preceding traversals. The reader and writer thus
use $O(n+1)$ pointer steps, simulated by sweeps in $O((n+1)^2)$
one-tape steps. Theorems~\ref{eq:thmA} and~\ref{act:sharp} permit $H=4$.

For integer $J\ge1$, average $\nu_t$ over successive intervals of
width $1/J$ in $[0,J]$. Approximate each average within $1/J$ on
cylinders of length at most $J$ by a cycle as in the proof of
Theorem~\ref{eq:thmB} and~\cite{A}. Concatenate long blocks in rational proportions
approximating their probabilities. Stationarity controls interior
starts, and at most $J-1$ starts per block cross a join.

Repeat the cycles to a common length $P$ and append two arbitrary
rows. Make rows $J-1,J$ (numbered from zero) entirely minus and plus,
respectively. At any occurrence with $A\ge J^2$, put $W=AP$ and
$N=A+JW$, an upward switch. For $|v|\le J$ and $0\le x\le J$,
\[
 \left|\frac{C_v(\lfloor Nx\rfloor)}N-\int_0^x\nu_t([v])\,dt\right|
 \le\frac{7+4x}{J}.
\]
Indeed, with $r=\lfloor Jx\rfloor$, moving the endpoint to $A+rW$
costs at most $(3+x)W$ starts. The prefix and two altered rows cost
at most $3W$. Each ordinary row costs at most $W/J+J\le2W/J$ including
joins. After normalization, replacing $W/N$ by $1/J$ over $r$ rows
costs at most $x/J$, and the last partial interval costs $1/J$.
Choosing successively later occurrences as $J\to\infty$ gives the
required family and all three limits.
\end{proof}

\section{A sharp bound on future heat from a single jump}\label{sec:thermal-envelope}

Consider the four-cost critical construction with $d_0=+1$.
Write $k=2H$ and $L=L_*$. At a switching index $N$, measure the
individual heat $Y_N=N^L j(\beta_N)$ and the heat released in a
subsequent interval, which includes the marked jump for all
sufficiently large $N$. For $1<T\le\infty$ put
\[
 B_N=a^{-1}\log(N-\tfrac12),\qquad
 K_N(T)=e^{a(L-1)B_N}
 \sum_{B_N\le\beta<B_N+a^{-1}\log T}|j(\beta)|.
\]
An infinite upper endpoint gives the entire remaining heat, and
$T=e^a$ gives a unit interval in inverse temperature. Define
\begin{equation}\label{env:upper}
 U_T(d)=\int_1^T t^{-L}R\bigl(\tfrac12+(d-\tfrac12)t^{-k}\bigr)\,dt,
 \qquad 0\le d\le1 .
\end{equation}

\begin{result}[Sharp heat envelope and rigidity]\label{env:scalar}
For any such magnet, every subsequential limit of
$(Y_N,K_N(T))$ along switches belongs to
\[
 \mathcal D_T=\{(R(d),K)\mid 0\le d\le1,\quad 0\le K\le U_T(d)\}.
\]
One fixed integer magnet attains this entire set as its set of
subsequential limits, for every $T$.
In the limiting description of Theorem~\ref{spec:realize}, let $d=p(1)$
and let $w(t)$ be the local switch frequency. Then
\begin{equation}\label{env:deficit}
 U_T(d)-K\ \ge\
 a\left(1-\frac{7k}{2(L+k-1)}\right)
 \int_1^T t^{-L}(1-w(t))\,dt .
\end{equation}
The coefficient is positive. Sharpness concerns the attainable
envelope. We make no optimality claim for the stability coefficient. The upper edge requires the stationary
law of the alternating word almost everywhere on $(1,T)$, and this
condition suffices. The lower edge holds precisely for zero switch
frequency almost everywhere there.
\end{result}

\begin{proof}
Write $u=x(b)$ and $v=x(c)$ for $0\le b<c\le1/2$.
We have $I_1(u)=1-b$ and
$0\le I_0(u)-I_1(u)\le1/4$. Hence $I_0(u)=3/(4u^4)$ gives
$3/4<u\le2$. Integration by parts yields
$uJ_1(u)=4I_1(u)+2\Phi(-u)$, so $1\le J_1(u)\le8$.
The same bounds hold at $v$. Since $-I_1'=J_1$ decreases,
$v-u\le(v-u)J_1(v)\le c-b$. Subtracting the two identities gives
\[
 u[J_1(u)-J_1(v)]
 =4(c-b)+2[\Phi(-u)-\Phi(-v)]+(v-u)J_1(v).
\]
The bracket on the right lies in $[0,v-u]$. Thus \eqref{act:cal} gives
\begin{equation}\label{env:lipschitz}
 a\le R(d)\le8a,\qquad
 a|d-e|\le |R(d)-R(e)|\le7a|d-e|\qquad(d,e\in[0,1]).
\end{equation}

Extract a further subsequence by Theorem~\ref{spec:realize}.
The first reading tends to $R(d)$. For $h_N=1-1/(2N)$ subtract
the tails \eqref{spec:tail} at $h_N$ and $Th_N$ and multiply by
$h_N^{L-1}$, omitting the second tail for $T=\infty$.
Local uniformity gives
\[
 K=\int_1^T t^{-L}R(p(t))w(t)\,dt,\qquad
 p(t)=t^{-k}\left(d+\int_1^t k v^{k-1}z(v)\,dv\right).
\]
Writing $b(t)=1/2+(d-1/2)t^{-k}$, stationarity gives
$|z-1/2|\le(1-w)/2$, hence
\[
 |p(t)-b(t)|\le \frac{k}{2t^k}
             \int_1^t v^{k-1}(1-w(v))\,dv .
\]
Use the constant $7a$ in \eqref{env:lipschitz} and interchange
integrals to get
\begin{align*}
 \int_1^T t^{-L}|R(p(t))-R(b(t))|\,dt
 &\le\frac{7ak}{2}\int_1^T v^{k-1}(1-w(v))
                 \int_v^T t^{-L-k}\,dt\,dv\\
 &\le\frac{7ak}{2(L+k-1)}\int_1^T v^{-L}(1-w(v))\,dv .
\end{align*}
Missing switches cost at least $a\int_1^T t^{-L}(1-w(t))\,dt$.
Subtraction proves \eqref{env:deficit}, with positive coefficient
since $L\ge10000M-D>9999M$ and $k=2H<2M$.
Equality at the upper edge requires $w=1$ almost everywhere.
Stationarity then forces equal mass on the two alternating phases,
giving $p=b$ and equality. Strict positivity of $R$ gives the lower
edge criterion.

For attainment let $\lambda_+,\lambda_-$ be the point masses on
the constant words and let $\alpha$ be the stationary alternating law.
For $0\le d,r\le1$ take the path
\begin{equation}\label{env:law}
 \nu_t=
 \begin{cases}
 d\lambda_++(1-d)\lambda_-,&0<t<1,\\
 r\alpha+(1-r)(\lambda_++\lambda_-)/2,&t>1 .
 \end{cases}
\end{equation}
It has $p(1)=d$ and $w=r$, $z=1/2$ to the right of the mark.
Its readings are $(R(d),rU_T(d))$, including $r=0$.
The forced switch at the mark has no effect on the limiting
densities. In fact the marked jump contributes
$(1-1/(2N))^{L-1}Y_N/N=O(1/N)$ to $K_N(T)$. The single table of Theorem~\ref{spec:realize} realizes
all these paths.
\end{proof}

\subsection{The range and complexity of convergence}\label{sec:thermal-computable}

The two-number region allows a single physical table to serve all
computations. Only the indices at which the heat is sampled vary.
A point in the plane is limit-computable if it is the limit of a
computable sequence of rational pairs, with no rate required.

\begin{result}[One table for all effective thermal readings]\label{env:effective}
The integer magnet of Theorem~\ref{spec:realize} admits a computable
array of marked switches $N_{e,i}$, increasing in $i$ on each row.
The intervals $[B_{N_{e,i}},B_{N_{e,i}}+1]$ are pairwise disjoint
and each contains only finitely many thermal jumps. For every fixed
computable $T>1$, and for $T=\infty$, the limits on convergent rows
of
\[
             \bigl(Y_{N_{e,i}},K_{N_{e,i}}(T)\bigr)_{i\ge0}
\]
are precisely the limit-computable points of $\mathcal D_T$.
Allowing arbitrary computable increasing sequences of marked switches
does not enlarge this set. Each of the three sets of row indices
giving convergence of the first reading, the second reading, or the
pair is $\Pi^0_3$-complete under computable many-one reductions.
In particular the entire statement holds using just the disjoint
unit intervals, by taking $T=e^a$.
\end{result}

\begin{proof}
\emph{Scope of effectivity.}
We fix the sampling array and, for each convergence problem, the
computable horizon or infinity. The construction can discard a
fixed initial segment. It requires neither a cutoff computable
uniformly in an input program nor an effective rate of convergence.
No finite tolerance decides row convergence.

\emph{Calibration.}
For the integer costs, $a=1$, $k=8$ and $L=260042.5$.
By \eqref{env:lipschitz} and $U_T(d)\ge\int_1^T t^{-L}\,dt>0$,
\[
       F_T(d,r)=(R(d),rU_T(d))
\]
is a homeomorphism of the unit square onto $\mathcal D_T$.
Both directions preserve limit-computability. We detail the rational
approximations, since the physical errors need no effective rate.

At stage $n$ use rational left sums on $n$ subintervals, square roots
rounded up to mesh $1/n$, $(1+x/n)^n$ for $e^x$ and the integral
of $4/(1+t^2)$ on $[0,1]$ for $\pi$. Integrate the Gaussian from zero
and add $1/2$ to obtain $\Phi$. Subtract the integrals over $[0,1]$ from
$I_0(x)=3/(4x^4)$ and $J_0(x)=3/x^5$ to approximate $I_1,J_1$.
For $x(b)$ minimize the absolute residual on a uniform grid of
$[1/2,2]$ with $n$ subdivisions. Similarly invert $R$ on $[0,1]$.
These approximations converge along converging inputs. Indeed,
compactness gives uniform convergence of the integrands from this
property at the preceding step, and every cluster point of grid
minimizers solves the unique limiting equation for inputs in range.

For $U_T(d)$ substitute $v=1/t$ and integrate
$v^{260040}\sqrt v\,R(1/2+(d-1/2)v^8)$ from $1/T$ to one.
Use converging rational endpoints in $[0,1]$, with $1/\infty=0$.
Division by the resulting positive limit recovers $r$, using a default
value at any zero denominator. This proves the claim.

\emph{Necessity.}
Write $w_m$ for the switch indicator. Clip the stage-$N$ approximation
$R_N$ to $[0,8]$ and put $\omega_N(v)=v^{260042}\lceil N\sqrt v\rceil/N$. For finite $T$ take computable rationals $q_N\to T$ and
$M_N=\lceil|Nq_N|\rceil$. For infinity take $M_N=N^2$. Then
\[
 Y_N=R_N(2b_N^*)+o(1),\qquad
 K_N(T)=\frac1N\sum_{N<m\le M_N}w_m\omega_N(N/m)R_N(2b_m^*)+o(1).
\]
Indeed \eqref{spec:marks} and uniform approximation give vanishing
error on bounded scale intervals. Shifting the cutoffs there changes
$o(N)$ terms of size $O(1/N)$. Beyond $AN$ both tails are $O(1/A)$
by comparison with $N^{-1}\sum_{m>AN}(N/m)^2$. These finite sums are
rational and computable from $N$ by \eqref{act:prefix}. Thus convergent
computable samples have limit-computable limits.

\emph{Simultaneous realization.}
Simulate program $e$ on successive natural inputs. At tick $i$ allow
$i$ steps on the current input and advance by at most one input upon
completion. Decode the last completed output as a pair $q_{e,i}$ of
rationals clipped to the unit square, initially $(0,0)$. Every computable
sequence in the rational square has a total program and hence a row
with finite repetitions, preserving
limits and divergence.

In diagonal order of $(e,i)$, at index $j$ put $J=j+1$. Search for
an upward switch $N\ge8(N_{\rm prev}+1)$ satisfying the count bound
in the proof of Theorem~\ref{spec:realize} for \eqref{env:law} with
$(d,r)=q_{e,i}$ at every $x=m/N$, $0\le m\le NJ$, and $|v|\le J$.
This finite rational test succeeds arbitrarily late by the array
construction. Initialize above a fixed cold cutoff, whose existence
suffices for computability. The spacing separates the unit intervals.
Each contains its marked jump and meets only finitely many cells.

For every fixed horizon,
\begin{equation}\label{env:tracking}
 (Y_{N_{e,i}},K_{N_{e,i}}(T))=F_T(q_{e,i})+o(1)
 \qquad(j\to\infty).
\end{equation}
Indeed every subsequence has a further one with converging parameters.
The mesh bounds then give convergence of cylinder counts on compact
intervals to those of the limiting law \eqref{env:law}.
Equations~\eqref{spec:p}--\eqref{spec:tail} give the asserted readings.
The inverse calibration thus supplies a row for every limit-computable
point of $\mathcal D_T$.

\emph{Complexity.}
The rational approximations to $F_T(q_{e,i})$ have vanishing error
uniformly over the square. By \eqref{env:tracking}, each convergence
test reduces to a rational Cauchy condition, hence belongs to $\Pi^0_3$.

For hardness fix a computable predicate $P$ and a test
$\forall x\,\exists y\,\forall z\,P(b,x,y,z)$ on the input $b$.
At stage $s$ let $h_s(x)$ be the least $y\le s$ passing all checks
$z\le s$, or $s+1$ if there is none. A true test at $x$ makes this
candidate eventually constant, while a false one makes it tend
to infinity. Set $c_s=2^{-(x+1)}$ for the least $x\le s$ with
$h_s(x)\ne h_{s-1}(x)$, using zero if none changes or if $s=0$.
Output $(0,0)$ and then $(c_s,c_s)$ at every stage.
If the test holds, $c_s\to0$. Otherwise $c_s$ stays bounded below
by a positive number infinitely often. The strict decrease of $R$
and the uniform positive lower bound for $U_T$ now give divergence
in both coordinates in the latter case and convergence in the former.
The program index is computable from $b$. This proves all three
hardness assertions.
\end{proof}

\section{How far can a single program survive past the threshold?}
\label{sec:sparse}

Beyond $\delta_c$ the alternating program fails. A sparse program can
survive up to an endpoint that no computable sequence of rationals
converges to.

Fix the cap, scales and an infinitely switching controller as in
Theorem~\ref{act:sharp}. Use the four-cost family
\begin{equation}\label{sp:family}
 \Gamma_+=10000b,\qquad \Gamma_-=\Gamma_++2(b-Ha)+a\lambda,
 \qquad B_\pm=10101b,\qquad 0\le\lambda\le1 .
\end{equation}
Thus $d_0=+1$ and $\delta=\delta_c+\lambda$. All parameters are fixed
during any one temperature scan. Call a scan \emph{faithful} if, from
some cell onward, the signs at $r=n+1/2$ are $s_n$, each switching cell
has exactly one simultaneous jump, and there are no other magnetic or
thermal jumps. Define
\[
 S_N=\sum_{i<N}z_i,\qquad
 d^+=\limsup_{N\to\infty}\frac{\log(1+S_N)}{\log N},
 \qquad \lambda_*=\sup\{\lambda\in[0,1]\mid\text{the scan is faithful}\}.
\]

Thus $d^+$ is the zeta-dimension of the set of positive
preferred indices~\cite[Theorem~2.1]{Doty}. Here $\lambda$ varies
continuously, even when the scales are integral.

\begin{result}[The endpoint of a fixed program]\label{sp:endpoint}
One has $\lambda_*=1-d^+$. Every $\lambda<\lambda_*$ is faithful.
For every $\lambda>\lambda_*$ infinitely many prescribed changes from
$+$ to $-$ have an entire cell of positive magnetization with neither
jump. Thus requiring only the correct late thermal jump counts in each
cell gives the same endpoint.

At any fixed admissible $H\ge4$ and $a,b$, the possible $\lambda_*$ are
exactly the lower limits of computable sequences of rationals in $[0,1]$.
One family with $H=4$, $a=1$, $b=26$ and all entries but $\Gamma_-$
fixed integers has a non-limit-computable endpoint.
\end{result}

We study temperature scans, without asserting a singularity in the coupling.

\subsection{The sharp number of preferred signs}

With $b_n^*$ from \eqref{act:prefix}, put $W_n=n^{2H}b_n^*$,
$\nu=(H-1)/2$. The cap supplies a fraction $Q_n=n^\lambda b_n^*$
of the required positive weight, leaving $\eta_n=1-Q_n$.

\begin{result}[Sparse signs and their heat]\label{sp:heat}
Let $0<\lambda<1$ and $\alpha=1-\lambda$. If eventually
$\eta_n\ge c n^{-\epsilon}$ for some $c>0$ and $0\le\epsilon<\alpha$,
the scan is faithful. At its switching cells,
\begin{align}
 -s_n n^\nu\log(e^{a\beta_n}/n)&\sim\sqrt{2\log(n^\lambda/\eta_n)},\label{sp:shift}\\
 j(\beta_n)&\sim a n^{-p_0^*-\delta+\nu}\eta_n
                    \sqrt{2\log(n^\lambda/\eta_n)} .\label{sp:j}
\end{align}
If $\limsup Q_n>1$, infinitely many $+$ to $-$ cells are entirely
positive with neither jump. In particular, faithfulness requires
\begin{equation}\label{sp:max}
 \limsup_{N\to\infty} S_N/N^\alpha\le
 A_*=\frac{2H-\lambda}{H(1-\lambda)} .
\end{equation}
For every rational $\lambda$ in this range, a faithful unary quadratic-time
program attains equality as a limit and has $\sim 2A_*N^\alpha$ jumps
through cell $N$ in the cold tail. This jump count is also sharp.
At $\lambda=1$ every sufficiently late $+$ to $-$ cell is entirely
positive with neither jump.
\end{result}

\begin{proof}
The sampler and coexistence estimates of Theorem~\ref{act:sharp}
apply before restricting $\delta$. In \eqref{sp:family}, uniformly
in cell $n$,
\[
 C=C_++C_-\sim\tfrac12 n^{-p_0^*},\qquad
 C_-/C=n^{-\delta}(1+O(n^{-1})),\qquad |C_\pm'|=O(C_\pm).
\]
Since $f=C A_0-C_-$, the bound on $h_*+f$ gives
$-n^\delta h_*/C=A-1+O(n^{-1})$, where $A=n^\delta A_0$.
Off coexistence the left side has the sign of the magnetization.

\paragraph{What the cap supplies.}
In either family, call a cell endpoint weak if its target
($s_{n-1}$ on the left, $s_n$ on the right) is $-d_0$. Then
\begin{equation}\label{sp:cap}
\begin{aligned}
 A_0&\ge(1-O(n^{-1}))n^{-2M}W_n-O(n^{-2M})
      &&\text{throughout the cell},\\
 A_0&=(1+O(n^{-1}))n^{-2M}W_n+O(n^{-2M})
      &&\text{at a weak endpoint}.
\end{aligned}
\end{equation}
The equality also holds throughout a cell with $z_{n-1}=z_n=0$.

Freeze the sampler at cost $O(X^2)=O(n^{-2M})$ in value and derivative.
For $l\ge1$ put $i=\lfloor l^{1/H}\rfloor$, $j=\min(i+1,n)$.
Below ${\ell_{\rm cap}}=n^H$ use index $i$. From ${\ell_{\rm cap}}$ onward use $n$ on
$k/l\le1/(n+1)$ and $n-1$ otherwise, or just the target at a cell edge.
Any error requires $|k/l-q|\ge1/(8j^2)$ by the short cutoff $1/(i+1)$,
the outer cutoffs $1/n,1/(n+2)$ or the inner cutoff at an edge.
Since $q\le1/j$, the error probability is $O(e^{-c_1 l/j^3})$,
summable with polynomial factors as $j^4\le16l$. For a constant $B$ depending only on the scales, the weights and scores satisfy
\[
 w_l=l p_0^2(1-p_0)^{l-1}\lesssim l n^{-2M},\qquad
 |w_l'/w_l|\le B(2+l p_0),\qquad \text{count score}=-a(k-lq).
\]
Thus replacements cost $O(n^{-2M})$ also after differentiation.
For $l<{\ell_{\rm cap}}$, $w_l=(1+O(n^{-1}))l n^{-2M}$, proving \eqref{sp:cap}.

\paragraph{Crossings.}
Under the slack hypothesis put $u=c n^{-\epsilon}/8$. Then
$A\le1-4u$ at weak edges and in negative nonswitching cells,
while $A_0\to1$ at strong edges and in positive nonswitching cells.
Hence $h_*$ has a zero in every switching cell and nowhere else. Put
\[
 x=-s_n n^{H/2}\frac{1/(n+1)-q}{\sqrt{q(1-q)}}
   =-s_n n^{H/2}\frac{r-n}{(n+1)\sqrt r}
   =-s_n n^\nu\log(r/n)(1+O(n^{-1})).
\]
At zeros $x\to\infty$. For $x$ bounded above, lengths
${\ell_{\rm cap}}\le l\le2{\ell_{\rm cap}}$ alone give $A\gtrsim n^\lambda$
by the normal approximation below, contradicting $A=1+O(n^{-1})$.

At and between candidate zeros, monotonicity of $q$ gives
$a\ell_{\rm cap} s_n(q-1/(n+1))\ge n+3B$, since $\nu>1$.
On the substituted preferred event for $l\ge {\ell_{\rm cap}}$ the count score times $s_n$
is at least $(n+3B)l/{\ell_{\rm cap}}$. As $\ell_{\rm cap}p_0\le1$, the combined oriented
score is at least $n$. The short contribution to $A$ is at most
$1-6u$ with bounded derivative. Absorbing the replacement errors
$O(n^{1+\delta-2M})$ gives
\[
 s_n A'\ge n(A-1+4u).
\]
Hence $e^{-s_n n\beta}(A-1+4u)$ is nondecreasing in direction $s_n$.
As $A=1+O(n^{-1})$ at both ends, $1-u\le A\le2$ throughout and
$s_n A'\ge nu$.
Consequently $s_n f'\gtrsim Cn^{-\delta}nu$ dominates the
$O(JX^{16000}+X^{17000})$ errors in the pinned secants of
Section~\ref{eq:equilibrium}. These exclude two zeros and give
$j(\beta_n)\sim2|f'(\beta_n)|$ at the unique zero.
Thermal regularity excludes further jumps.

\paragraph{Resolving the small tail.}
Along switching cells with $x\to\infty$, put
$\rho=\lambda+\epsilon<1$, $V=\sqrt{nq(1-q)}=1+O(n^{-1})$. We need
\begin{align}
 n^{\delta_c}A_0&=b_n^*+I_1(x)+o(n^{-\rho}),\label{sp:mean}\\
 s_n n^{\delta_c-\nu}A_0'/a&=VJ_1(x)+o(n^{-\rho}).\label{sp:der}
\end{align}
Here the prime denotes differentiation in $\beta$. The short part contributes $b_n^*+O(n^{-1})$ and $O(n^{-\nu})$,
respectively. For $v=l/{\ell_{\rm cap}}\ge1$ put $\sigma=\sqrt{lq(1-q)}=n^\nu V\sqrt v$
and $Z=(k-lq)/\sigma$. The preferred event is $Z\le-x\sqrt v$ for
$s_n=+1$, $Z>x\sqrt v$ otherwise. Its probability and the expectation
of $-s_n Z$ on it differ from $\Phi(-x\sqrt v)$ and $\phi(x\sqrt v)$
by $O((1+\log\sigma)/\sigma)$ uniformly. For one Bernoulli variable $U$ the
Berry--Esseen factor is
\[
 \frac{\E|U-q|^3}{\sqrt l\,[q(1-q)]^{3/2}}
 =\frac{q^2+(1-q)^2}{\sqrt{lq(1-q)}}\le\frac1\sigma ,
\]
uniformly even as $q\to0$. Integrate the
Berry--Esseen distribution error $O(1/\sigma)$ by parts on
$|Z|\le 1+2\log\sigma$. The remaining first moments cost $O(1/\sigma)$
by bounded exponential moments of $\pm Z$, directly from the binomial
generating function.

Now $n^{\delta_c}w_l=(v/{\ell_{\rm cap}})(1+O((1+v)/n))$ and the normalized
length score is $O((1+v)n^{-\nu})$. On each mesh interval
$[v-1/{\ell_{\rm cap}},v)$ the two normalized summands times ${\ell_{\rm cap}}$ therefore differ
from the integrands of $I_1,VJ_1$ by $O((1+v)^4/n)$, using
$x=O(n^\nu)$ and bounded Gaussian derivatives. Discard $l={\ell_{\rm cap}}$ at cost
$O(1/{\ell_{\rm cap}})$. Both errors also decay as $O(e^{-c_2 v})$ by the binomial
tail bound for $x\ge1$, Cauchy--Schwarz and Gaussian decay.
Interpolating the two bounds with any power between $\rho$ and $1$
and integrating proves \eqref{sp:mean}--\eqref{sp:der}.

At coexistence $I_1(x)\sim n^{-\lambda}\eta_n$. Mills' bounds and
$v^{3/2}\le e^{2(v-1)}$ for $v\ge1$ give, for $x>2$,
\[
 \frac{2\phi(x)}{x(x^2+1)}\le I_1(x)\le J_1(x)/x
 \le\frac{2\phi(x)}{x(x^2-4)} .
\]
Thus $I_1(x)\sim2\phi(x)/x^3$ and $J_1(x)\sim2\phi(x)/x^2$.
Taking logarithms gives \eqref{sp:shift}. By \eqref{sp:der},
$s_n f'\sim(a/2)n^{-p_0^*-\delta+\nu}\eta_n x$, since the
coefficient derivatives cost $O(Cn^{-\delta})$. This proves \eqref{sp:j}.

\paragraph{Obstruction and counting.}
Write
\[
 W_n=\sum_{i<n}c_i z_i,\quad
 c_i=\sum_{i^H\le l<(i+1)^H}l
     =H i^p+O((1+i)^{p-1}),\qquad p=2H-1 .
\]
By \eqref{sp:cap}, $Q_n\ge1+\eta$ for fixed $\eta>0$ forces
positive spin throughout the cell. If $\lambda=1$ every $+$ to $-$
cell has $Q_n\ge n^{1-2H}c_{n-1}=H+o(1)$.

For $0<\lambda<1$, an excess $Q_n\ge1+\eta$ persists through
preferred steps, since
$c_n>(1+\eta)((n+1)^{2H-\lambda}-n^{2H-\lambda})$ eventually.
Since $Q_n$ decreases across weak steps, infinitely many excesses
force infinitely many at $+$ to $-$ changes.

Since $\sum_{i<n}O((1+i)^{p-1})=O(n^p)=o(n^{p+\alpha})$,
faithfulness implies
$V_n=\sum_{1\le i<n}i^p z_i\le(1+o(1))n^{p+\alpha}/H$.
Summation by parts gives
\[
 S_N-z_0=(N-1)^{-p}V_N+
 \sum_{i=2}^{N-1}\bigl((i-1)^{-p}-i^{-p}\bigr)V_i
 \le\left(\frac{1+p/\alpha}{H}+o(1)\right)N^\alpha .
\]
Each positive sign accounts for at most two changes.

\paragraph{Attainment.}
For rational $\lambda$ put $\epsilon=\alpha/2$ and prescribe, after
a finite prefix,
\[
 z_i=F(i+1)-F(i),\qquad
 F(i)=\left\lfloor A_*(i^\alpha-i^{\alpha-\epsilon})\right\rfloor .
\]
The underlying function is eventually increasing with derivative
tending to zero, so the rounded increments are zeros and isolated
ones. Summation by parts gives
\[
 Q_n=1-\frac{H A_*(\alpha-\epsilon)}{p+\alpha-\epsilon}
                 n^{-\epsilon}+O(n^{-\alpha}).
\]
Indeed each power $i^\rho$ contributes
$H\rho n^{p+\rho}/(p+\rho)+O(n^{p+\rho-1})$ to $W_n$
before its coefficient. Rounding costs $O(n^p)$ by monotonicity of
$c_i$, proving the slack and both limits.

For the quadratic controller write $\alpha=P/Q$, $A_*=U/V_0$
with positive integers. Test for an integer $F(i)<k\le F(i+1)$.
For $k>0$, $k\le F(i)$ means
\[
 (2U)^{2Q} i^P\ge(U+\sqrt{U^2+4UV_0k})^{2Q},
\]
a fixed integer test after expansion, sign check and squaring.
For large fixed $d$ take the least power of two $B\ge2$ with
$i<B^{Qd}$. Then $F(i+1)<B^{U+1+dP}$. Repeated halving extracts
the radix-$B$ digits in $O(i+1)$ counter steps. Each test uses a
fixed number of digit operations, each costing $O(B^h)$ unit
steps for an absolute $h$ by school arithmetic. Choose $d$ so
$h+U+1+dP\le Qd$. Exhaustive search takes $O(B^{Qd})=O(i+1)$
counter steps, hence quadratic time on one tape.
\end{proof}

For $H=4$, $a=2$, $b=52$, $\lambda=1/2$ all costs are integers
and the extremal count is $(15/2+o(1))\sqrt N$ jumps.
Reversing the correction in $F$ preserves the leading count of
prescribed signs but gives $Q_n=1+c n^{-\epsilon}+O(n^{-\alpha})$
with $c>0$, forcing eventual positive magnetization everywhere.

\subsection{Classification of the endpoints}

\begin{proof}[Proof of Theorem~\ref{sp:endpoint}]
If $0<\lambda<1-d^+$, then $Q_n=O(n^{\lambda-1}S_n)=o(1)$,
so Theorem~\ref{sp:heat} applies with constant slack. If
$1-d^+<\lambda<1$, the count violates \eqref{sp:max}. Its proof
shows that $\limsup Q_n>1$, giving infinitely many missing switches.
The cases $\lambda=0,1$ follow from Theorems~\ref{act:sharp}
and~\ref{sp:heat}, respectively.

For a fixed controller and $N\ge2$, approximate $1-\log(1+S_N)/\log N$
within $1/N$ and clip to $[0,1]$. Conversely, for any computable
rationals $q_j\in[0,1]$, apply the independent block construction
in Section~\ref{sec:extinction} to $e_j=\delta_c+q_j$.
By the elementary count identity there, its upper weight exponent
is $2H-\liminf q_j=2H-1+d^+$, so $\lambda_*=\liminf q_j$.

For the noncomputable example let $y_{i,t}$ be the first coordinate
of $q_{i,t}$ in Section~\ref{sec:thermal-computable}. Define
\[
 L(i,t)\iff \lceil|8^{i+1}y_{i,t}+1|\rceil\bmod 8\le3,\qquad
 \theta=\sum_{i:\,L(i,t)\ {\rm infinitely\ often}}4\cdot8^{-i-1}.
\]
No row $i$ tends to $\theta$. Otherwise the test eventually reports
whether digit $i$ is zero, since the scaled tail is at most $4/7$.
This contradicts the choice of that digit. The rows cover all
limit-computable values in $[0,1]$.

To obtain upper limit $\theta$, enumerate all pairs $(m,t)$.
Report the sum of $4\cdot8^{-i-1}$ over $i<m$ witnessed by $L(i,s)$ with
$m\le s\le m+t$, at $t=0$ and whenever a new index is witnessed.
Report zero otherwise. Each $m$ gives finitely many nonzero reports,
the last update includes every true index below $m$, and each false
index vanishes for large $m$. The geometric tail proves the claim.
Complementing the reports realizes the non-limit-computable
$\lambda_*=1-\theta$ at the stated scales.
\end{proof}

\section{When magnetic transitions disappear}\label{sec:extinction}

A missed jump can reappear much later in a cell requesting no change.
The upper and lower growth exponents of one prefix weight determine
the supremum of faithfulness and the threshold for eventual
magnetic locking. These are statements about the cold tail of
classical temperature scans. The quantum phase diagrams of Bausch,
Cubitt and Watson~\cite{BCW} and the quantum coupling transition of
Purcell, Li and Cubitt~\cite{PLC} pose different questions. We do
not assert a pressure singularity as a function of the cost.

Fix admissible scales, cap, preferred sign $d_0$ and an infinitely
switching program. Then $W_n=n^{2H}b_n^*\to\infty$. Define
\begin{equation}\label{ext:exponents}
\begin{aligned}
 \gamma_-&=\liminf_{n\to\infty}\frac{\log W_n}{\log n},&
 \gamma_+&=\limsup_{n\to\infty}\frac{\log W_n}{\log n},\\
 \delta_{\rm e}&=2M-\gamma_-,&
 \delta_{\rm f}&=2M-\gamma_+ .
\end{aligned}
\end{equation}
We say that the magnet \emph{locks} if, at all sufficiently large
$\beta$, the field derivative at zero exists and has sign $d_0$.

\begin{result}[Faithfulness and extinction]\label{ext:main}
In the four-cost family \eqref{sp:family}, with $d_0=+1$, the supremum
of the faithful gaps is $\delta_{\rm f}$. In either family of
Theorem~\ref{act:sharp}, there are infinitely many zero-field magnetic
jumps if $\delta<\delta_{\rm e}$, and the magnet locks if
$\delta>\delta_{\rm e}$. The endpoints satisfy
\begin{equation}\label{ext:triangle}
 \delta_c\le\delta_{\rm f}\le\delta_c+1,\qquad
 \delta_{\rm f}\le\delta_{\rm e}\le 2M .
\end{equation}
The possible pairs in \eqref{ext:triangle} are exactly
\begin{equation}\label{ext:range}
 \bigl(\liminf_j e_j,\ \limsup_j e_j\bigr),\qquad
 e_j\in\mathbb Q\cap[\delta_c,2M],\qquad
 \liminf_j e_j\le\delta_c+1,
\end{equation}
where $(e_j)$ is any computable sequence. Every such pair is realized
by a unary quadratic-time program at the prescribed cap. In particular,
all rational pairs in the region occur.

At $\delta=2M$ every infinitely switching program locks. At any rational
$\delta_{\rm e}\in(\delta_c,2M)$ there are examples with the same
two endpoints that lock at equality and examples with infinitely many
magnetic jumps there. Thus $2M$ is the sharp inclusive threshold for
locking all infinitely switching programs.
\end{result}

\begin{proof}
For $k=2H-1$, recall $W_n=\sum_{i<n}c_i z_i$ with
$c_i=H i^k(1+O(i^{-1}))$. Thus $\gamma_+\ge k$ and $W_n\lesssim n^k S_n$.
Conversely $W_{2^{j+1}}$ bounds the count in $[2^j,2^{j+1})$ by
$O_\epsilon(2^{j(\gamma_+-k+\epsilon)})$ for every $\epsilon>0$.
Summing yields $\gamma_+=k+d^+$, proving \eqref{ext:triangle} and,
by Theorem~\ref{sp:endpoint}, the faithful endpoint.

\paragraph{The extinction test.}
By Theorem~\ref{act:sharp} take $\delta>\delta_c$. In either family,
with proxy costs in the second, $C=C_++C_-\sim n^{-p_0^*}/2$ and
$n^\delta C_{-d_0}/C\to1$. Since $p_0^*+\delta\le10100M$, the
$O(X^{17000}+e^{-3K})$ error in $h_*+f$ gives uniformly
\begin{equation}\label{ext:field}
 -\frac{d_0 n^\delta h_*}{C}=n^\delta A_0-1+o(1).
\end{equation}
A positive left side gives sign $d_0$, a negative one gives $-d_0$,
and a zero gives a magnetic jump.

Put $\xi=2M-\delta$, $Q_n=W_n/n^\xi$. As $W_n\to\infty$,
\eqref{sp:cap} implies
\begin{equation}\label{ext:test}
\begin{aligned}
 n^\delta A_0&\ge(1-o(1))Q_n &&\text{throughout cell $n$},\\
 n^\delta A_0&=(1+o(1))Q_n &&\text{at its weak endpoints}.
\end{aligned}
\end{equation}
At preferred endpoints $A_0\to1$ by the same sampler estimate.
Thus $\liminf Q_n>1$ forces locking, including $\xi<\gamma_-$ and
all $\xi\le0$.

If $\liminf Q_n<1$, then $0<\xi<2H$. Choose $\epsilon>0$ with
$Q_n<1-2\epsilon$ infinitely often. Across a preferred step,
$Q_i\ge1-2\epsilon$ implies $Q_{i+1}\ge1-2\epsilon$ for all large
$i$ since $c_i/i^{\xi-1}\to\infty$. Thus, for the last weak index
$m\le n$, either $m=n$ or $Q_{m+1}<1-2\epsilon$, whence
$Q_m=(1+1/m)^\xi Q_{m+1}<1-\epsilon$ in the latter case.
These $m$ tend to infinity. Their right endpoints and later preferred
ones have opposite signs. Continuity of $h_*$ forces recurrent jumps. This
covers $\xi>\gamma_-$, when $\liminf Q_n=0$. Both strict tests apply
at equality of exponents, leaving $\liminf Q_n=1$ open.

\paragraph{Realizing the region.}
After rescaling $e\mapsto(e-\delta_c)/(2H)$, the two limits in
\eqref{ext:range} have the familiar left-$\Sigma^0_2$ and
left-$\Pi^0_2$ descriptions for lower and upper densities
\cite[Section~5]{DJS}, with the additional bound on the first.
The task here is to realize both exponents of a weighted prefix
within the quadratic time budget.
For necessity use the computable rationals ($n\ge2$)
$2M-\lfloor\log_n((1+W_n)^n)\rfloor/n$, clipped to $[\delta_c,2M]$.
Integer comparisons suffice and the rounding error is at most $1/n$.

Conversely run a counter program computing $2M-e_i$ in order.
At stage $j\ge1$ allow $j$ steps for the next output, advancing
by one only on success. Repeat the latest answer (initially zero)
and raise it to $1/j$ if smaller. The resulting $q_j$ have the
desired $v=\liminf q_j$, $u=\limsup q_j\ge k$ since each output
persists for a finite positive time. Set $m_1=2$, $w_0=0$ and
\begin{align*}
 r_j&=\max\{0,\min\{m_j-1,\lfloor(q_j-k)m_j\rfloor\}\},\\
 w_j&=\max\{w_{j-1},k m_j+r_j\},\\
 m_{j+1}&=\max\{m_j+2,\lceil w_j/q_j\rceil\}.
\end{align*}
Use preferred signs precisely on $[N_j,N_j+2^{r_j})$, $N_j=2^{m_j}$.
The blocks are disjoint, each contributing $\asymp2^{k m_j+r_j}$.
Thus $\log_2 W_{N_{j+1}}=w_j+O(\log(j+1))$. Since
$q_jm_j-1\le k m_j+r_j\le\max(k,q_j)m_j$ and $m_j\ge2j$,
\[
 0\le q_jm_{j+1}-w_j\le2q_j+1,\qquad
 \frac{\log W_{N_{j+1}}}{\log N_{j+1}}=q_j+o(1).
\]
Between starts $w_j\le(u+o(1))m_j$ bounds the numerator in base
two up to $O(\log(j+1))$. Inside a block the denominator varies by
$O(1)$ and the numerator never decreases. Afterward the ratio
decreases to $q_j+o(1)$. Hence $(\gamma_-,\gamma_+)=(v,u)$.

The two highest set bits in the binary expansion of $n$ suffice.
The highest position must equal $m_j$ and any second position
must lie below $r_j$.
Repeated halving finds both in linear counter time. Stop the recursion
above $\lfloor\log_2 n\rfloor$. All bounded simulations and integer
arithmetic then cost polynomially many counter steps in $\log(n+2)$,
since unit-step counters and hence output codes stay polynomially
bounded. One-tape simulation takes $O((1+n)^2)$ time.

\paragraph{Two outcomes at the same endpoints.}
For rational $0<v<2H$ take preferred blocks
$[N_j,N_j+\lfloor N_j/2\rfloor)$ with
$N_{j+1}\asymp N_j^{2H/v}$, starting sufficiently late. Then
\[
 W_{N_{j+1}}\sim D_H N_j^{2H},\qquad D_H=\frac{(3/2)^{2H}-1}{2},
\]
by summing lengths, since earlier blocks contribute $o(N_j^{2H})$.
At $\xi=v$, $Q_n$ decreases between blocks. Inside, it is at least
$(1-o(1))Q_{N_j}$ for $n=N_j+o(N_j)$ and diverges after any fixed
positive fraction. Thus $\gamma_-=v$, $\gamma_+=2H$ and
$\liminf Q_n=\liminf Q_{N_j}$. In particular
$N_{j+1}=\lceil cN_j^{2H/v}\rceil$ gives $D_H/c^v$ for this lower limit.
For positive rational $c$ the recursion fits the unary budget by
binary search with integer powers on $O(\log(n+2))$ bits.

A simpler quadratic controller uses $N_j=2^{a_j}$ with
$a_{j+1}=\lfloor(2H/v)a_j\rfloor+h$ for integer $h\ge0$.
Use the same two-bit test with $r_j=a_j-1$. The lower limit lies between
$D_H2^{-hv}$ and $D_H2^{(1-h)v}$. Thus $h=0$ gives locking and
large $h$ gives recurrent jumps at the same $\delta_{\rm e}=2M-v$,
both with $\delta_{\rm f}=\delta_c$.
\end{proof}

\paragraph{A second noncomputable endpoint.}
Interleave $\delta_c$ with $\delta_c+1+q_j$ in \eqref{ext:range},
using the base-eight reports of Section~\ref{sec:sparse} with upper
limit $\theta$. This fixes $\delta_{\rm f}=\delta_c$ while
$\delta_{\rm e}=\delta_c+1+\theta$ is not limit-computable.
Formula \eqref{sp:family} remains admissible for $0\le\lambda\le2H$,
with every entry but $\Gamma_-$ fixed at an integer.

\paragraph{A delayed reversal at a predictable temperature.}
Use preferred signs only at $N_1=2$, $N_{j+1}=2^{N_j}$. Repeated
doubling with a cutoff at $n+1$ preserves the unary budget, since
the successive powers grow at least geometrically. Just after
and before these pulses one finds $\gamma_+=2H-1$, $\gamma_-=0$,
so magnetic jumps recur at every $\delta<2M$. For
$\delta_c+1\le\delta<2M$ put
\[
 R_j=W_{N_j+1}^{1/(2M-\delta)}
     \sim (H N_j^{2H-1})^{1/(2M-\delta)} .
\]
Each late pulse cell has a magnetic jump since $Q_{N_j}\to0$ and
its endpoints have opposite signs. In cells $N_j+1,\ldots,N_{j+1}-1$
we have $Q_n=(R_j/n)^{2M-\delta}$, $\liminf R_j/N_j>1$ and
$R_j/N_{j+1}\to0$. For small fixed $\epsilon>0$, \eqref{ext:test}
keeps sign $d_0$ up to $(1-\epsilon)R_j$. Beyond $(1+\epsilon)R_j$
both targets are weak, so \eqref{sp:cap} gives $-d_0$ throughout
the remaining cells. Continuity forces another magnetic jump in an
unswitched cell. Every gap jump satisfies $e^{a\beta}/R_j\to1$.
Neither uniqueness nor a thermal jump follows.

\clearpage\appendix
\renewcommand{\sectionmark}[1]{\markboth{Appendix \thesection}{}}
\section{Finite readout, field response and recurrence}\label{ro:field}

How large a square must an observer equilibrate to read one programmed sign?
Two scales enter the answer. At a sampling point, the feedback selects a phase with a pressure
advantage of order $\varepsilon$ per site, while the exterior can favor its
competitor by order $\beta$ per boundary bond. We show that the balance of
these two terms gives the sharp order of the required side length.
For the competition of surface and field terms in finite-size scaling
see~\cite{BK,KM}.

We use the original table of Theorem~\ref{eq:thmA}. The terminating program writes the
requested capped sign at every site of a segment of length $\ell$ within
$O(\ell^7)$ steps. The terminal letters are stable and the display reads
them correctly. Take positive integers $a,b,H$ with $M=b/a>\max\{3,H\}$,
where $H$ is the cap exponent. Write
\[
 \begin{gathered}
 D=(M-1)/2,\qquad Q=10000M,\qquad A=Q-D,\\
 K=10^6 b\beta,\qquad X=e^{-b\beta},\qquad
 \varepsilon=\left(\frac{X}{1+X}\right)^{10000}\frac{1-X}{1+X}.
 \end{gathered}
\]
The dimensionless source $h$ enters the log weight as $h\sum_i\sigma_i$.
A fixed physical field $H_{\rm phys}$ corresponds to $h=\beta H_{\rm phys}$.
On a smooth branch with zero-source Hamiltonian energy density
$e_0$ and magnetization $m$,
\[
 \frac{d}{d\beta}P(\beta,h(\beta))=-e_0+h'(\beta)m.
\]
The fixed-$h$ and path slope jumps can therefore differ at leading
order for a fast scan. Denote the
coexistence field by $h_*(\beta)$. In cell $n$, defined by
$|e^{a\beta}-n|\le 1/2$, one has $\varepsilon\sim n^{-Q}$ uniformly.

\subsection{A measurement in a square}

Let $M_{\mathsf M}={\mathsf M}^{-2}\sum_i\sigma_i$ in a square of side ${\mathsf M}$ and write
$P_{\mathsf M}^\tau$ for its log partition function per site. We allow free and
periodic boundaries and every deterministic exterior $\tau$ coupled through
the original bonds. Exterior spins are excluded from $M_{\mathsf M}$.

\begin{supplement}[Uniform readout]\label{ro:readout}
Fix $0<\eta,\alpha<1$. At $\bar\beta_n=a^{-1}\log(n+1/2)$ and $h=0$,
let ${\mathsf M}_n$ be the least positive integer such that
$\Pr^\tau(s_n M_{\mathsf M}\le 1-\eta)\le\alpha$ for every ${\mathsf M}\ge {\mathsf M}_n$ and every
allowed boundary. For all sufficiently large $n$, this integer exists and
\[
                     {\mathsf M}_n=\Theta_{\eta,\alpha}(n^Q\log n).
\]
Moreover, at a common side ${\mathsf M}\ge C_\eta(2N)^Q\log(2N)$, the sum of the
failure probabilities for $N\le n\le 2N$ is at most $2/N$ for large $N$,
even if the boundary varies with $n$.
\end{supplement}

\begin{proof}
We first give two estimates valid away from the sampling points as well.
Cutting bonds to tile a larger square, then restoring the chosen boundary
bonds, costs $O(\beta {\mathsf M})$ in log weight per tile. Passing to the bulk limit
gives a constant $C_0>0$ depending only on the table such that
\begin{equation}\label{ro:surface}
 |P_{\mathsf M}^\tau(\beta,h)-P(\beta,h)|\le d_{\mathsf M},\qquad d_{\mathsf M}=C_0(1+\beta)/{\mathsf M}.
\end{equation}
For $s=\pm1$ and $s(h-h_*)\ge\kappa\varepsilon>0$ put
$q=\kappa\varepsilon/2$. The two supporting slopes at coexistence are
within $2e^{-3K}$ of $\pm1$. By convexity the pressure decreases by at
least $q(1-\eta/2)$ on moving from $h$ to $h-sq$ at low temperature.
The expectation of $\exp(-sq{\mathsf M}^2 M_{\mathsf M})$ is the corresponding partition function
ratio. Markov's inequality and two applications of \eqref{ro:surface} give
\begin{equation}\label{ro:tilt}
 \Pr^\tau_{\beta,h}(sM_{\mathsf M}\le 1-\eta)
 \le \exp\left[-\frac{\kappa\eta}{4}\varepsilon {\mathsf M}^2+2C_0(1+\beta){\mathsf M}\right].
\end{equation}

For the reverse estimate set all exterior spins to $-s$ and leave the
exterior hidden letters arbitrary. Fix $U\ge0$, $|h|\le U\varepsilon$ and
$B_0=(U+2)\varepsilon$. For $B_0{\mathsf M}\le 2K$ and large $\beta$,
\begin{equation}\label{ro:obstruction}
 \Pr^\tau_{\beta,h}(\exists i\text{ in the square with }\sigma_i=s)
 \le e^{1-4K}.
\end{equation}
Indeed, sum the private feedback marks and fix the remaining hidden letters.
The local spin factor is proportional to
$e^{h\sigma_i}(1+\varepsilon\sigma_iG_i)$ for some $G_i=\pm1$.
For $\varepsilon\le1/2$ the logarithm of the ratio of the two local
weights has magnitude at most $2|h|+4\varepsilon\le 2B_0$. Relative to
the uniform state of sign $-s$, a configuration with $m>0$ spins of
sign $s$ and $p$ disagreeing bonds thus has weight ratio at most
$\exp(-2Kp+2B_0m)$. If $r_0$ rows and $c_0$ columns meet these spins,
$p\ge2(r_0+c_0)$ counting exterior bonds, and
$m\le\mathsf M\min(r_0,c_0)$. Thus $4m\le\mathsf M p$, $p\ge4$,
and $p=4$ forces $m=1$. For $p\ge5$ the exponent is at most $-Kp$,
and for $p=4$ it is at most $-6K$ since $B_0\le K$. In both cases it
is at most $-4K-Kp/8$.

The disagreement set determines every spin by propagation from the
exterior. Summing over all subsets of the $2{\mathsf M}({\mathsf M}+1)$ bonds therefore gives
an upper bound $e^{-4K}(1+e^{-K/8})^{2{\mathsf M}({\mathsf M}+1)}\le e^{1-4K}$. Here
$\log {\mathsf M}\le 10000b\beta+O(\log\beta)$ by the side constraint, so
$2{\mathsf M}({\mathsf M}+1)\le e^{K/8}$ eventually. Averaging over the hidden letters proves
\eqref{ro:obstruction} directly on the microscopic square.

At $\bar\beta_n$ the display estimate gives $h_*/\varepsilon=-s_n+o(1)$.
Use $\kappa=1/2$ in \eqref{ro:tilt} to bound failure by $e^{-{\mathsf M}}$ once
${\mathsf M}\ge C_\eta n^Q\log n$. Summing this bound proves the block assertion.
With $U=0$, \eqref{ro:obstruction} forces failure with probability tending
to one for ${\mathsf M}\le K/\varepsilon$. These bounds give the stated order.
\end{proof}

\subsection{Resolution of the coexistence curve}

Use the coordinate $t=n^D(a\beta-\log n)$ and write
$\beta_n(t)=(\log n+t/n^D)/a$. Put $z=t/\sqrt{2+t^2}$ and
\[
 F(t)=2W(t)-1=\frac{3z-z^3}{2},\qquad
 f_n(t)=\begin{cases}s_n F(t)&s_{n-1}\ne s_n,\\
                     s_n&s_{n-1}=s_n.\end{cases}
\]
At $\beta=\beta_n(t)$ define $c_n(t)=h_*(\beta)/\varepsilon$ and
$\mathcal P_n(t,u)=[P(\beta,\varepsilon u)-P(\beta,0)]/\varepsilon$.

\begin{supplement}[Field response]\label{ro:resolution}
On each compact $t$ interval $I$, uniformly for bounded $u$,
\begin{align*}
 \|c_n+f_n\|_{\infty,I}+\operatorname{Lip}_I(c_n+f_n)&=o(1),\\
 \mathcal P_n(t,u)&=|u+f_n(t)|-|f_n(t)|+o(1),\\
 \int \varphi(u)\,d(\partial_u^2\mathcal P_n)(t,u)&=2\varphi(-f_n(t))+o(1)
 \qquad(\varphi\in C_c(\mathbb R)).
\end{align*}
Here $\operatorname{Lip}_I$ is the supremum of absolute secant slopes.
The last line uses the positive measure of changes of slope.
For every sufficiently cold $\beta$, every ${\mathsf M}$ and every allowed boundary,
some $|h-h_*|<8d_{\mathsf M}$ satisfies
\[
 \chi_{\mathsf M}^\tau(\beta,h)=\partial_h^2P_{\mathsf M}^\tau(\beta,h)
     ={\mathsf M}^2\operatorname{Var}_{\beta,h}^\tau(M_{\mathsf M})\ge (16d_{\mathsf M})^{-1}.
\]
Along any sequence $n\to\infty$ with bounded $t$ and
${\mathsf M}\varepsilon/(1+\beta)\to\infty$, the last two response formulas hold
with $P_{\mathsf M}^\tau$ in place of $P$ and measure
$\varepsilon\chi_{\mathsf M}^\tau(\beta,\varepsilon u)\,du$. The boundary may
change between scans and stays fixed within each scan.
\end{supplement}

\begin{proof}[Proof outline]
Let $g$ be the mean display before feedback and $R=h_*+\varepsilon g$.
Compare the positive pinned trial at $x$ with the negative one at $y>x$
at both coexistence points. Subtracting the two optimality inequalities
cancels the entropies. The magnetizations differ by at least one and the
disagreement densities are $O(e^{-3K(x)})$. Interchanging the signs bounds
the opposite secant. The weak interaction estimate gives
\[
 |R(y)-R(x)|\le C\bigl(10^6 b e^{-3K(x)}+e^{-17000b(x-1)}\bigr)(y-x).
\]
Together with $R=o(\varepsilon)$ and $|\varepsilon'|=O(\varepsilon)$,
this bounds both the value and the secants of $R/\varepsilon$ by $o(1)$
on the rescaled interval. The display and its $t$ derivative agree with
$f_n$ and $f_n'$ up to $o(1)$. This proves the first estimate without
differentiating $h_*$. Convexity and the supporting slopes give the pressure
formula. The slope measure has mass at most two and an atom of mass
$2-o(1)$ at $c_n$, which gives the test integral.

For the finite pressure, differentiation of the finite sum gives the
variance identity. By \eqref{ro:surface} the secants from $h_*$ to
$h_*\pm8d_{\mathsf M}$ have slopes at least $1/2$ on the right and at most $-1/2$
on the left. The mean value theorem gives the peak bound. The finite
scaled pressure differs from the bulk one by at most $2d_{\mathsf M}/\varepsilon$.
Thus secants on either side of $-f_n(t)$ force all but $o(1)$ of the
slope change into any fixed neighborhood of that point. Uniform continuity
of the test function gives the finite response limit.
\end{proof}

\subsection{Motion of the jumps and the last occupied cell}

\begin{supplement}[Field scans]\label{ro:scan}
Fix $0<\kappa<1$ and $C>0$. For a differentiable scan
$h(\beta)=\varepsilon(\beta)u(\beta)$ with $|u|\le1-\kappa$ and
$|u'|\le C$ throughout the cell, every sufficiently late switching cell
has exactly one coexistence point and every other late cell has none.
Put $u_n=u(\log n/a)$ and $\Lambda(v)=2a F'(F^{-1}(v))$.
At the crossing, uniformly in these scans,
\[
 t=F^{-1}(-s_nu_n)+o(1),\qquad
 |\Delta_h P-2|\le4e^{-3K},\qquad
 n^A\Delta=\Lambda(u_n)+o(1).
\]
Here $\Delta$ denotes either the fixed-$h$ slope jump at the
crossing value or the path slope jump along the scan, each taken
as right derivative minus left derivative.
For constant $u\in(-1,1)$ and prefix switch density $\rho$, let $E_u(B)$
sum either choice of jump over the crossings at $\beta\ge B$. Then
\[
 e^{a(A-1)B}E_u(B)\longrightarrow \frac{\rho\Lambda(u)}{A-1}.
\]
Now hold the dimensionless $h\ne0$ constant during each scan. As $|h|\downarrow0$, the number of
cells containing coexistence beyond a fixed sufficiently cold start is
$(\rho+o(1))|h|^{-1/Q}$. If $\rho>0$, the last coexistence point satisfies
$\beta_{\rm last}=\log(1/|h|)/(10000b)+o(1)$.
\end{supplement}

\begin{proof}[Proof outline]
The outer display bounds confine intersections to a fixed central interval.
They also give $|h_*|/\varepsilon\le1+o(1)$ on the whole cell, excluding
coexistence wherever $|u|\ge1+\kappa$.
On the central interval $F'(t)=3(1+t^2/2)^{-5/2}/(2\sqrt2)$ has a positive minimum and
$u\circ\beta_n$ has Lipschitz constant at most $C/(a n^D)$. Theorem~\ref{ro:resolution}
therefore gives opposite endpoint signs and strictly positive secants for
$s_n(u\circ\beta_n-c_n)$ on switches. On other cells the gap stays positive
in the intended orientation. For constant scaled fields $u\ne v$ in the
allowed range, subtracting the crossing equations gives
\[
 \frac{t_n(u)-t_n(v)}{u-v}=\frac{-s_n}{F'(\xi)+o(1)}
\]
uniformly, with $\xi$ between the two crossing coordinates.

For $V=|(\varepsilon g)'+h'|$ at the crossing, use $h'=0$ for the
partial slope. The pinned trials of Theorem~\ref{eq:thmA} give the lower bound and
the free trials at neighboring temperatures give the upper bound
\[
 2(1-4e^{-3K})V-C_1(Je^{-3K}+X^{17000})
 \le \Delta \le 2V+C_1(JX^{16000}+X^{17000}),\qquad J=10^6 b.
\]
Indeed the extra field contributes the trial magnetization times $h'$ to
each slope. The defect and interaction errors are unchanged and become
$o(1)$ after multiplication by $n^A$.
Now $n^A(\varepsilon g)'=a s_n F'(t)+o(1)$ and
$n^A h'=O(n^{-D})$. Evenness of $F'$ gives the coefficient.
Partial summation of the switch indicators against $n^{-A}$ gives the
summable tail, with at most one cut cell at the lower endpoint.

Finally put $N_h=|h|^{-1/Q}$. For fixed $0<\delta<1/2$, the scan bounds
apply to $u=h/\varepsilon$ in late cells below $(1-\delta)N_h$.
Above $(1+\delta)N_h$, the bound $|h_*|\le(1+o(1))n^{-Q}$ excludes
coexistence. The intervening band contributes at most $2\delta N_h+O(1)$
occupied cells regardless of multiplicities. Positive density supplies a
switch between $(1-2\delta)N_h$ and $(1-\delta)N_h$. Continuity gives a
last point, and letting $\delta$ decrease to zero gives its location.
\end{proof}

\paragraph{Scans at the scale of the transition.}
The two heat measurements can differ for faster scans. Retain
$|u|\le1-\kappa$ throughout the cell and put $v_n=u\circ\beta_n$.
For fixed sufficiently large $T$, impose
$|v_n'|\le\lambda<\min_{[-T,T]}F'$ in the central interval.
The same secant comparison still gives exactly one crossing on switches
and none otherwise. At its coordinate $t_*$ the scaled fixed-field and
path jumps, respectively, are
\[
 2aF'(t_*)+o(1),\qquad
 2a\left|s_n F'(t_*)+v_n'(t_*)\right|+o(1).
\]
Indeed the scaled path velocity now contributes $a v_n'(t_*)+o(1)$.

\paragraph{Programmed statistics.}
For a schedule of Theorem~\ref{eq:thmB}, fix $|u|<1$ and use windows $[B,B+w]$
with $0<w\le1$ and $we^{aB}/\log(B+2)\to\infty$. At the half-integer
samples the observed sign eventually equals $s_n$, preserving the
prescribed word frequencies. The crossing count divided by
$e^{a(B+w)}-e^{aB}$ tends to $\rho$, since only the endpoint cells can
affect the comparison with the integer grid. The window average of
$\partial_h P(\beta,\varepsilon u)$ tends to $2p_+-1$, where $p_+$ is the
prescribed frequency of plus signs. Away from the central intervals the
field slope approaches the programmed sign, and the intervals omitted
have total length $O_T((e^{aB}w+1)e^{-aDB})=o(w)$ for fixed sufficiently
large $T$. The derivative at isolated crossings may be assigned any
bounded value.

\pdfbookmark[1]{Undecidability of recurrent thermal transitions}{recurrence}
\begin{supplement}[Recurrent thermal transitions]\label{app:recur}
Given a variable alphabet size $q\ge1$ and two integer $q\times q$ matrices of rightward and
upward bond energies on $\{1,\ldots,q\}^{\Z^2}$, deciding whether
$\forall B\in\R\ \exists\beta>B:\ j(\beta)>0$ at zero field is
$\Pi^0_2$-hard under computable many-one reductions, hence undecidable.
\end{supplement}
\begin{proof}
For a decidable predicate $R$, compute from $x$ an index $e$ of the
program that on input $k$ searches for $t$ with $R(x,k,t)$. Start with
$d_0=0$. At stage $s$ advance $d_s$ by one if the bounded evaluator
returns on $(e,d_s)$ within budget $s$, retaining it otherwise.
Write $0$ and then $\mathbf1_{\{d_{s+1}>d_s\}}$. These isolated ones
recur exactly when the program is total, i.e., $\forall k\,\exists t\,R(x,k,t)$.

A fixed register program computes this primitive recursive word after
a preamble loading $e$. A writer publishes each completed bit in order.
Reading the display at tick $\lfloor\log_2 n\rfloor$ gives each bit a
dyadic block, so the resulting signs switch infinitely often exactly
when the ones recur. The unary reader takes at most $324(1+n)^2$ steps.

Apply Theorem~\ref{eq:thmA} with $H=4$, $a=1$, $b=5$. The late cells
cover the cold tail, with a positive jump exactly on a switch.
Add each site energy to the outgoing horizontal bond, preserving
every torus partition function. The resulting two matrices are
uniformly computable by finite enumeration (Section~\ref{lean:guide}).
No cold cutoff is needed.
\end{proof}

\noindent\textbf{Halting example.}
Let $R(x,k,t)$ mean that $x$ has not halted on input zero by step $k$.
Then jumps recur exactly when $x$ runs forever.

\clearpage\markboth{References}{}
\begingroup
\normalsize
\phantomsection
\endgroup

\paperpart{III}{Technical supplement}
\phantomsection\label{supp:start}
\setcounter{section}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHequation}{supp.\arabic{equation}}
\renewcommand{\sectionmark}[1]{\markboth{Supplement \thesection}{}}
\section{The local computation and the reference law}\label{mach:root}

This section supplies the estimates on the display used in Theorems
1.1 and 2.1--2.2 of the paper. Its last subsection treats the Gibbs
cylinders in Theorem 1.2. Write $X=e^{-b\beta}$, $y=e^{-a\beta}$,
$z=X^{100}$ and let $q_Y$ count the tape symbols, including a wave
bit. Constants may depend on the fixed table and on $a,b,H$.
There are three laws to keep separate. The \emph{reference process}
updates a reduced row without spin feedback. Its stationary display
mean is $g$. The \emph{frozen sampler} uses two independent binary
tracks and an exact function of the segment containing the origin.
Its mean is $g_0$. The \emph{Gibbs marginal} includes feedback. We
compare it to the reference process by a relative entropy estimate,
only for the first construction.

\subsection{A finite instruction table}\label{mach:table}

The input to the construction is a deterministic one-sided tape
routine with blank and unary mark. Started at cell zero on $j$ marks
followed by blanks, it returns $s_j\in\{-1,1\}$ within $C(1+j)^p$
instructions. Here $p\ge1$ and $H\ge 2p$ are integers. We count the
return instruction. A sign is stored as a Boolean, true for $+1$.
The supplied routine is total as a local transition table. Its
termination guarantee concerns the stated inputs.

We give the generator in the order from a sequential controller to
one parallel update. The exact finite types and functions are
specified in the source files named below. Numbering a finite type
in any order only relabels the table. In particular the formal
construction uses a choice of such numberings. No enumeration of
the full alphabet is required to evaluate the formulas on a given
tuple of letters.

\paragraph{Sequential conventions.}
On a segment of length $\ell$ the head reads the endpoint flags,
the local data bit and the ink. It writes one ink and either stops
or supplies a direction (left, stay, right) and a new state. An
outward direction is clipped to stay. A sign return is a stop
writing a tagged sign. Work ink and terminal ink have distinct tags.

Let $k$ count the data ones. The required unary input is the largest
$j\ge0$ satisfying
\begin{equation}\label{mach:feasible}
 j^H\le\ell,\qquad (j+1)k\le\ell .
\end{equation}
When $k=0$ only the first test restricts $j$. For $k>0$ this is
$\min(\lfloor\ell^{1/H}\rfloor,\lfloor\ell/k\rfloor-1)$.
Write $F(\ell,k)=s_j$.

\paragraph{Short inputs and the loading passes.}
A first pass counts length and data ones in the finite control,
saturating at $T_0=(C2^p+1)^2$. At the right end, if the length
is below $T_0$, return $F(\ell,k)$ by a finite lookup. These entries
can be filled by running the supplied routine on the finitely many
indices needed. In particular adjacent delimiters give $\ell=1$,
with index one for $k=0$ and zero for $k=1$. Otherwise rewind to
cell zero. The load uses four initially zero binary tracks $J,N,A,D$
and a separate track for the unary routine.

Each pass scans to the right and then returns to cell zero. For a
track, \emph{take} means delete its first one and \emph{put} means set
its first zero. A single bit in the scanning state records whether
the desired symbol has occurred strictly earlier in the pass. On
return the state records the next pass or transfer to the routine.
The pass types are trial and, for $i=0,\ldots,H$, initialization,
outer loop, inner loop and addition.
\begin{enumerate}
\item On a trial copy the old $J$ to the unary track (mark for
one, blank for zero) and put in $J$. If already full, call the
routine on the saved track. Otherwise $J$ now has $j$ ones in
its first $j$ positions for the new candidate $j$.
\item At stage zero initialize $(N,A)$ to the data track twice.
At stage one initialize them to the left endpoint indicator and
zero. At each subsequent stage initialize them to old $A$ and
zero. The two assignments are simultaneous.
\item On an outer pass take from $N$ and copy $J$ into $D$.
If $N$ was empty, go to the next stage, or back to trial after
stage $H$. Otherwise begin the inner passes. Take from $D$.
If it was empty, return to the outer pass. Each successful take
from $D$ is followed by a put in $A$ and another inner pass.
If $A$ was full at a put, call the routine on the saved track.
\end{enumerate}
In stage zero the prospective count on $A$ is $k+jk$. Stages one
through $H$ give $j,j^2,\ldots,j^H$. Overflow is precisely the
first failed capacity test. Thus the saved track at the call
contains the largest feasible input, including when the last trial
finds $J$ full. The routine starts at zero, sees its private ink,
ignores the original data and uses the one-sided rule. For $\ell\ge
T_0$ it has room, since for $m=\max(1,j)$,
\[
 C(1+j)^p+j\le (C2^p+1)m^p\le\sqrt{T_0\ell}\le\ell .
\]
The call therefore returns before a missing cell can affect the
computation. On a sign return intercept the stop, blank the work
ink there, carry the sign right to the end, then sweep left writing
the terminal ink at every site, stopping after writing cell zero.

A stage uses at most $2+\ell(2\ell+2)\le6\ell^2$ passes.
Counting the possible final full trial gives at most
$\ell+1+6(H+1)\ell^3$ passes of $2\ell$ instructions each, hence
$(12H+16)\ell^4$ instructions for the loader. Lookup and rewind cost
at most $2\ell$, the call at most $\ell$, and the cleanup at most
$2\ell$ more. These are the bounds of \texttt{LoaderTrials.lean}
and \texttt{Loader.lean}.

\paragraph{From one instruction to two parallel steps.}
For clarity let $\mathcal L$ be the pass labels just given,
$\mathcal B=\{0,1\}$, $\mathcal D$ the three directions, and
$Q,\Lambda$ the states and work alphabet of the supplied routine.
With tagged unions the loader states $S_L$, total head states $S$
and work inks $\Gamma$ are
\[
\begin{aligned}
 S_L&=(\mathcal L\times\mathcal B)\sqcup(\mathcal L\sqcup\{*\}),\\
 S&=\{0,\ldots,T_0\}^2\sqcup\{\mathrm{rewind}\}
       \sqcup(S_L\sqcup Q)\sqcup(\mathcal D\times\mathcal B),\\
 \Gamma&=\mathcal B^4\times(\Lambda\sqcup\mathcal B).
\end{aligned}
\]
Here $*$ means call after rewinding, and the final direction and
bit encode cleanup with its sign. In this tag both left and stay
mean erase. Reverse direction by staying on the endpoint, and
change passes at zero by staying there. The routine receives false
for the data and right flags. Its work uses the second factor of
$\Gamma$, with its own tagged return bits.

Set $I=\Gamma\sqcup\{-1,1\}$ and
$C_{\rm cmd}=I\times(\{\mathrm{stop}\}\sqcup
(\{\mathrm{left},\mathrm{stay},\mathrm{right}\}\times S))$.
The work symbols are passive$(x)$, active$(s,x)$, pending$(c)$,
fresh and waiting, for $x\in I$, $s\in S$, $c\in C_{\rm cmd}$.
A cell also has a wave bit. The display reads a passive terminal
ink and defaults to $-1$ otherwise. Blank denotes passive blank ink.
In an ordinary tick use the following simultaneous assignments.
\begin{itemize}\renewcommand{\labelitemi}{$\bullet$}
\item Active becomes pending with the clipped command. Pending writes
its specified ink and becomes passive, except that a stay activates
the new state on the written ink.
\item A passive symbol keeps its ink. A pending right move from
the left neighbor activates it in the transmitted state. Failing
that, a pending left move from the right does the same. Otherwise
it remains passive. Missing neighbors send nothing.
\item Fresh becomes blank. Waiting becomes the initial active state
on blank ink.
\end{itemize}
An active or pending symbol never accepts another head in this tick.
Thus conflicting transfers are defined also on malformed tapes.
With one head and no pending command, exactly two ticks implement
the instruction by first storing and then executing its command.
The terminal constant row is fixed. The controller constructors
\texttt{Short.compile}, \texttt{Call.join} and
\texttt{FinalSweep.compile} specify the step even on unused
combinations of state and ink. The full composition is
\texttt{Loader.machine} with reserve parameter zero. The functions
\texttt{Controller.tick} and \texttt{Symbol.display} in
\texttt{OrdinaryTable.lean} give the parallel rule.
For the assembled table start at
\texttt{Half.Computes.withExponent} in \texttt{RealizationCore.lean}
under \texttt{Phase.Ordinary}.

\paragraph{Wrapper in priority order.}
The center sees its true old letter and the two proposed old
neighbor letters. The left flag is the center delimiter. The
right flag is the proposed right delimiter.
\begin{enumerate}
\item If the left flag is set and the local reset bit is one,
write (wave, fresh).
\item Otherwise, if the left flag is absent and the proposed
left neighbor carries a wave, write (wave, blank).
\item Otherwise, if the center carries a wave, clear it and
write waiting at a left endpoint, blank elsewhere.
\item In all other cases clear the wave and apply the ordinary
tick, masking the left input at a left endpoint and the right input
at a right endpoint.
\end{enumerate}
This is \texttt{TapeGate.wrapped} applied to \texttt{Program.machine}.
It reads a reset only at a delimiter. The cost for tape disagreement
is assessed against this output. Both the input symbols and all
the decisions use data at distance at most one.

\paragraph{Erasure and timing lemma.}
Freeze the binary rows on a segment and its right bounding delimiter.
Require correct copies and exact tape updates on the segment. If a
reset is read at its left endpoint at step zero, after $\ell$ steps
the entire tape is independent of the incoming work, even with
further common resets. If no reset follows for
\[
 R_\ell=\max\{\ell,\,2+2((12H+16)\ell^4+5\ell)\}
       \le (24H+44)\ell^7
\]
more steps, the row after $1+R_\ell$ steps consists of the
terminal sign $F(\ell,k)$ with all waves cleared. It remains so
while the same conditions hold.

\begin{proof}
At time $1+i$ the prefix through $i<\ell$ agrees between any two
runs and $i$ carries a wave. Induct from the overriding reset.
The old front ignores everything on its right and forces a wave
at the next site. The rest of the prefix only reads the common
prefix or masked inputs. The priority of a new reset at the
left endpoint preserves the induction. The masks prevent entry
from either adjoining segment. Once all sites agree they continue
to agree.

For timing compare to a blank initial row with no further reset.
At times one and two the left cell is fresh and waiting,
respectively. At time three the initial head is at zero.
At time $3+n$ the work field agrees with the ordinary run after
$n$ ticks and the only wave, if still in range, is at $n+2$.
Indeed the ordinary work remains blank beyond $n$ by induction
using radius one, so advancing and clearing this wave preserves
the work there. The bound on the number of ticks and stability
now give the claim. This argument includes a singleton segment.
\end{proof}

\subsection{The normalized updates}\label{mach:kernel}

For the space-time approach to probabilistic cellular automata see
\cite{GLKM,LMS}. Here the kernel, the all-input coupling and its
$\beta$-derivative estimates depend on the particular table.

Set
\[
 T_m(e,e')=\frac{\mathbf1_{e=e'}+z\mathbf1_{e\ne e'}}
                   {1+(m-1)z},\qquad
 P_v=\begin{pmatrix}(1+zv)^{-1}&zv/(1+zv)\\
                         z/(1+z)&(1+z)^{-1}\end{pmatrix}.
\]
Summing the private index of a bit of cost parameter $d$ yields
$(1+zv)(1+z)P_v$ with $v=e^{-d\beta}$, by considering each
old bit. Use $P_X$ on the delimiter and $P_y$ on the data in the
first table. In the second table omit the activated branch of
each flip. The resulting data factor is $ZP_{\rm b}$ with
\[
 Z=1+z+zy,\qquad P_{\rm b}=Z^{-1}
 \begin{pmatrix}1+z&zy\\ z&1+zy\end{pmatrix}.
\]
The letter $c$ has delimiter, data and tape components
$c_0,c_1,c_Y$. Let $W$ denote the wrapped update above and
$\rho=X^{10}/(1+X^{10})$. For old letters $l,c,r$ and output
$o$, the reference kernel, with $P=P_y$ or $P_{\rm b}$, is
\begin{equation}\label{mach:transition}
\begin{aligned}
 K_0(o\mid l,c,r)
 &=P_X(c_0,o_0)P(c_1,o_1)
  \sum_{l',r',e} T_{4q_Y}(l,l')T_{4q_Y}(r,r')
       \rho^e(1-\rho)^{1-e}\\[-2pt]
 &\hspace{40mm}\cdot T_{q_Y}(W(e,l',c,r'),o_Y).
\end{aligned}
\end{equation}
The sum uses all reduced letters $l',r'$ and $e=0,1$.
The two copy indices are held at the lower site whose tape is
updated. Each appears once. Conditionally on the old row, output
columns are independent. Repeated old letters in the inputs do
not identify their copies. The scalar factors from these sums are
kept in the pressure reduction.

\paragraph{Independent random maps.}
Each binary gate either keeps the old bit or forces a constant.
For $P_v$ the probabilities of forcing one and zero are $zv/(1+zv)$
and $z/(1+z)$, with the remaining mass on keep. For $P_{\rm b}$
the corresponding probabilities are $zy/Z,z/Z$. A letter gate
$T_m$ keeps with probability $(1-z)/(1+(m-1)z)$ or forces each
of the $m$ letters with probability $z/(1+(m-1)z)$, even if this
happens to equal the original. Together with the reset this gives
six independent gates per column and time, also independent between
columns and times. Reusing these gates couples all possible incoming
rows. An event of forcing can be counted even when it causes no change.

In a stationary binary row the columns and tracks are independent.
Indeed each coordinate has a last forcing event in the infinite
past almost surely, independently across coordinates. The odds of
its value come from the two forcing probabilities. Hence the delimiter
and data probabilities are
\[
 p_0=\frac{X(1+z)}{1+X+2Xz},\qquad
 q=\begin{cases}
 y(1+z)/(1+y+2yz)&\text{in the first table},\\
 y/(1+y)&\text{in the second}.
 \end{cases}
\]
In particular the segment length and count in the frozen sampler
have law
\begin{equation}\label{mach:bias}
 w_\ell=\ell p_0^2(1-p_0)^{\ell-1},\qquad
 k\mid\ell\sim\mathrm{Bin}(\ell,q),\qquad
 g_0=\sum_{\ell\ge1}w_\ell\,\mathbf E[F(\ell,k)\mid\ell].
\end{equation}
For each of the $\ell$ possible origin offsets the event specifies two
delimiters and $\ell-1$ intervening zeros. It leaves all the data
bits free, including the one on the left delimiter. This explains
both the size bias and the conditional independence.

\subsection{A block forgets its inputs}\label{mach:coupling}

At a fixed sufficiently cold $\beta$, set
\[
 U=\lceil X^{-2}\rceil,\quad T=\lceil X^{-11}\rceil,\quad
 N=100T,\qquad B=\lceil X^{-101}\rceil .
\]
Here $B$ counts updates. The following estimates hold for either
reference process.

\paragraph{One target.}
For a given target column at time $B$, inspect the strip of radius
$3N$ around it. During the first $B-N$ steps require each binary
coordinate in the strip to be forced at least once. For probability
estimates only, start an auxiliary pair of binary tracks in their
independent stationary law and use the same gates. After the first
$B-N$ steps all binary tracks agree with these throughout the strip
and continue to agree there, independently of the incoming row.

Divide the last $N$ steps into 100 slabs of height $T$. At the
start of every slab require a delimiter in each interval of $U$
consecutive columns contained in the strip. Require also at least
one reset coin equal to one in the first $\lceil T/3\rceil$ steps
at every column in every slab. Finally require fewer than 100
forcing events among the two bit, two copy and one tape gates
throughout these last $N$ steps in the strip.

At least one slab then has no forcing event. In that slab every
site within distance $N$ of the target belongs to a segment of
length at most $U$ with both delimiting columns in the strip.
The binary tracks there are frozen. The reset and the next
$\ell-1$ steps fit since $3U\le2T$. The erasure lemma gives a common
tape throughout this inner interval by the end of the slab.
Only erasure is needed here. A computation need not have finished.
Even if later slabs contain errors, the common gates send equal
neighborhoods to equal outputs. By radius one the target therefore
agrees for all incoming rows, also when boundary data outside the
strip differ.

Each of the first three absence tests has failure probability at
most $O(N)e^{-c/X}$ after union over its locations. For the binary
test the forcing rate is at least $z/(1+z)$ and $B-N\ge B/2$.
For the delimiter test use $p_0\ge X/4$ and independence in one row.
For the coin test use $\rho\ge X^{10}/2$ and independence in time.
No independence between the tests is used. The last test has at
most $5N(6N+1)$ opportunities, independent with individual
probabilities at most $4q_Y X^{100}$. Bounding the probability that
some 100 of them occur gives
\[
 \Pr(\text{failure for one target})
 \le O(N)e^{-c/X}+\big[5N(6N+1)\,4q_Y X^{100}\big]^{100}
 =O(X^{7800}).
\]
In particular no factor $B^2$ is charged for errors inside a
single target test. The event that two possible inputs yield distinct
outputs is a function of gates alone. It implies failure of the
sufficient test for every auxiliary initialization. Averaging over
that initialization bounds the gate event itself.

\paragraph{Blocks and additional queries.}
Partition the update lattice into $B$ by $B$ blocks. For each
block use the gates in the five columns of blocks centered on
its horizontal index, in its own and the preceding block row.
In coordinates with these $2B$ steps numbered from one, take
the central $B$ columns of outputs at times $B+1,\ldots,2B$.
Their radius-one cones require only the top row from each of five
predecessor blocks two block rows earlier. The same rectangle
also gives the crop at times $B,\ldots,2B-1$ for vertical pairs.
Each target can be tested on the $B$ steps ending at its time,
since $3N\le2B$.

Call the block bad if the required crop or pair of crops is
nonconstant as a function of the five preceding boards at these
fixed gates. A union bound gives
\begin{equation}\label{mach:bad}
 p_{\rm bad}\le 2B^2 O(X^{7800})=O(X^{7598})\le C_0 X^{7400}.
\end{equation}
A good block is evaluated without any predecessor. A bad block
requests the five predecessors. Along each path, different tests
use disjoint pairs of block rows. Thus the probability of needing
any query at depth $k$ is at most $(5p_{\rm bad})^k$ by union over
paths. The number of possible distinct locations there is at most
$4k+1$. The expected number of locations queried from depth $k$
onward is bounded by $\sum_{j\ge k}(4j+1)(5p_{\rm bad})^j$.
No claim of independence between siblings is needed. More generally
the ten-block test windows are disjoint within each of the ten
classes given by the two block coordinates modulo five and two,
respectively. For $m$ distinct demanded bad blocks, the largest
class alone gives probability at most $p_{\rm bad}^{m/10}$.

Finite termination holds almost surely for every target by
countability. Starting arbitrarily far in the past, all input rows
then give the same value at each fixed site after a finite random
depth. These values satisfy the local recursion by eventual agreement
at each site and its parents. The construction is measurable as a
limit of finite evaluations and causal. Uniqueness for each such
gate array removes dependence on the artificial block origin, so
the law is stationary in both directions.

\subsection{Differentiating the display comparison}\label{mach:sample}

We prove for each reference process that
\begin{equation}\label{mach:sampling}
 |g-g_0|+|g'-g_0'|=O(X^2).
\end{equation}
Fix a center $\beta$ and keep $B,T,N,U$ fixed while varying the
temperature argument $t$ near $\beta$. This convention avoids
differentiating integer cutoffs. All probability scores below
differentiate with respect to $t$.

\paragraph{Scores and past truncation.}
For a finite product law of independent outcomes, write
$S_i=\partial_t\log P_i(\omega_i)$, $S=\sum_i S_i$.
The expectation of any fixed test $f$ has derivative $\mathbf E(fS)$,
and $\mathbf E S_i=0$ by normalization. Each elementary score is
bounded in absolute value by a constant $C_1$ on a neighborhood
of the center, uniformly in cold centers. Indeed each elementary outcome of positive
probability has weight equal to an exponential times a rational
function of $X,y$ regular and nonzero at the origin. This applies also to the stationary bit
laws and their complements. Consequently for tests in $[-1,1]$
differing only on an event of probability $p$ in a product with $m$
coordinates, the errors in mean and derivative are bounded by
\begin{equation}\label{mach:scores}
 2p,\qquad
 \min\{2C_1mp,\; 2C_1\sqrt{mp}\}.
\end{equation}
The second derivative-error bound uses Cauchy--Schwarz and
$\mathbf E S^2=\sum_i\mathbf E S_i^2$. These estimates require
no independence of the exceptional event from the scores.

Let $g^{[j]}(t)$ be the display mean with a deterministic initial
row $2(j+1)B$ updates before the target. Place the target in
the last row of its block, so the first $j+1$ test windows on
any path fit in the $2(j+1)B$ updates. A discrepancy between
successive truncations requires a path of $j+1$ bad blocks from
that target. The event in \eqref{mach:bad} uses a finite rectangle
and fixed integer dimensions. Its probability is continuous in
$t$, so on a sufficiently small common neighborhood the bound
$2C_0 X^{7400}$ holds for all translated blocks. Set
$\omega=10C_0X^{7400}<1/2$. The path bound gives uniform
convergence to $g$, with error at most $2\omega^{j+1}$.
The two truncations can be evaluated from a common product of
$O((j+2)^2B^2)$ gates. The first derivative bound in
\eqref{mach:scores} gives
\[
 |(g^{[j+1]})'(t)-(g^{[j]})'(t)|\le C_2(j+2)^2 B^2\omega^{j+1}.
\]
The series converges uniformly. This proves differentiability and
an error $O(B^2\omega)=O(X^{7198})$ in the derivative on retaining
only the first cut of $2B$ steps.

\paragraph{Two shorter experiments.}
Compare the first cut to this experiment on its last $B$ updates.
Start the binary tracks independently in their stationary laws.
Propagate just those tracks for $B-N$ updates. Insert a blank tape
at that time, then run all gates for $N$ steps. The test of
Section~\ref{mach:coupling} is valid because between the initial
binary row and the final $N$ steps the test requires only the
binary recursion. It permits arbitrary work at that intermediate
time. With common gates, disagreement thus costs $O(X^{7800})$
at the center. The joint experiment needs $O(B^2)$ independent
coordinates including the initial bits. Its derivative error is
$O(B X^{3900})=O(X^{3799})$ by \eqref{mach:scores}.

For every $t$ in the neighborhood the intermediate binary row is
exactly stationary and independent of the remaining gates. Sum
out the earlier updates before making the next comparison. Start
with this row and blank tape. Freeze the bits for the $N$ remaining
steps, use true copies and exact tape outputs, retaining the reset
coins. The probability that any of the five other gates forces
a value on the cone is $O(N^2 X^{100})=O(X^{78})$.
This covers all defects, including errors behind an advancing
wave. The new product has just $O(N^2)$ coordinates, so the
derivative error is $O(N X^{39})=O(X^{28})$. Using $O(B^2)$
coordinates at this step would lose the estimate.

\paragraph{The last reset.}
Condition the frozen experiment on the segment length and origin
offset as in \eqref{mach:bias}. For $\ell\le U$ all prescribed
delimiter and data coordinates lie within the initial row used
by the cone. The only reset sequence needed is the one at the
left delimiter, independent of the data. Let $M_N$ be the count
of its positive coins in the $N$ updates. By the deadline lemma,
a wrong answer requires either $M_N=0$ or a positive coin among
the last $\min(R_\ell,N)$ trials. The risk is bounded by
\[
 r_\ell=e^{-N\rho}+R_\ell\rho .
\]
This remains valid when the runtime exceeds the whole horizon.
The derivative estimate must also account for the distribution
of the length, word and reset history. The absolute logarithmic
derivative of $w_\ell$ is at most $C_3(2+\ell)$, since both
Bernoulli scores are bounded. The word contributes at most
$C_3\ell$ and the coins have total score
$-10b(M_N-N\rho)$. For any one specified successful trial, the
conditional expected count is $1+(N-1)\rho$. Summing this bound
over the recent trials, and observing that the no-reset event
contributes zero to the count, bounds the absolute derivative
of the weighted error at length $\ell$ by
\[
 C_4w_\ell(1+\ell+N\rho)r_\ell .
\]
Averaging over offsets preserves this bound. Terms with
$\ell>U$ in the actual finite experiment have probability
at most $2(1-p_0)^{\lfloor U/2\rfloor}$ by looking for bounding
delimiters on the two sides of the origin. Multiplying by the
$O(N^2)$ bound for the absolute total score still gives a quantity
smaller than any fixed power of $X$.

For the infinite ideal series, both its terms and their derivatives
are dominated locally at fixed $\beta$ by a polynomial times a
geometric sequence. The derivative tail beyond $U$ is bounded by
$C_5\sum_{\ell>U}w_\ell(1+\ell)=O(X^8)$, since
$\mathbf E L^{10}=O(X^{-10})$ and $U^{-9}\le X^{18}$.
In general $\mathbf E L^j=O_j(X^{-j})$ by summing
$\ell^{j+1} p_0^2(1-p_0)^{\ell-1}$ and using $p_0\ge X/4$.
Finally $\rho=O(X^{10})$, $N\rho$ is of order $X^{-1}$ and
$R_\ell=O(\ell^7)$. Thus $\sum w_\ell r_\ell=O(X^3)$ and
\[
 \sum w_\ell(1+\ell+N\rho)r_\ell
 \le O((1+X^{-1})e^{-N\rho})
   +O(X^{10})\big((1+N\rho)\mathbf E L^7+\mathbf E L^8\big)
 =O(X^2).
\]
This proves \eqref{mach:sampling}. The indexed end results are
\texttt{Ordinary.eight} and \texttt{Ordinary.Flip.eight} in the
\texttt{Phase} namespace.

\subsection{From the Gibbs marginal to growing cones}\label{mach:entropy}

This argument concerns the site table of Theorem 1.2. Its feedback
amplitude is $\varepsilon=(X/(1+X))^{10000}(1-X)/(1+X)$.
We first establish a finite-context bound at fixed sufficiently
cold $\beta$. In particular the contexts used below can grow as
$\beta$ increases.

\paragraph{One square.}
Let $\nu$ be the stationary reference law on the reduced letters
and $\mu$ the reduced marginal of any translation-invariant
zero-field Gibbs measure. In a square of side $s$ use increasing
height, then increasing horizontal coordinate. At every site whose
three parents are in the square the conditional law under $\nu$ given
the earlier sites is \eqref{mach:transition}. Indeed its gates
are independent of the incoming row and of all other gates writing
the same row. When some parents are missing the conditional law
is a mixture of the same kernels. Every entry is at least
$m_\beta=X^{301}y/(4q_Y)$, using the two bounds $zX/2,zy/2$
and the final tape bound $z/q_Y$.

Let $R_s$ be the product of the kernels around the torus with
opposite edges identified, evaluated at a fixed reduced pattern.
It need not have total mass one. Comparing the conditional product
for $\nu_s$ to $R_s$, only the bottom row and two side columns
can differ. Hence
\[
 |\log R_s-\log\nu_s|\le3s|\log m_\beta|.
\]
After private summation the periodic weight, summed also over spins,
is a pattern-independent factor times $R_s$ times a spin average
of $\prod_i(1+\varepsilon\sigma_iG_i)$ under the pure Ising
weight. The logarithm of that average is bounded in absolute value
by $2s^2\varepsilon$. For fixed exterior, changing at most $2s$
periodic and $4s$ exterior bonds costs at most $6sB_\beta$ in log
weight, where $B_\beta$ bounds a single absolute log bond weight.
The comparison holds before summing any interior variables, hence
also after summation. Normalization costs the same bound a second
time. Average over exteriors using the box Gibbs identity. We obtain
the pointwise ratio bound and then the entropy bound
\begin{equation}\label{mach:kl}
 D(\mu_s\Vert\nu_s)
 \le \sup_u\log\frac{\mu_s(u)}{\nu_s(u)}
 \le 4s^2\varepsilon+
      (6|\log m_\beta|+12B_\beta)s .
\end{equation}

\paragraph{Uniform finite past.}
Let $E$ be a finite set of predecessors of the origin in this
order, containing all three parents. Put
\[
 d_E=\mathbf E_\mu D\big(\mu(Y_0\in\cdot\mid Y_E)
                 \,\Vert\,K_0(\cdot\mid\text{parents})\big)
\]
for the reduced letters $Y$. Choose $R$ so that $E$ and the
origin lie within radius $R$. Apply the entropy chain rule in
the square of side $s=n+2R$. Factoring both pattern probabilities
in scan order and taking the expectation of their log ratio
writes the divergence as the sum of the expected one-step
divergences. All terms are nonnegative. At each of the $n^2$
central sites retain only the translate of $E$ in the conditioning.
The reference kernel is unchanged, since the parents are retained.
The conditional law under $\mu$ is averaged over the omitted
letters, so convexity of divergence in its first argument bounds
each original term below by $d_E$, using translation invariance.
Thus $n^2d_E$ is at most the right hand side of \eqref{mach:kl}.
First let $n\to\infty$ with $\beta,E$ fixed. This gives
$d_E\le4\varepsilon$ for every such $E$.

\paragraph{The cone.}
Use the row of $2B+1$ letters at height $-B$ centered below the
origin as the base. Sample the whole base from its true Gibbs
marginal in both experiments. In one, expose the remaining cone
under $\mu$. In the other, apply $K_0$ in scan order at every
site, independently given its parents. At height $-j$ expose the
$2j+1$ letters with horizontal coordinates $-j,\ldots,j$, for
$j=B-1,\ldots,0$. All three parents are present at every step.
The revealed contexts are exactly of the allowed finite type.

For a final event at the origin compare hybrid experiments with
the first $i$ reveals from $\mu$ and the rest from $K_0$.
At a change of one step the probability of the event given the
new letter and past is a function into $[0,1]$. Hence the
absolute change is bounded by the mean total variation of that
one-step conditional law from $K_0$ under the actual past.
Pinsker's inequality and Cauchy--Schwarz bound it by
$\sqrt{d_E}\le 2\sqrt{\varepsilon}$, using the weak constant.
Summing over $\sum_{j<B}(2j+1)=B^2$ reveals gives
\[
 2 B^2\sqrt{\varepsilon}\le 8X^{4798}.
\]
This is the telescoping estimate used in \texttt{ConeChance.lean}.
The base pays no entropy cost. The coupling from
Section~\ref{mach:coupling} now replaces the initialized reference
run at the origin by the blank run with stationary bits and $N$
updates at cost $O(X^{7800})$. Freezing the last cone costs
$O(X^{78})$ as before. These comparisons hold for \emph{any}
event on the reduced letter.

\paragraph{Recovering the microscopic letters.}
On the interval $[\log n/a,\log(n+1)/a]$ omit a fraction
$\delta\in(0,1/4]$ at each end. At fixed $\delta$ the distance
of $r=e^{a\beta}$ from either integer endpoint is bounded below
by a positive constant for large $n$. In the first table
$q=(1+r)^{-1}+O(X^{100})$. Its distance to either boundary of
$(1/(n+2),1/(n+1)]$ is at least $c_\delta n^{-2}$.
Conditional Chebyshev for $k/L$, with
$\mathbf E(1/L)=p_0$, gives probability $O_\delta(n^3p_0)=o(1)$
of missing the interval. Also
$\Pr(L<n^H)\le p_0^2 n^{2H}=o(1)$, since $b/a>\max(3,H)$.
Together with the last-reset estimate this puts the frozen tape
in the terminal state for $s_n$ with probability tending to one.
Both bits vanish at the origin in probability by their marginals.
The cone comparison transfers this to $\mu$. The spin agrees with
$s_n$ with probability tending to one by the phase estimates.
Indeed the expected spin of any invariant Gibbs selection lies
between the one-sided field derivatives, by applying the finite
log partition function tangent inequality at fixed exterior,
averaging, dividing by volume and passing to the pressure limit.

For a finite cylinder adjoin the left, right and upper neighbors
of each requested site. A union bound makes all these reduced
letters and spins correct with probability tending to one.
Given these values, the private choices at the requested sites
have separate factors, since each copy, bit index, reset and gate
string occurs only in its own group. For a constant settled
letter the unique minimum has the correct copies, zero indices,
no reset and the all-zero string. The conditional probability
of this choice tends to one by finiteness and a positive gap.
These conditional calculations can be made strictly inside a
larger square, then averaged over its exterior. The bounds are
uniform in the fixed relative interiors and in the selection.
On the averaging windows in Theorem 1.2 the two partial end cells
cost $O(e^{-aB_0}/w)$ in relative length for a window starting at
$B_0$ of width $w$. This tends to zero under the stated width
hypothesis. The omitted portions of complete cells cost at most
$2\delta$. Letting $\delta\downarrow0$ gives the required passage
from programmed sign statistics to cylinder statistics.

\paragraph{Existence and measurability.}
Take the microscopic zero-field periodic laws of side $n!$,
periodically extended to the plane. Each cylinder probability
is continuous in $\beta$ by finite summation. Collect them as
coordinates in a countable product of unit intervals with a
compatible compact metric. To select a measurable convergent
subsequence, at stage $j$ cover the product by finitely many balls
of radius $2^{-j}$. Choose the first ball visited infinitely often
among the currently retained indices, and retain those visits.
The test for infinitely many visits is a countable intersection
of countable unions of Borel tests. Choosing recursively the least
retained index larger than the preceding choice and at least
$j+3$ is thus Borel. The nested index sets give a Cauchy diagonal
at each $\beta$. Consistency and translation invariance pass to
the cylinder limits and the probability extension theorem gives
a measure with these marginals. For any fixed square, all
sufficiently large tori embed it together with its neighboring
ring. Conditioning the finite weight on the complement gives
the fixed-exterior kernel by cancellation. Its average is a finite
sum using only probabilities of ring patterns, hence passes to the
limit. This proves the box Gibbs identity. To include any exterior
cylinder in that identity, first apply it on a larger square
containing the cylinder and the inner square's neighboring ring.
Condition inside this finite kernel and cancel the common weights.
The cylinder identities give the usual conditional Gibbs law. All the cylinder
coordinates are measurable as pointwise limits, as required.

\clearpage
\section{Eliminating the hidden variables}\label{poly:reduction}

The reduction has two limits. First we take the logarithm of a
\emph{finite} family of insertions in the stationary reference process
on the whole plane. This yields one interaction, consistent as the
family grows. A boundary comparison then identifies its pressure with
the microscopic pressure. We give the estimates for the site model
and for both types of vertical activation.

\subsection{The reduction and the scalar}

Write $q_Y$ for the number of tape-cell states, including the wave
flag. Let $X=e^{-b\beta}$, $y=e^{-a\beta}$, $u=X^{100}$,
$Z=1+u+uy$, $K=10^6 b\beta$, and define
\[
 \begin{aligned}
 W&=(1+X^{10})\bigl(1+(q_Y-1)u\bigr)
             \bigl(1+(4q_Y-1)u\bigr)^2,\\
 N_{\rm site}&=(1+uX)(1+u)(1+uy)(1+u)W(1+X)^{10001},\\
 N_{\rm bond}&=(1+uX)(1+u) ZW.
 \end{aligned}
\]
For frozen spins, summing the private indices gives these factors
per site, a stochastic reference update, and the insertions below.
The two factors in $W$ with alphabet size $4q_Y$ are the proposed
copies. Each is summed in the column \emph{receiving} that copy.
Thus distinct update columns use distinct private indices even
though they read common lower letters.

Let $G_i\in\{-1,1\}$ be the display at site $i$ under the appropriate
stationary reference process and let $g=\E G_i$. For the site model
put $S=0$, $f=\varepsilon g$ with
$\varepsilon=(X/(1+X))^{10000}(1-X)/(1+X)$. For vertical activation
use the prescribed $B_d$ in the four-cost model and the proxy
$B_d=18000b$ in the endpoint-dependent model. Put
\begin{equation}\label{poly:linear}
 \begin{aligned}
 S&=\sum_{d=\pm1}\frac{1+dg}{2}
       \frac{e^{-\beta\Gamma_d}+e^{-\beta B_d}}{2Z},\\
 f&=\sum_{d=\pm1}d\,\frac{1+dg}{2}
       \frac{e^{-\beta\Gamma_d}-e^{-\beta B_d}}{2Z}.
 \end{aligned}
\end{equation}
These averages refer to the unperturbed update at the indicated
temperature. They need no independence of the displays.

\begin{proposition}[Effective pressure]\label{poly:result}
For each fixed table of the article and all sufficiently large $\beta$
there is a translation-invariant family $\Psi$ of differentiable
finite-support spin functions, with $\Psi_\varnothing=0$. For each
site $i$, writing $\lambda=X^{101}/4$, it satisfies
\begin{equation}\label{poly:incident}
 \sum_{V\ni i}e^{\lambda\operatorname{diam}_1 V}
 \bigl(\|\Psi_V\|_\infty+\|\partial_\beta\Psi_V\|_\infty\bigr)
 \le X^{17000}.
\end{equation}
For $N=N_{\rm site}$ or $N_{\rm bond}$ as appropriate and with
$\Lambda$ running through squares, the pressure is
\begin{equation}\label{poly:pressure}
\begin{split}
 P(\beta,h)&=\log N+S+
 \lim_{\Lambda\uparrow\Z^2}\frac{1}{|\Lambda|}
       \log\sum_{\sigma_\Lambda}\exp\bigl(\mathcal U_\Lambda(\sigma)\bigr),\\
 \mathcal U_\Lambda(\sigma)
 &=K\!\!\sum_{\langle i,j\rangle\subset\Lambda}\sigma_i\sigma_j
       +(h+f)\sum_{i\in\Lambda}\sigma_i+
         \sum_{V\subseteq\Lambda}\Psi_V(\sigma_V).
\end{split}
\end{equation}
\end{proposition}

All bonds in the spin sum are internal and counted once. If a
disagreeing bond is assigned weight $-2K$ in the exponent and an
agreeing bond weight zero, the scalar in \eqref{poly:pressure} becomes
$\log N+S+2K$. Indeed the number of internal bonds in a square of side
$L$ is $2L^2-2L$. The reduction gives an identity of functions of
$(\beta,h)$. The proof does not differentiate a finite-volume pressure
limit. We prove the proposition through the end of this section.

\subsection{Sources and exact supports}

Let $e=(0,1)$. A source is indexed by a site $i$ in either model.
For vertical activation the source stands for the edge $(i,i+e)$.
Its spin label is $\sigma_i$ in the four-cost case and
$(\sigma_i,\sigma_{i+e})$ in the endpoint-dependent case. Temporarily
allow the labels on different sources to be arbitrary. A source
variable $V_i$ is the excess over one in its local factor. In the
site model $V_i=\varepsilon\sigma_iG_i$. In the bond models let
$c,o$ be the lower and upper reduced letters, $d(c)$ the lower
display, and $r,s\in\{0,1\}$ the corresponding data bits. The exact
insertion is
\begin{equation}\label{poly:excess}
 V_i=\1_{\{r\ne s\}}\frac{\exp(-\beta E)}{u y^{1-r}},
\end{equation}
where $E$ uses the spin label and the letters as in the table.
Indeed on a flip the local sum for the data bit is
$u y^{1-r}+\exp(-\beta E)$, whereas on a nonflip it is unchanged.
The first summand on a flip is the corresponding reference transition
probability times $Z$.

For a finite set $F$ of sources define
\[
 Z_F^*=\E\prod_{i\in F}(1+V_i),\qquad
 H(F)=\log Z_F^*-\sum_{i\in F}\E V_i,\qquad
 \phi_T=\sum_{F\subseteq T}(-1)^{|T|-|F|}H(F).
\]
All expectations here are over the reference process, with the spin
labels held fixed. Finite inclusion-exclusion gives
\begin{equation}\label{poly:finite}
 \log Z_F^*=\sum_{i\in F}\E V_i+\sum_{T\subseteq F}\phi_T .
\end{equation}
The function $\phi_T$ depends only on the labels in $T$, even when
some of its spin dependence cancels. For instance,
$\phi_{\{i\}}=\log(1+\E V_i)-\E V_i$ stays on that singleton.
For $i\ne j$ the exact two-source term is
\[
 \phi_{\{i,j\}}=\log\!\left(
  1+\frac{\E(V_iV_j)-\E V_i\,\E V_j}
          {(1+\E V_i)(1+\E V_j)}\right).
\]
In particular the mixed coefficient of two distinct source
parameters at zero is the covariance. For repeated occurrences of
a single source in the logarithm the quadratic coefficient is
$-(\E V_i)^2/2$. Distinct and repeated occurrences both enter our
bounds.

In the four-cost case $E$ is determined once the lower row and
the label are given. The reference flip probability
$u y^{1-r}/Z$ then gives $\E(V_i\mid\text{lower row})=e^{-\beta E}/Z$.
Averaging the constant and spin parts proves
$\E V_i=S+f\sigma_i$ in \eqref{poly:linear}. This cancellation
cannot be applied independently to both factors in $\E(V_iV_j)$.
For example, if $j=i+e$, write $c,o,p$ for the three consecutive
letters. The product uses
\[
 \1_{\{r(c)\ne r(o),\,r(o)\ne r(p)\}}\,
 \frac{e^{-\beta(E_i(c,o)+E_j(o,p))}}
      {u^2 y^{2-r(c)-r(o)}} .
\]
The same random $o$ enters both factors. Here $r(c)$ denotes the
data bit of $c$. We retain this dependence in every product.

\subsection{The finite history of a source product}\label{poly:history}

Fix a cold real center $\beta$. Keep the block side
$B=\lceil X^{-101}\rceil$ fixed when varying the temperature locally.
Group the six independent update gates per site into $B$ by $B$
blocks. Let $\pi(i)$ be the block containing the source address $i$.
For a vertical source, by stationarity we may evaluate the hidden
letters at $i-e,i$ by translating the entire hidden
sample by one row and leaving the fixed spin labels at their original
addresses. Thus the same block can return the upper letter and the
letter one step earlier at every address. This convention also covers
the first row in a block.

For $w=(a_1,a_2)$ in block coordinates let
\[
 W_w=[a_1-2,a_1+2]\times[a_2-1,a_2],\qquad
 D_w=[a_1-2,a_1+2]\times\{a_2-2\},
\]
with integer intervals. The $10$ blocks in $W_w$ supply the gates.
The five in $D_w$ supply their top rows as incoming letters.
The radius-one cone of every target is contained in this diagram.
Call $w$ bad if its output can differ for two incoming assignments.
This is a test of the gates in $W_w$ only. For an edge source, the
output includes both the usual block and the block one step earlier.
With the first input row at time $(a_2-1)B-1$, the two update
durations for row offset $j$, $0\le j<B$, are $B+j+1$ and $B+j$.
The erasure estimate applies to both, with a full $B$ steps available
even for the earliest target. The two failure probabilities are each
at most $C_0 X^{7598}$ by \eqref{mach:bad}. A union bound gives,
for either model and sufficiently small $X$,
\begin{equation}\label{poly:bad}
 \Prob(w\text{ bad})\le p=C_0 X^{7400}.
\end{equation}
We can enlarge $C_0$ once for the fixed alphabet.

Start with $U=\pi(T)$ for a nonempty finite set of source addresses
$T$. From each bad center reached, add \emph{all} its five
predecessors. Each bad path of $n$ successive calls requires $n$
failures in disjoint test windows, because the block row decreases by
two per call. The probability of any such path is at most
$|U|(5p)^n$. Hence the closure $C$ is finite almost surely. Equivalently,
start with $U$ and repeatedly take the union with $D_w$ for all
currently present bad $w$, until the set stabilizes. The history is
the triple $(U,C,A)$ where $A$ is the set of bad members of $C$.
Allowed histories require $C$ to be the \emph{least} closure under
the indicated calls, with $A\subseteq C$. Their events
\[
 E_{C,A}=\{w\text{ bad for }w\in A,\quad
                 w\text{ good for }w\in C\setminus A\}
\]
partition the gate samples up to a null set for each fixed $U$.
On the event of a history, all requested letters are determined by
its gates. Compute them starting at the earliest centers, using any
input at good centers.

Use the enlarged footprint $J_w=W_w\cup D_w$. Join centers of $C$
whose footprints intersect. A polymer $P$ is one connected history,
with data $U_P,C_P,A_P$ and block support
$J_P=\bigcup_{w\in C_P}J_w$. Every component of a history is a
polymer. In fact a predecessor call joins its endpoints, so each
component is closed under calls and reached from its own nonempty
set of roots. Conversely any family with pairwise disjoint $J_P$
merges uniquely to a history. Polymers retaining different root
or failure labels are distinct even if their supports coincide.

For complex $z$ near $\beta$ write $\rho_w(z)$ for the ratio of
the current block gate probability to its value at $\beta$. Use
$\E_\beta$ for the central product law. A polymer has activity
\begin{equation}\label{poly:activity}
 w_P(F;z)=
 \sum_{\substack{T\subseteq F\\\pi(T)=U_P}}
  \E_\beta\left[\1_{E_{C_P,A_P}}
     \prod_{w\in J_P}\rho_w(z)\prod_{i\in T} V_i(z)\right].
\end{equation}
Define $\ell_P$ by keeping $|T|=1$ only. Values on the event in
\eqref{poly:activity} are local in the footprint, and the integrand
is zero elsewhere. The additional ratio for each unused block has
expectation one. A shared block is reweighted \emph{once}, regardless
of how many queries use it.

At the center $\rho_w=1$. Expand the finite product for $Z_F^*$,
split each expectation by its history, and decompose into components.
Only distinct components allow independent integration. Conversely
the site subsets appearing in a compatible family have a unique
union, since the components have disjoint root sets. We obtain
\begin{equation}\label{poly:gas}
 Z_F^*=\sum_{\mathcal P\text{ compatible}}\prod_{P\in\mathcal P}w_P(F;\beta),
 \qquad \sum_{i\in F}\E V_i=\sum_P\ell_P(F;\beta).
\end{equation}
The empty family contributes one. The second identity uses that
a history from one selected site has a single component. For fixed
$F$ the initial splitting is absolutely integrable by boundedness
and the partition of events. The same identities hold at nearby
real $z$ by finite change of measure on each footprint and the
termination estimate below.

\subsection{Counting and complex distortion}\label{poly:counting}

Take $|z-\beta|<2X^{210}$. Each gate probability has the form
$e^{-mz}F(e^{-az},e^{-bz})$ with $m\ge0$ and $F$ rational, regular
and nonzero at $(0,0)$. For example the three outcomes for the
bond data bit have probabilities $1/Z,uy/Z,u/Z$ for retaining,
forcing one and forcing zero. For a copy with $k$ possible letters
the retain numerator is $1-u$ and each replacement numerator is $u$,
with denominator $1+(k-1)u$. Thus the finitely many logarithmic
derivatives are bounded by a constant $D$ on this disk when $\beta$
is large. Coordinate ratios integrate to one under the corresponding
central gate probabilities because the new rational probabilities sum
identically to one. Integrating their logarithmic derivatives and using
$B^2\le4X^{-202}$ gives
\begin{equation}\label{poly:rn}
 |\rho_w(z)|\le\exp(6B^2D\,2X^{210})
    \le \exp(48D X^8)\le2.
\end{equation}
For nearby real parameters this multiplies the probability of a
bad test by at most $2^{10}$. The previous path estimate therefore
still gives termination. The block reweighting proves analyticity
of every term in \eqref{poly:activity}, since only finite gate
products occur. All constants below may depend on the fixed table.

We split the uniform complex bound on $|V_i|$ as $\eta r$. One
factor $\eta$ is reserved for the order of the expansion. The other
factor $r$ pays for the choices of sites. Valid choices are
\[
 \begin{array}{c|cc|c}
             &\eta&r&B^2r\\ \hline
 \text{site}&X^{9000}&C X^{1000}&\le4C X^{798}\\
 \text{vertical}&X^{9600}&C X^{299}&\le4C X^{97}.
 \end{array}
\]
For the site model use $|e^{-bz}|\le e^b X$ and
$|1+e^{-bz}|\ge1/2$. On a flip, the net energy in
\eqref{poly:excess} is $E-100b-(1-r_{\rm bit})a\ge9899b$
with $r_{\rm bit}$ the lower bit, since $a\le b$.
The complex factor has modulus at most $e^{9899b}X^{9899}$
as $\Re z\ge\beta-1>0$. This bound allows arbitrary fixed high costs.

For each polymer write $s=|U_P|\ge1$, $n=|A_P|$ and $m_P=|J_P|$.
We record the three estimates needed to sum all positions and
labels.
\begin{enumerate}
\item The $n$ bad centers can be colored by their column modulo five
and row modulo two. Within a color their test windows are disjoint.
A color with at least $n/10$ centers gives
\[
   \Prob_\beta(E_{C_P,A_P})\le p^{n/10}
         \le \big((1+C_0)X^{740}\big)^n.
\]
The number of centers is at most $s+5n$, since each nonroot center
is a predecessor of at least one bad center. Hence
$m_P\le15(s+5n)\le75(s+n)$.
\item Fix one block $w\in J_P$. One center covering $w$ has at most
15 choices. Each center has at most $9\cdot5-1=44$ distinct
neighbors in the overlap graph. A traversal of a spanning tree
of $k$ centers uses $2(k-1)$ steps and records the visited set.
For each such set the root and bad flags have at most $4^k$
assignments. Summing for $1\le k\le s+5n$ bounds the number of
polymers at fixed $s,n$ by $C_1^{s+n}$, with
$C_1=15(2\cdot44^2\cdot4)^5$. No choice of parent or discovery
order appears in the activity.
\item The block union has interval projections because adjacent
footprints intersect. Each projection has length at most $m_P$
blocks. The union $R_P$ of the physical sites in these blocks
has $\ell^1$ diameter at most $2Bm_P$. Thus
$\lambda\operatorname{diam}_1 R_P\le m_P$.
\end{enumerate}

The sum over nonempty subsets of a selected block, charged $r$
per site, is $(1+r)^{B^2}-1\le2B^2r$ when $B^2r\le1$.
Define
\begin{equation}\label{poly:budget}
 b_P=e^{3m_P}\,2^{m_P}\Prob_\beta(E_{C_P,A_P})
                   \big((1+r)^{B^2}-1\big)^s .
\end{equation}
Here $2^{m_P}$ pays for \eqref{poly:rn}. The exponential factor
reserves one $m_P$ for diameter and two for overlapping polymers.
With $C_2=C_1(2e^3)^{75}$ and $c=(1+C_0)X^{740}$,
\begin{equation}\label{poly:sum}
 \sup_w \sum_{P:\,w\in J_P} b_P
 \le \sum_{s\ge1,\ n\ge0} (C_2\,2B^2r)^s(C_2 c)^n
 \le 4C_2\,2B^2r\le1 .
\end{equation}
Indeed both ratios tend to zero. In particular $b_P\le1$ and
$\sum_{Q:\,J_Q\cap J_P\ne\varnothing}b_Q\le m_P$. These estimates
account for all overlaps, including distinct histories with the
same footprint.

\subsection{A logarithm with a summable remainder}\label{poly:deletion}

Here is the hard-core summation argument used for the present
activities. It proceeds by deletion. All coefficients below depend
on the source labels and on $z$ in the disk, and the norms take
suprema over those parameters.

A function $A$ of the available set $F$ has the unique expansion
\[
 A(F)=\sum_{T\subseteq F}\widehat A(T).
\]
The coefficients are the inclusion-exclusion differences used in
\eqref{poly:finite}. Multiplication takes unions of supports, since
$\1_{T\subseteq F}\1_{U\subseteq F}=\1_{T\cup U\subseteq F}$.
In particular a repeated spin or a repeated insertion is still tagged
by its site. With a root footprint $R_P$ use the norm
\[
 \|A\|_P=\sum_T e^{\lambda\operatorname{diam}_1(R_P\cup T)}
      \sup_{z,\,\text{labels}}|\widehat A(T)|.
\]
The sum runs over finite source sets, including the empty set.
If $J_Q$ intersects $J_P$ then $\|AC\|_P\le\|A\|_P\|C\|_Q$.
Indeed $R_P\cup T$ and $R_Q\cup U$ share a point, so the diameter
of their union is at most the sum of the diameters. This also
applies when $Q=P$. Series with summable norm bounds can be
summed coefficient by coefficient, and evaluation at any $F$ is
bounded by the norm.

For the activities in \eqref{poly:activity}, all $T$ are nonempty
subsets of $R_P$. The estimates just proved give
\begin{equation}\label{poly:activitybound}
 \|w_P\|_P\le\eta b_P e^{-2m_P},\qquad
 \|w_P-\ell_P\|_P\le\eta^2 b_P e^{-2m_P}.
\end{equation}
For the latter bound $|T|\ge2$. In each case take the indicated
power out of $\eta^{|T|}$, then sum $r^{|T|}$ over all site subsets
meeting precisely the selected blocks.

Let $\mathcal Z(A)$ be the sum over compatible subfamilies of a
\emph{finite} set $A$ of polymers, suppressing the arguments $F,z$
and the spin labels. For $P\notin A$ put
$D=\{Q\in A:J_Q\cap J_P=\varnothing\}$ and
\[
 I(P,A)=w_P\,\mathcal Z(D)/\mathcal Z(A).
\]
Separating subfamilies containing $P$ gives
$\mathcal Z(A\cup\{P\})=\mathcal Z(A)(1+I(P,A))$. We claim that
every $\mathcal Z(A)$ is nonzero and that
\begin{equation}\label{poly:increment}
 \|I(P,A)\|_P\le\eta b_P/2,\qquad
 \|I(P,A)-w_P\|_P\le\eta^2 b_P .
\end{equation}

Induct on $|A|$. Nonvanishing follows by deleting any one member
and using the first estimate for the smaller family, starting at
$\mathcal Z(\varnothing)=1$. List $A\setminus D$ as
$Q_1,\ldots,Q_k$. Start with $w_P$ and divide successively by
$1+I(Q_j,D\cup\{Q_1,\ldots,Q_{j-1}\})$ to obtain $I(P,A)$.
The denominators use strictly smaller families, and each $Q_j$
overlaps $P$. By expanding the geometric series, the $j$th
division costs a factor at most
\[
 (1-\eta b_{Q_j}/2)^{-1}\le e^{\eta b_{Q_j}} .
\]
For clarity, multiply the current numerator by the geometric
series term by term. Its constant term leaves the numerator
unchanged, and each following multiplication uses the overlapping
root inequality. No extra root diameter is charged for the
constant term. Put $v=\sum_j\eta b_{Q_j}\le\eta m_P$. Every
partial result has norm at most
\[
 \eta b_P e^{-2m_P+v}\le\eta b_P e^{-m_P}\le\eta b_P/2 .
\]
At each step the change is the negative of the new result times
the increment in the denominator. Summing the changes bounds
the difference from $w_P$ by
$\eta b_P e^{-m_P}v\le\eta^2 b_P$. These arguments include the
empty list and complete the induction.

The small logarithm $L(P,A)=\log(1+I(P,A))$ is given by its
series about one. The terms of degree at least two cost at most
$2\|I(P,A)\|_P^2$. Thus
\begin{equation}\label{poly:step}
 \|L(P,A)\|_P\le\eta b_P,\qquad
 \|L(P,A)-\ell_P\|_P\le3\eta^2 b_P .
\end{equation}
For the latter, add the series tail, the difference in
\eqref{poly:increment} and the second estimate of
\eqref{poly:activitybound}. Sum the increments from the empty
family to $A$ to define $\mathcal L(A)$. The exponential of this
sum is $\mathcal Z(A)$. Interchanging adjacent insertions leaves
the exponential of the two-step sum unchanged, and either two-step
sum has imaginary part of absolute value at most $2<\pi$.
Hence the sums agree exactly, proving order independence.

Fix a site $i$. To bound coefficients with $i\in T$, first insert
all polymers whose footprint omits $\pi(i)$. This partial logarithm
is unchanged on removing $i$ from $F$, so all these coefficients
vanish by inclusion-exclusion. Only the remaining steps contribute.
By \eqref{poly:step} and \eqref{poly:sum},
\begin{equation}\label{poly:pin}
 \sum_{T\ni i}e^{\lambda\operatorname{diam}_1 T}
 \sup_{z,\,\text{labels}}\left|
 \widehat{\mathcal L(A)-\sum_{P\in A}\ell_P}(T)\right|
 \le3\eta^2\sum_{\substack{P\in A\\\pi(i)\in J_P}} b_P
 \le3\eta^2 .
\end{equation}
This order can depend on $i$. The resulting coefficients do not.

For fixed $F$, increments vanish unless some $i\in F$ hits their
footprint. The sum of $b_P$ over such hits is at most $|F|$,
so \eqref{poly:step} gives uniform convergence over increasing
finite families exhausting the countable collection. The same
bound applies to the sum of linear terms by
\eqref{poly:activitybound} or by direct restriction to singletons.
The limits are holomorphic, by uniform convergence of the finite
expressions. For nearby real $z$, the increments are real since
their arguments lie in $(1/2,3/2)$ or at the endpoints. Thus
\eqref{poly:gas} identifies the limit of the corrected logarithm
with $H(F)$ at that temperature. This also proves its independence
of the auxiliary block grid. Indeed two blockings of the same
primitive gates give the same local letters almost surely, by finite
backward determination for each, applied to the same update from a
row below both histories. The same argument under translations
proves covariance of all support coefficients. In particular,
ceilings defining $B$ do not enter any $\beta$-derivative.

Passing first to any finite collection of $T$ in
\eqref{poly:pin}, then taking the supremum over such collections,
gives a common majorant for the analytic extensions of $\phi_T$.
Cauchy's estimate on the circle of radius $X^{210}/2$ gives
\begin{equation}\label{poly:derivative}
 \begin{split}
 \sum_{T\ni i}e^{\lambda\operatorname{diam}_1 T}
   \bigl(\|\phi_T\|_\infty+\|\partial_\beta\phi_T\|_\infty\bigr)
 &\le 3\eta^2(1+2X^{-210})\\
 &\le\begin{cases}
   X^{17000}&\text{site},\\
   X^{18989}&\text{vertical}.
 \end{cases}
 \end{split}
\end{equation}
Before absorption the leading powers are $X^{17790}$ and
$X^{18990}$. No count of spin assignments enters the Cauchy bound,
since the coefficient norm already includes the supremum over all
assignments. For the site and four-cost tables we take
$\Psi_T=\phi_T$.
For a single source $i$ with either spin label, the linear sum
$\sum_P\ell_P(\{i\};z)$ converges locally uniformly by
\eqref{poly:activitybound} and \eqref{poly:sum}. Thus the two
values $S\pm f$ (with $S=0$ in the site model) extend holomorphically.
Their half difference extends $f$. Together with
\eqref{poly:pin} this gives the local analytic bounds on the
compensated exponents used in Section~\ref{phase:regular}.

\subsection{The endpoint-dependent table}\label{poly:proxy}

Let the disfavored cost be $B(\sigma_i,\sigma_{i+e},c,o)\ge18000b$.
Use three auxiliary tables. The proxy retains $\Gamma_d$ on
agreement of the lower spin with the display and uses $18000b$
otherwise. The padded table uses $18000b$ on agreement and retains
$B$ on disagreement. The flat table always uses $18000b$. Applying
\eqref{poly:excess} on the two events separately gives the
pointwise identity
\[
 V_i=V_i^{\rm proxy}+V_i^{\rm padded}-V_i^{\rm flat}.
\]
The same reference law works for all four tables. Consequently
\begin{equation}\label{poly:mean}
 \E V_i=S+f\sigma_i+\Delta(\sigma_i,\sigma_{i+e}),\qquad
 \Delta=\E V_i^{\rm padded}-\E V_i^{\rm flat}.
\end{equation}
The lower-row cancellation is used only for the proxy.

For either of the last two terms the net energy is at least
$17899b$, so its insertion is bounded on the complex disk by
$C_h X^{17899}$ with $C_h=e^{17899b}$. Apply \eqref{poly:activity}
with just the one source $i$. The histories are connected, $s=1$
and the address is fixed, so no sum over the $B^2$ choices in a
block is incurred. Using \eqref{poly:rn} and the counting bounds,
the entire mean has an analytic extension bounded by
\[
 C_h X^{17899}\sum_{n\ge0} C_2^{1+n} c^n
       \le 2C_2 C_h X^{17899}.
\]
Here $c$ is the small ratio parameter of \eqref{poly:sum}.
This estimates the effect of varying both the insertion and the
reference law. The same Cauchy circle as before gives
\[
 \|\Delta\|_\infty+\|\partial_\beta\Delta\|_\infty
 \le 4C_2 C_h X^{17899}(1+2X^{-210})\le X^{17501}.
\]
Add $\Delta$ to $\phi_{\{i\}}$ at every edge address $i$,
leaving all other terms unchanged. Call the resulting family
$\widetilde\phi$. By \eqref{poly:derivative} its weighted incident
sum, including the derivative, is at most
$X^{18989}+X^{17501}\le X^{17500}$.

Finally, restore the actual spin labels and put
\[
 V(T)=T\cup(T+e),\qquad
 \Psi_V(\sigma_V)=
    \sum_{T:\,V(T)=V}\widetilde\phi_T
        \bigl((\sigma_j,\sigma_{j+e})_{j\in T}\bigr).
\]
The sum is finite since $T\subseteq V$. A site $i$ in $V(T)$
forces $i$ or $i-e$ to belong to $T$, and
$\operatorname{diam}_1 V(T)\le\operatorname{diam}_1 T+1$
for nonempty $T$. Thus the incident sum grows by at most
$2e^\lambda\le4$, proving \eqref{poly:incident}. On a square of
side $L$, if all lower addresses in the square are included, the
terms omitted by restricting to endpoint sets inside the square
have total norm at most $L X^{17500}$. Every omitted $T$ must
meet the top row.

\subsection{The row trace and the pressure}\label{poly:seam}

Fix real $\beta$ in the cold range, a field $h$, and a square
$\Lambda$ of side $L\ge3$. Let $p_\beta(v_i\mid v_{i-e-e_1},
v_{i-e},v_{i-e+e_1})$ be the normalized one-site kernel on reduced
letters, with $e_1=(1,0)$. Write $p_i^{\rm per}(v)$ for its value
using periodic indices. Summing the private variables gives
\begin{equation}\label{poly:trace}
 \begin{split}
 Z_{\rm per}
 &= N^{L^2}\sum_{\sigma_\Lambda}
    \exp\biggl(K\sum_{\langle i,j\rangle_{\rm per}}\sigma_i\sigma_j
           +h\sum_{i\in\Lambda}\sigma_i\biggr)\\
 &\qquad{}\times\sum_{v_\Lambda}
       \prod_{i\in\Lambda}p_i^{\rm per}(v)
       \prod_{i\in\Lambda}\bigl(1+V_i^{\rm per}(\sigma,v)\bigr).
 \end{split}
\end{equation}
For a vertical insertion the second product is indexed by the
lower endpoint. Each factor uses the original pair $i,i+e$.
The reference product in this formula implements the trace over
successive rows. Its total mass need not equal one.

Let $\mu_\Lambda(v)$ be the probability of this pattern under the
whole-plane reference process. Every one-site transition is strictly
positive at fixed $\beta$, since the noise permits each output
letter for every input. Denote the minimum of the finite list of
entries by $m>0$. Reveal the pattern in increasing row order and
from left to right within each row. Conditional on the full past,
updates in the same row are independent, since the incoming copies
and the remaining gates belong to distinct columns. Thus the
conditional probability of the next letter, given the revealed
prefix, is an average of the kernel over the unobserved parents.
In particular it is at least $m$, so all prefixes have positive
probability. When the three parents are inside the square this
average is exactly $p_i^{\rm per}(v)$. The bottom row and two
outer columns contain at most $3L$ exceptions. At each exception
both factors lie in $[m,1]$. The chain rule therefore gives
\begin{equation}\label{poly:ratio}
 \left|\log\frac{\prod_i p_i^{\rm per}(v)}{\mu_\Lambda(v)}\right|
       \le 3L|\log m|.
\end{equation}

In the vertical models first delete the $L$ insertions wrapping
across the top. Each real factor is between $1$ and
$1+X^{9899}$, at logarithmic cost at most $X^{9899}$.
Apply \eqref{poly:ratio} and average the remaining internal
product under the reference law. Extend the spins arbitrarily
outside the square and restore the $L$ insertions from the top
row to the next row of the whole-plane process. This costs at
most another $L X^{9899}$ in the logarithm. For the site model
one uses \eqref{poly:ratio} directly. These comparisons hold
after summation since all weights are positive.

The resulting insertion average is $Z_\Lambda^*$ of
\eqref{poly:finite}. Its log contributes $L^2 S$ and the field
$f$ on every site. Its remaining terms are exactly the internal
$\Psi$ sum in \eqref{poly:pressure}, up to the endpoint error
just proved. Dropping the $2L$ periodic Ising bonds costs at
most $2L|K|$. Combining the comparisons yields
\[
 \left|\log Z_{\rm per}-L^2(\log N+S)
       -\log\sum_{\sigma_\Lambda}\exp\mathcal U_\Lambda(\sigma)
 \right|\le L\big(3|\log m|+2|K|+2X^{9899}+X^{17500}\big).
\]

For completeness the microscopic pressure exists with either free
or periodic boundaries. At fixed $(\beta,h)$ all local exponents
are bounded. Removing periodic bonds changes the logarithm by
$O(L)$. Divide the free square into squares of side $l\le L$
and a remainder of area at most $2lL$. Removing the bonds between
squares and isolating each remaining site costs $O(L^2/l+lL)$
in the logarithm. The per-site logarithms are uniformly bounded
by finiteness of the alphabet and boundedness of the exponents.
Hence at fixed $l$ the limsup and liminf as $L\to\infty$ both
differ from the side-$l$ free value per site by $O(1/l)$,
with constant independent of $l$. Sending $l$ to infinity gives
existence. Dividing the previous comparison by $L^2$ now proves
\eqref{poly:pressure} and finishes the proof of
Proposition~\ref{poly:result}.\hfill$\square$

\clearpage
\section{Coexistence, regularity and thermal jumps}\label{phase:section}

This section proves the two-phase comparison used in
Theorems~\ref{eq:thmA}, \ref{act:sharp} and \ref{act:power}
and Appendix~\ref{ro:field}. A uniform estimate of pressure by an
absolute value would leave open a smooth rounding at its minimum.
Here two different finite-volume trials produce separated supporting
slopes of the limiting pressure. We construct the trials first. The
comparison of their slopes in the temperature direction is a separate
step.

\subsection{Hypotheses and normalization}\label{phase:budget}

Write $X=e^{-b\beta}$, $J=10^6 b$, $K=J\beta$, $u=h+f(\beta)$ and
\[
 x=X^{101},\qquad c=\tfrac14,\qquad \rho=cx/2,\qquad
 \zeta=X^{17000},\qquad \omega=e^{-3K}.
\]
Throughout this section $d(S)$ is the maximum-coordinate diameter.
The reduction in Section~\ref{poly:reduction} gives translation-invariant
spin terms on
nonempty finite supports with
\begin{equation}\label{phase:incidence}
 \sup_z\sum_{S\ni z}e^{cx d(S)}
   (\|\Psi_S\|_\infty+\|\partial_\beta\Psi_S\|_\infty)
 \le \zeta\le x^{168}.
\end{equation}
This follows from \eqref{poly:incident} since $101\cdot168=16968$
and the maximum-coordinate diameter is bounded by the taxicab diameter. Only the undifferentiated norm is needed to
construct coexistence. The terms are independent of $h$, with
$|f|=o(1)$. In the site model vary $h$ in $[-1,1]$. In the
activated models use $u$ in $[-1,1]$ as field coordinate. In both
cases $|u|\le2$ and the endpoints have opposite signs with
$|u|\ge3/4$ once sufficiently cold.

The pressure after subtracting the scalar from the reduction and
the aligned bond term $2K$ is denoted by $q(\beta,u)$. In the
following argument we use the joint continuity of the original
pressure, which follows from the finite alphabet and bounded energies
by the uniform per-site Lipschitz bound on finite squares. For
thermal differentiability off coexistence we will also use the
local analytic bounds on the reduced exponents for the site and
four-cost models. They are unnecessary for the field comparison.

\newtheorem{phasecomparison}[theorem]{Proposition}
\begin{phasecomparison}[Two-phase comparison]\label{phase:theorem}
Suppose the jointly convex microscopic pressure is given by \eqref{eq:weak} up to a
differentiable field-independent scalar, with $f$ differentiable,
and satisfies the hypotheses above. At sufficiently large $\beta$
there is a unique minimizer $h_*(\beta)$, continuous in $\beta$.
It obeys \eqref{phase:location} and \eqref{phase:lip}. In the interior
of the specified interval its field derivative jumps by at least
$2(1-2\omega)$ at $h_*$. On either open side in that interval $P$ is
$C^2$ in $h$ and its slope is within $2\omega$ of
$\operatorname{sgn}(h-h_*)$. Along differentiable probe paths through
coexistence, the thermal slope jump satisfies \eqref{phase:jump}.
For the microscopic models here the off-curve susceptibility is
positive. With the additional analytic exponent bounds of the site
and four-cost models, $P(\beta,0)$ is also differentiable off the
curve.
\end{phasecomparison}

For any finite $D\subset\Z^2$ let $p(D)$ count nearest-neighbor
edges leaving $D$, each once. Let $R(D)$ be their inner endpoints,
$I(D)=D\setminus R(D)$, and $\sigma^s$ the extension of the spins
by $s=\pm1$ outside $D$. Write $B_D(\sigma^s)$ for the number of
disagreeing edges with at least one endpoint in $D$. Define $Z_s(D)$
by summing the exponential of
\begin{equation}\label{phase:exponent}
 u\sum_{v\in D}\sigma_v-2K B_D(\sigma^s)
 +\sum_{S\cap D\ne\varnothing}\left[
 \Psi_S(\sigma^s)-\left(1-\frac{|S\cap D|}{|S|}\right)\Psi_S(s)\right].
\end{equation}
Here $\Psi_S(s)$ means the value on the constant configuration. The
last subtraction makes removal of one pinned site exact. Put
$Z_s(\varnothing)=1$. The normalized spin law is $\mu_s^D$.

For $N_S=\|\Psi_S\|_\infty$, call $S$ crossing if it meets
both $D$ and its complement. Choose a point of $S\cap D$. A shortest
coordinate path to a point outside $D$ can stay in the rectangle
spanned by the two points. Hence some point of $R(D)$ lies within
$d(S)$ of the chosen point. Summing first at all possible chosen
points for each rim site gives
\begin{equation}\label{phase:boundary}
 \sum_{S\ {\rm crossing}} N_S
 \le p(D)x^{168}\sum_{y\in\Z^2} e^{-cx \|y\|_\infty}
 \le p(D)(1+4/c)^2 x^{166}.
\end{equation}
For the first inequality, at distance $j$ from a given rim site
the incident sum costs at most $x^{168}e^{-cx j}$. Bound the sum over the whole lattice by
$x^{168}(1+4/(cx))^2$, using
$\|z\|_\infty\ge\|z\|_1/2$ and a product of two geometric sums.
With $K$ per internal bond already subtracted, binding the
exterior changes the free log partition sum by at
most $2Kp(D)+2p(D)(1+4/c)^2 x^{166}$. Both normalized square
limits equal $q$ at each fixed temperature.

\subsection{The finite contour estimate}\label{phase:outer}

Call $D$ admissible if it is finite, nonempty and its complement is
nearest-neighbor connected. We need no connectedness of $D$. At
fixed $\beta,u$ and color $s$ put
\[
 \Delta_s(D)=\log Z_{-s}(D)-\log Z_s(D).
\]
The induction premise for this subsection is
\begin{equation}\label{phase:prior}
 \Delta_s(U)\le p(U)\quad\text{for every admissible }U
                     \text{ with }d(U)<d(D).
\end{equation}
We prove a bound conditional on the exterior of a filled domain.
The conditioning will be needed in the comparison of two pin
probabilities.

Take the nearest-neighbor components of the sites with spin $-s$.
Fill each by adjoining the finite components of its complement,
then keep the inclusion-maximal fills. These sets $Q$ cover all
defects, are connected with connected complements and lie in $D$.
In fact $D^c$ joins the unbounded component of the complement of
every original defect component. A cut edge of a fill has its inner
endpoint in the original component, its outer endpoint outside the
defects. Two distinct components lie either in a hole of one another
or each in the other's unbounded exterior. In the former case the
inner fill is contained in the outer one. In the latter case each
hole of one component is also outside the other's fill, since it
joins its bounding component without crossing the other. The two
fills are disjoint, and adjacency would join the original components
across an edge. In particular an occurring outer fill has all of
$R(Q)$ at spin $-s$ with every exterior neighbor at spin $s$.

Fix a possible $Q$ and a spin assignment outside it. If occurrence is
possible, compare the two restrictions in which the rim is frozen
at $a=-s$ and at $a=s$, with the entire interior $I=I(Q)$ summed
freely. The former contains the occurrence event. The latter is a
subset of the fiber used for normalization. The two restricted
weights have the form
\begin{equation}\label{phase:factor}
 C_{\rm out}\exp\{a u|R(Q)|-2Kp(Q)\mathbf1_{\{a=-s\}}\}
 Z_a(I)\,\exp(e_a),\qquad
 |e_a|\le \big[x^{168}+12(1+4/c)^2x^{166}\big]p(Q).
\end{equation}
Indeed the strong terms split exactly, since every neighbor of $I$
outside $I$ is on the rim. Put the outer compensation terms and
all raw terms missing $Q$ into the same constant for both colors.
Terms contained in $I$ cancel against the reference exponent there.
For the remaining error charge $N_S$ to each support meeting the rim
and $3N_S$ to each support crossing $I$. This pays for the raw term,
the interior copy and its compensation even if the support crosses
without touching the rim. Now $p(I)\le4|R(Q)|\le4p(Q)$, so
\eqref{phase:boundary} proves the pointwise bound before summation,
which implies the same bound on the log of the summed ratio.

The complement of $I$ is connected, since each removed rim vertex
touches $Q^c$. For nonempty $I$, removing the rim drops the
maximum-coordinate diameter strictly by removing all extremal
coordinate lines. Thus \eqref{phase:prior} applies to $I$, and the
empty interior contributes ratio one. Using $2|u|\le4$, the
logarithm of the ratio in \eqref{phase:factor} is at most
\[
 p(Q)\big[-2K+8+2x^{168}+24(1+4/c)^2x^{166}\big]
 \le -3Kp(Q)/2 .
\]
Consequently, for any nonnegative function $F$ of the spins outside
$Q$,
\begin{equation}\label{phase:conditional}
 \E_{\mu_s^D}[\mathbf1_{\{Q\ {\rm outer}\}}F]
 \le b_Q\,\E_{\mu_s^D}F,\qquad b_Q=e^{-3Kp(Q)/2}.
\end{equation}
Only a single fill at a time is required. In the simultaneous version
of the argument one multiplies the interior partition sums and
charges each crossed interior separately.

For a given site there are at most $l6^{2(l-1)}\le72^l$ possible
fills of perimeter $l$ containing it. Here is the coding argument.
The dual cut is connected as a set of dual edges with adjacency by
a shared endpoint. Otherwise one component of the dual cut would
itself have even degree at every dual vertex. Parity of its crossings
along a primal path from infinity would then be path independent,
since the elementary square cycles generate finite cycles modulo
two. The parity is constant on each of the connected sets $Q,Q^c$,
and an edge in the component forces the constants to differ.
Every cut edge would have to belong to that component. The cut thus
has a spanning tree in its edge adjacency graph of maximum degree
six. The first exit along a fixed ray from the given site has at
most $l$ choices, since projection onto either axis has length at
most $l$ by counting the two exits on each occupied line. A tree
tour from that edge takes $2(l-1)$ steps. The cut determines the fill
by the same parity rule, and the projection bound gives $|Q|\le l^2$,
$d(Q)\le l$. In particular
\begin{equation}\label{phase:rare}
 \mu_s^D\{\sigma_z\ne s\}
 \le \sum_{l\ge4}72^l e^{-3Kl/2}
 \le 2\cdot72^4 e^{-6K}\le\omega.
\end{equation}

\subsection{Comparing two domains with a common exterior}
\label{phase:equal}

Let $D,E$ be admissible domains for which \eqref{phase:prior} holds
for the same $s$. Write $\pi_s(D,z)=\mu_s^D\{\sigma_z=s\}$.
If $0\in D\cap E$ and the domains agree on $\|z\|_\infty<m$, then
\begin{equation}\label{phase:decay}
 |\pi_s(D,0)-\pi_s(E,0)|\le \tfrac12 x^{150} e^{-\rho m}.
\end{equation}
We prove this comparison in detail because both the small prefactor
and decay in $m$ enter the continuation argument.

\paragraph{Two copies and marks.}
Sample the two laws independently and pad both configurations to
$U=D\cup E$ by $s$. Group the raw weak terms by their nonempty traces
$Y=S\cap U$, putting $s$ outside $U$. The resulting functions $\psi_Y$
are bounded by $t_Y=\sum_{S\cap U=Y}N_S$, with
\[
 \sum_{Y\ni z}e^{cx d(Y)}t_Y\le x^{168}.
\]
The compensation is constant, and any extra terms on the padded
configuration missing its original domain are also constant. Thus
the random factors in the two copies now use the same finite list
of functions. For each copy and $Y$, conditionally independently
given the spins, make a mark with probability
$1-\exp[-(\psi_Y+t_Y)]\le 3t_Y$. A label $i$ specifies $Y$ and a
copy. Write $Y_i=Y$ and $a_i=3t_Y$. Multiplying the conditional
mass by $e^{\psi_Y}$ gives $e^{-t_Y}$ without a mark and
$e^{-t_Y}(e^{\psi_Y+t_Y}-1)$ with a mark.

In $U$ keep as vertices all seeds $D\mathbin{\triangle}E$, all sites
different from $s$ in either copy, and all sites of marked supports.
Use nearest-neighbor edges between vertices, and make each marked
support a clique. Write $A$ for the set reached from the seeds in
this graph. Interchange the copies at every site of $U\setminus A$,
including absent vertices. Interchange also the two labels on each
support contained in $U\setminus A$. This is an involution, since
the union of defects and the union of marked supports are unchanged.
It preserves the weight. Both fields have the same coefficient and
all changed sites belong to both domains. On a bond crossing the
swap boundary the endpoint outside $A$ must be absent from
the graph, hence equal to $s$ in both copies. External neighbors of
$U$ also agree. No marked support straddles the swap boundary.
Absent labels have constant factors. Thus off $\{0\in A\}$ the
difference of the two pin indicators cancels in expectation.

\paragraph{Deletion before conditioning.}
Write $R_z=\Prob(z\in A)$, and for a set $Y$ put
$N(Y)=\sum_{z\in U:\,{\rm dist}_1(z,Y)\le1}R_z$.
Let $Q$ index a possible outer fill in a specified copy. The following
bounds hold, with $H_Q=\mathbf1_{\{Q\text{ meets a seed}\}}+N(Q)$,
\begin{align}
 \Prob(i\text{ marked},\,Y_i\cap A\ne\varnothing)
      &\le a_i N(Y_i),\label{phase:delmark}\\
 \Prob(Q\text{ outer},\, Q\cap A\ne\varnothing)
      &\le b_Q\left(H_Q+
        \sum_{i:\,Y_i\cap Q\ne\varnothing}a_i N(Y_i)\right).
        \label{phase:delfill}
\end{align}
For the first bound erase the label and rebuild the vertex set.
A path to its support either survives or has a first step that
requires the label. In both cases the reduced graph reaches distance
at most one from the support. Distance zero includes a vertex
shared with another label. This event ignores the erased mark.
Condition on both spin configurations and all other marks, then
use the bound $a_i$ and the fact that restoring the label can only
increase the reached set.

For the second bound erase $Q$ from the graph and erase every label
touching $Q$ in either copy. Rebuild the vertices, retaining the
original seed rule. A path reaching $Q$ either starts in $Q$, comes
within one step of it in the reduced graph, or first requires a
removed marked label whose support is itself within one step of
the reduced reached set. This follows by stopping at the first
removed vertex or removed clique edge. In the last case condition
out that one mark first at cost $a_i$. The reduced event now depends
only on exterior spins and marks missing $Q$. Integrating the latter
marks conditionally leaves a function of the spins outside $Q$ in
the tested copy and of the independent second copy. We can therefore
apply \eqref{phase:conditional}, then restore the erased sites and
labels in the reach bound. This proves \eqref{phase:delfill} without
conditioning a contour estimate on the original reached set.

\paragraph{Exponential estimate.}
Set $F_z=e^{\rho\|z\|_\infty}$, $\mathcal M=\max_{z\in U} R_z/F_z$ and
$\mathcal B(d)=5(1+d)^2e^{\rho(1+d)}$. A support of diameter $d$ contains at
most $(1+d)^2$ sites, so $N(Y)\le \mathcal M F_v \mathcal B(d(Y))$ for any $v\in Y$.
Also $\mathcal B(d)\le40\rho^{-2}e^{2\rho d}$ when $0<\rho\le1/2$, by
$\rho(1+d)\le2e^{\rho d/2}$. Counting both copies yields
\[
 \sum_{i:\,v\in Y_i}a_i \mathcal B(d(Y_i))
 \le 240\rho^{-2}x^{168}=15360 x^{166}=:\mu .
\]
Likewise
\[
 \sum_{Q\ni v} b_Q \mathcal B(d(Q))
 \le 2\sum_{l\ge4}72^l e^{-3Kl/2}\mathcal B(l)\le x^{168}=:\nu.
\]
For the last inequality $\rho\le1/2$ gives a convergent geometric
majorant times a quadratic polynomial for all sufficiently large
$K$, of order $e^{-6K}=X^{6000000}$.
In \eqref{phase:delfill} one has $H_Q\le 2N(Q)$ since seeds
are reached with probability one. Put
$L_Q=\mathcal B(d(Q))\min_{v\in Q}F_v$. Then
$H_Q\le2\mathcal M L_Q$, $\sum_{z\in Q}F_z\le L_Q$ and the touching-label
sum in \eqref{phase:delfill} is at most $\mu \mathcal M L_Q$, by summing the
first incidence bound over $Q$.

A reached nonseed belongs to a marked support or is a defect
covered by an outer fill. Summing the two deletion bounds at that
site now gives
\[
 R_z\le [\mu+(2+\mu)\nu]\mathcal M F_z\le (x^{150}/2)\mathcal M F_z.
\]
Thus a positive maximum occurs at a seed, so $\mathcal M\le e^{-\rho m}$.
The origin is a nonseed. Applying the inequality once more there
proves \eqref{phase:decay}.

\subsection{Closing the diameter induction}\label{phase:continuation}

Pinning a site $v\in D$ to $s$ allows its removal at the exact
logarithmic cost
\begin{equation}\label{phase:pin}
 \log Z_s(D)-\log Z_s(D\setminus\{v\})=
 A_s-\log\pi_s(D,v),\qquad
 A_s=su+\sum_{S\ni v}\frac{\Psi_S(s)}{|S|}.
\end{equation}
In fact the spin configurations extended by $s$ coincide after
removal and so do their broken bonds. Each incident weak term
loses $\Psi_S(s)/|S|$ by \eqref{phase:exponent}. The same identity
holds when its entire intersection with $D$ was $\{v\}$.
Translation invariance makes $A_s$ independent of $v$.

Delete sites in increasing lexicographic order. Just before deleting
$v$, the domain is $D_v=\{w\in D:w\ge_{\rm lex}v\}$. Its complement
is connected because the removed half-plane is connected and meets
the original complement. Let $a_D(v)={\rm dist}_\infty(v,D^c)$.
The translates $D_v-v,E_w-w$ agree on the open square of radius
$\min(a_D(v),a_E(w))$. Under \eqref{phase:prior} for both domains,
the same premise holds for their suffixes. By \eqref{phase:rare}
the pins are at least $1/2$, so twice their absolute difference
bounds the difference of their logarithms. Summing \eqref{phase:pin}
and comparing all pairs of sites gives
\begin{equation}\label{phase:pair}
 \big||E|\log Z_s(D)-|D|\log Z_s(E)\big|
 \le \frac{|E|p(D)+|D|p(E)}8 .
\end{equation}
Indeed at depth $j$ there are at most $p(D)(2j+1)^2$ sites by
the same path to the rim as before. Thus
$\sum_{v\in D}e^{-\rho a_D(v)}\le800p(D)/\rho^3$ for $\rho\le1$, by
summing the geometric series and its first two derivatives.
The coefficient $9600 x^{150}/\rho^3=O(x^{147})$ is already sufficient
using \eqref{phase:decay} and
$e^{-\rho\min(i,j)}\le e^{-\rho i}+e^{-\rho j}$. Choose the cold cutoff
so it is at most $1/8$.

At each diameter $n$ and each color $s$ use the continuous score
\[
 T_s(n)=\max\left(\{-4\}\cup
 \{\min(1,2\Delta_s(D)-p(D)):\,D\text{ admissible},\ d(D)=n\}\right).
\]
There are only finitely many shapes up to translation at fixed
diameter. If all earlier scores of both colors are negative,
\eqref{phase:prior} holds for both colors up through diameter $n$.
Subtracting the two estimates \eqref{phase:pair} gives
\[
 |E|\Delta_s(D)+|D|\Delta_{-s}(E)
 \le (|E|p(D)+|D|p(E))/4
\]
for all such $D,E$. At least one color therefore satisfies
$\Delta_s(D)\le p(D)/4$ for every admissible $D$ through $n$.
For this color all scores through $n$ are at most $-2$.
At either endpoint of the field interval this conclusion holds
for the preferred color $s=\operatorname{sgn}u$. Indeed for a
singleton $E$ the aligned weight gives
$\log Z_s(E)=su+O(x^{168}+e^{-8K+4})$, and the same formula
with $-s$ gives $\Delta_{-s}(E)\ge1=p(E)/4$.

For each color take the open set of fields where for some $n$
its score exceeds $-1$ while all opposite scores through $n$ are
below $-1$. These two open sets are disjoint by comparing witness
diameters. If no field passed every test, the first nonnegative
score at each field and the preceding improvement would cover the
interval by the two sets, with endpoints in different sets.
Connectedness excludes this. Thus a field exists with
$\Delta_s(D)<p(D)/2$ simultaneously for both colors and all
admissible domains.

\subsection{The selected field and the favored side}\label{phase:favored}

Write $u_*=f+h_*$ for a field passing all tests. At this field
\eqref{phase:rare} holds for both colors on every admissible domain.
Using these two laws as trials on squares, Jensen's inequality and
the common limit yield, for every real $t$,
\begin{equation}\label{phase:wedge}
 P(\beta,h_*+t)\ge P(\beta,h_*)+(1-2\omega)|t|.
\end{equation}
Indeed the favorable trial has mean spin within $2\omega$ of
$\operatorname{sgn} t$. Thus $h_*$ is the unique global minimizer.
Joint continuity and boundedness of the selected fields imply
continuity of $h_*(\beta)$ on the cold interval, since every
subsequential limit minimizes at the limiting argument.
For either $s$, summing \eqref{phase:pin} on square suffixes gives
$0\le q(\beta,u_*)-A_s\le-\log(1-\omega)\le2\omega$.
Subtracting the two estimates yields
\begin{equation}\label{phase:location}
 |u_*|=|h_*+f|\le\zeta+3\omega .
\end{equation}

We next show that the estimate $\Delta_s(D)\le p(D)$ holds on the
entire segment in the chosen field interval from $u_*$ in the
direction of increasing $s u$. Induct on $d(D)$, assuming this for
all smaller admissible sets throughout the segment. Relabel $s$
as plus, retaining $s u$ as the field. Draw two independent copies
on $D$, with plus and minus exteriors respectively. Only the plus
copy has the estimate \eqref{phase:conditional} at our disposal.
We compare their magnetizations by a second exchange.

\paragraph{Keeping the exterior information.}
A finite list of common weak factors for the two copies can be
obtained without any limit of marked graphs. Among supports meeting
$D$ take a finite list leaving weighted norm
$\sum_S e^{cx d(S)}N_S\le x^{168}$ in the omitted tail, possible by
\eqref{phase:incidence}. Choose a site $w$ outside $D$ and the union
of the list. Take a finite $U$ containing the list, $w$, and every
site within distance $d(D\cup\{w\})$ of $D$. Keep each support in
$U$ intact. Replace every support leaving $U$ by
$(S\cap D)\cup\{w\}$, feeding the spin at $w$ to all its exterior
arguments. This reduces its diameter and preserves the function on
both constant exteriors. After grouping equal supports the bounds
on $t_Y$ used above persist. Indeed the incident norm cannot increase
except possibly at $w$, and the full incident sum there is bounded by
the tail estimate. Exterior compensation terms are constants.

Use marks on this list as before. Work inside $D$, taking the rim
$R(D)$ and all sites in $D$ of marked supports crossing $D$ as
seeds. The vertices also include the negative spins of either copy
and the sites in $D$ of marked supports. Use the same edges as before,
restricted to $D$. Exchange the two copies off the reached set $A$,
interchanging both labels on every support contained in $D\setminus A$.
Every changed vertex is off the rim. On the cut of $A$ each unchanged
endpoint in $A$ has its neighbor outside $A$ at plus in both copies.
Crossing marks have all their sites in $D$ in the reached set. These
facts give the same weight-preserving involution.

Let $A_0=\E|A|$ and let $P_0,M_0$ be the expected numbers of reached
negative spins in the plus and minus copies. Write $W_0$ for the
expected sum of $|Y_i|$ over marked labels meeting $A$. Unreached
negative spins cancel by the involution, whence
\begin{equation}\label{phase:fieldderiv}
 \frac{d\Delta_s(D)}{d(su)}=2(P_0-M_0),\qquad
 A_0\le p(D)+P_0+M_0+W_0 .
\end{equation}
For deletion use $N$ as before with the sum restricted to $D$,
and put $H_i=\mathbf1_{\{Y_i\ {\rm crosses}\ D\}}+N(Y_i)$.
The bound \eqref{phase:delmark} now has $a_iH_i$ on the right.
Similarly \eqref{phase:delfill} holds for plus fills with
$H_Q=\mathbf1_{\{Q\cap R(D)\ne\varnothing\}}+N(Q)$ and $a_iH_i$
in the sum. In the first-step argument the only new possibility is
that the path starts at a seed supplied by a deleted crossing mark,
paid for by its indicator in $H_i$.

For some $\eta=O(x^{160})\le 1/32$,
\[
 W_0\le C_0:=\sum_i |Y_i|a_i H_i\le \eta(p(D)+A_0).
\]
For the $N$ part, sum first at each reached site, then at its at
most five neighbors including itself. The factor $|Y_i|$ costs
$O(x^{-2})$ by $(1+d)^2e^{-cx d/2}=O(x^{-2})$. The crossing part
uses this same bound and \eqref{phase:boundary} with $c/2$ for
the remaining weight. Thus the two coefficients are respectively
$O(x^{166})$ and $O(x^{164})$. By the cut count,
$\sup_v\sum_{Q\ni v}|Q| b_Q\le\delta=O(e^{-6K})$.
Sum the plus fill bound with weight $|Q|$, counting each possible
rim site, neighbor or site of a touching label separately. This gives
\[
 P_0\le\delta\big(p(D)+5A_0+C_0\big)\le\eta(p(D)+A_0),
\]
taking $6\delta\le\eta$. Hence $A_0\le2(p(D)+M_0)$ and
$d\Delta_s(D)/d(su)\le6\eta p(D)$ by \eqref{phase:fieldderiv}.
Integrating over length at most two from the initial value below
$p(D)/2$ proves the induction step.

\subsection{Regularity away from the minimum}\label{phase:regular}

On any open interval strictly on one side of $h_*$ inside the field
range, take $s$ to be the favored color. Write
\[
 D_n=\{v\in[-n,n]^2\cap\Z^2:v\ge_{\rm lex}0\},\qquad
 q_n=\log Z_s(D_n)-\log Z_s(D_n\setminus\{0\}).
\]
Equations \eqref{phase:decay} and \eqref{phase:pin} imply
$|q_{n+1}-q_n|\le x^{150} e^{-\rho n}$. Their limit is $q$.
Indeed compare the pin at $0$ to each suffix pin in a square $D$
of diameter at most $n$. Agreement holds to depth $a_D(v)$, so
the summation in \eqref{phase:pair} gives
$|\log Z_s(D)-|D|q_n|\le p(D)/8$. First send $n$ to infinity,
then increase the square.

For field derivatives write $g_n=q_{n+1}-q_n$. Its third derivative
is $O((n+1)^6)$ since each of four log sums gives the third centered
moment of a spin sum of size $O((n+1)^2)$. A centered first difference
at width $t=e^{-\rho n/4}$ bounds $|g_n'|$ by
$\|g_n\|_\infty/t+O(t^2(n+1)^6)$, and a centered second difference
bounds $|g_n''|$ by $4\|g_n\|_\infty/t^2+O(t(n+1)^6)$.
Both majorants are summable locally uniformly by taking the norms
on a slightly larger closed interval. Hence $P$ is $C^2$ in the field.
Convexity, \eqref{phase:wedge} and the unit Lipschitz bound give
$|\partial_hP-s|\le2\omega$. In particular this proves uniqueness
of the magnetic jump in the interior of the chosen field range.

In the site and four-cost models take zero probe away from the
minimum. The favored color persists on a neighborhood of $\beta$,
by continuity. On a smaller closed interval $\rho$ has a positive
lower bound $\rho_0$. The analytic estimates in the reduction bound
the exponents in \eqref{phase:exponent} on a common local complex
disk by $O_\beta(|D|)$, since incident terms are summed at most twice
per site including compensation. Cauchy's inequality on a smaller
disk gives the same order for the first two derivatives. On the real
interval the second derivative of the log partition sum is the mean
second derivative of the exponent plus the variance of its first
derivative, hence $O_\beta(|D|^2)$. No nonvanishing assertion on a
complex disk for $Z_s$ is needed. A first difference at width
$e^{-\rho_0n/4}$ now bounds $|\partial_\beta g_n|$ locally by a summable
sequence, using $O_\beta((n+1)^4)$ for the second derivatives.
Together with the differentiable scalar and $2K$ this proves
thermal differentiability. The field argument alone suffices for
the more general endpoint costs.

\paragraph{Strict susceptibility.}
Fix finite $\beta$ and a compact probe interval. On even square
tori condition on the full microscopic letters of one checkerboard
color. The other letters are then independent and each conditional
probability of spin plus lies in $[\epsilon,1-\epsilon]$ for some
$\epsilon>0$ uniform in the torus, boundary letters and probe. This
uses finite costs and the presence of both spin values. The variance
of the total spin divided by volume is at least
$2\epsilon(1-\epsilon)$ by conditional variance. Subtracting
$\epsilon(1-\epsilon)h^2$ leaves each finite pressure convex.
The property passes to the limit, so $\partial_h^2 P$ is strictly
positive wherever the preceding $C^2$ conclusion applies.

\subsection{Temperature secants and the jump size}\label{phase:secants}

Let $\overline P$ denote $P$ minus the differentiable scalar from
the reduction, so $\overline P=q+2K$. For any probability law
$\nu$ on spins in a free square of side $L$, write
$m_\nu,b_\nu,w_\nu(\beta),H_\nu$ for the expected spin sum,
expected sum of $\sigma_i\sigma_j$ over internal bonds, expected sum
of internal weak terms, and entropy, all divided by $L^2$.
The finite free pressure is the maximum over $\nu$ of
\[
  K b_\nu+u m_\nu+w_\nu(\beta)+H_\nu ,
\]
by the finite log-sum inequality. Each pinned law at coexistence
attains this maximum up to $O_\beta(L^{-1})$. Indeed the aligned
internal bond constant restores $2K(1-1/L)$ per site and the
remaining difference of exponents is bounded uniformly by the
surface error following \eqref{phase:boundary}. The maximum and the
score of a fixed law each change by at most the same error per site.
Moreover \eqref{phase:rare} gives
\begin{equation}\label{phase:trial}
 |m_\nu-s|\le2\omega,\qquad
 0\le 2-b_\nu\le 2/L+8\omega ,
\end{equation}
since each disagreeing bond has at least one defective endpoint.
These approximate optimizers suffice. We need no convergence of
the measures themselves.

Let $\beta_2>\beta_1$ be any two cold arguments on the coexistence
curve. Use $\Delta$ for the increase of a function between them.
Take the plus trial at the first and the minus trial at the second.
Testing each at the other point and adding cancels the entropies,
giving
\begin{equation}\label{phase:secant}
 (\Delta u_*)(m_1-m_2)\le J(\Delta\beta)(b_2-b_1)
       +\Delta w_{\nu_2}-\Delta w_{\nu_1}+o_L(1).
\end{equation}
Here $|\Delta w_\nu|\le\zeta(\beta_1)\Delta\beta$ by the mean value theorem
and \eqref{phase:incidence}, with the finite trial fixed. Since $m_1-m_2\ge1$
and both bond densities are in the interval in \eqref{phase:trial}
with $\omega=\omega(\beta_1)$, taking $L\to\infty$ and exchanging
colors for the reverse bound gives
\begin{equation}\label{phase:lip}
 |\Delta u_*|
 \le\big(8J\omega(\beta_1)+2\zeta(\beta_1)\big)\Delta\beta .
\end{equation}
In particular coexistence at both ends of a probe path would require
$\Delta(f+h)=\Delta u_*$. A derivative of $f+h$ of constant sign
and magnitude exceeding this Lipschitz coefficient throughout the
intervening interval rules this out.

\paragraph{Free trial bond deficit.}
At fixed $(\beta,h)$ freeze $u,\Psi$ and replace $K$ by $\kappa$.
The free pressure per site $p_L(\kappa)$ satisfies
\[
 2\kappa(1-1/L)+|u|-\zeta\le p_L(\kappa)
 \le 2\kappa(1-1/L)+|u|+\zeta+
  \frac{\log 2}{L^2}+2\log(1+e^{-2\kappa}).
\]
For the lower bound use a constant spin maximizing the field.
For the upper bound use the fact that one root spin and the set of
disagreeing edges determine the configuration. Sum over all subsets
of edges, including inconsistent ones. If $\nu$ is an optimizer at
$K$, then $b_\nu\ge p_L(K)-p_L(K-1)$ by testing at $K-1$. Hence
\begin{equation}\label{phase:free}
 \limsup_{L\to\infty}(2-b_\nu)\le
 D_\beta:=2\zeta+2\log(1+e^{-2(K-1)})=O(X^{16000}).
\end{equation}

\paragraph{Two one-sided derivatives.}
At a coexistence point on a differentiable probe path $h(\beta)$,
put $V=|f'+h'|$. Constant probe gives the partial derivative case.
The one-sided derivatives exist since the original pressure is
jointly convex and changing the path to its affine tangent makes
an error $o(|\Delta\beta|)$ by the unit probe Lipschitz bound.
Denote their right-minus-left difference by $\mathcal J$. Then
\begin{equation}\label{phase:jump}
 2(1-2\omega)V-8J\omega-2\zeta
 \le\mathcal J\le 2V+JD_\beta+2\zeta .
\end{equation}
Indeed first take $L\to\infty$ at fixed secant widths, then shrink
the widths. For the right secant of $\overline P$ use the trial
pinned at the crossing to the sign of $f'+h'$ (either sign at zero),
obtaining a lower bound $J(2-8\omega)+(1-2\omega)V-\zeta$ in the
limit. For the left secant use the opposite trial there for the
upper bound $2J-(1-2\omega)V+\zeta$. Conversely the free optimizers
at the right endpoints tested at the crossing give an upper bound
$2J+V+\zeta$ on the right derivative. Those at the left endpoints
give a lower bound $J(2-D_\beta)-V-\zeta$ on the left derivative
by \eqref{phase:free} and continuity of its bound. In each case the
interaction estimate follows as in \eqref{phase:secant}. Reinstating
the scalar changes both derivatives by the same amount.

For comparison, the formal proof for the site model uses the
weaker bounds obtained by replacing $\zeta(\beta)$ in
\eqref{phase:lip} and \eqref{phase:jump} by $\zeta(\beta-1)$, and
replacing $2\omega$ in the lower slope factor and $D_\beta$ in the
upper bound of \eqref{phase:jump} by $4\omega$ and
$2X(\beta-1)^{16000}$ respectively, for $V>0$. The fixed shift
allows bounds valid on a neighborhood of the crossing. The
frozen-interaction comparison \eqref{phase:free} and the limiting
arguments above supply the stronger intermediate constants directly.

For instance in a switching cell of the site model all zero-probe
candidates have $t=o(1)$ by \eqref{phase:location} and the sampler
estimates. The interval between any two candidates has the same
property. There $s_n f'=(2aW'(0)+o(1))n^{-A}$ uniformly, since the
derivative of the gate contributes $O(n^{-10000M})$. The coefficient
in \eqref{phase:lip} is $o(n^{-A})$, giving uniqueness once the
endpoint signs give existence. In \eqref{phase:jump} the errors
are again $o(n^{-A})$, yielding the coefficient $4aW'(0)=3a/\sqrt2$.
For the activated models the same tests apply with their respective
field derivatives. The scale comparison for uniqueness always uses
the entire interval between hypothetical candidates.\hfill\(\square\)

\clearpage
\section{Guide to the formalization}\label{lean:guide}

\subsection*{One witness for the main observations}
\begingroup\raggedright
Open
\code{Physics/ThermalRecordPublication.lean} and locate the theorem 
\code{Phase.Article.one_table}. Its first existential
variable is the finite realization of \code{Phase.Record.signs}.
There is no input jump sequence. The realization precedes all
choices of grid, power, target and finite experiment.

\begin{enumerate}
\setlength{\itemsep}{3pt}
\item The function \code{Phase.DataFlip.Publication.ordinaryPressure}
uses \code{Phase.DataFlip.pressureOf}. The horizontal and vertical
energies are the rows and columns of the microscopic table.
The function \code{Phase.ThermalCost.energy} is the difference
of the two one-sided $\beta$-derivatives at zero source.
\item \code{Phase.Scan.TranslateLimit} takes an admissibility
predicate at each coordinate. In the displayed fraction assertion
\code{live} requires \emph{both} bin masses to be positive.
The indices tend to infinity. Passage to an increasing subsequence
and simultaneous convergence on finite sets are immediate.
\item \code{CompleteScans} includes the all-grid two-fraction
constraint and the common-density tail law. \code{FromStart} and
\code{Paired} use rational grid coefficients in either unit.
For the finite experiments the input is eventual validity of the
mesh and the stated precision of the five pressure readings.
\item The last clause uses the successor cost on the same
realization. Thermal and magnetic jumps vanish eventually and the
field derivative is positive. The entropy calculation for the
whole permitted gap interval is in \code{Phase.Scan.Empirical.publication}.
\end{enumerate}\par\endgroup

\subsection*{Independent build}
\noindent Download \leanfile\ from GitHub. Before extracting it, compare
its SHA-256 digest with the value below.

\smallskip\noindent{\small\ttfamily\leanhash}\par\smallskip
\noindent
The project pins Lean and Mathlib to 4.24.0. In a fresh extraction,
with Elan, Git and Python 3 available, run
\begin{quote}\small
\begin{verbatim}
sha256sum --check --quiet SHA256SUMS
lake update
lake exe cache get
lake env python3 recheck.py
\end{verbatim}
\end{quote}
On systems without \code{sha256sum}, use \code{shasum -a 256 -c SHA256SUMS}.
The cache supplies dependencies. The driver recompiles every paper
module with warnings treated as errors. The audit traverses all
imported project declarations, including private and generated
names, and rejects any transitive axiom other than \code{propext},
\code{Classical.choice} and \code{Quot.sound}.

\paragraph{Scope of the release check.}
The 26 December build compiled all 1,740 project modules and
the combined import. The transitive audit of 28,382 declarations
returned exactly those three axioms. The source scan found no proof
placeholders or additional axiom declarations. See
\code{audit/axioms.txt} and \code{audit/source-check.txt}.
The audit includes the finite-table reduction in Theorem~\ref{app:recur}.

\clearpage
\subsection*{Where to check individual statements}
\noindent
Here is one starting point per result. The numbers link to the
statements. Several results combine more than one formal theorem.
For all associated declarations, the inputs to each argument and
the proofs supplying them, see \code{Coverage.md} in the archive.

\medskip
\noindent\begin{tabularx}{\linewidth}{@{}l r X@{}}
\toprule
\textbf{Result}&\textbf{Page}&\textbf{Lean declaration}\\
\midrule
\ref{eq:thmA} & \pageref{eq:thmA} & {\footnotesize\code{Phase.Ordinary.explicit_scales}}\\
\ref{eq:thmB} & \pageref{eq:thmB} & {\footnotesize\code{Phase.Periodic.Integer.computable_realize}}\\
\ref{eq:thmC} & \pageref{eq:thmC} & {\footnotesize\code{Phase.FullRange.theorem_C}}\\
\addlinespace[3pt]
\ref{act:sharp} & \pageref{act:sharp} & {\footnotesize\code{Phase.DataFlip.Publication.every_word_iff}}\\
\ref{act:power} & \pageref{act:power} & {\footnotesize\code{Phase.DataFlip.Jump.Model.sharp_original}}\\
\addlinespace[3pt]
\ref{scan:main} & \pageref{scan:main} & {\footnotesize\code{Phase.Article.one_table}}\\
\ref{scan:historic} & \pageref{scan:historic} & {\footnotesize\code{Phase.Record.suite}}\\
\ref{scan:collapse} & \pageref{scan:collapse} & {\footnotesize\code{Phase.ThermalCost.unit_change}}\\
\ref{scan:joint} & \pageref{scan:joint} & {\footnotesize\code{Phase.Scan.Empirical.single_joint_table}}\\
\addlinespace[3pt]
\ref{pr:main} & \pageref{pr:main} & {\footnotesize\code{Phase.Stencil.Test.uniform}}\\
\addlinespace[3pt]
\ref{inv:both} & \pageref{inv:both} & {\footnotesize\code{Phase.DataFlip.Critical.Sharp.heat_limit_iff}}\\
\ref{inv:joint} & \pageref{inv:joint} & {\footnotesize\code{Phase.DataFlip.Publication.joint_heat}}\\
\ref{inv:indexed} & \pageref{inv:indexed} & {\footnotesize\code{Phase.Indexed.finite_observations}}\\
\addlinespace[3pt]
\ref{spec:decode} & \pageref{spec:decode} & {\footnotesize\code{Phase.DataFlip.ThermalDecode.direction_from_position}}\\
\ref{spec:realize} & \pageref{spec:realize} & {\footnotesize\code{Phase.DataFlip.ThermalDecode.Scale.forward}}\\
\addlinespace[3pt]
\ref{env:scalar} & \pageref{env:scalar} & {\footnotesize\code{Phase.DataFlip.ThermalDecode.Scale.integer_region}}\\
\ref{env:effective} & \pageref{env:effective} & {\footnotesize\code{Phase.DataFlip.ThermalDecode.Scale.Effective.table}}\\
\addlinespace[3pt]
\ref{sp:endpoint} & \pageref{sp:endpoint} & {\footnotesize\code{Phase.ThermalGaps.Diagonal.physical}}\\
\ref{sp:heat} & \pageref{sp:heat} & {\footnotesize\code{Phase.ThermalGaps.Heat.sparse_heat}}\\
\addlinespace[3pt]
\ref{ext:main} & \pageref{ext:main} & {\footnotesize\code{Phase.ThermalGaps.ordinary_extinction}}\\
\addlinespace[3pt]
\ref{ro:readout} & \pageref{ro:readout} & {\footnotesize\code{Phase.Readout.ten}}\\
\ref{ro:resolution} & \pageref{ro:resolution} & {\footnotesize\code{Phase.Readout.Response.theorem_one}}\\
\ref{ro:scan} & \pageref{ro:scan} & {\footnotesize\code{Phase.ReadoutProfile.equation_four}}\\
\ref{app:recur} & \pageref{app:recur} & {\footnotesize\code{Phase.Recurrence.recurrent_jumps}}\\
\bottomrule
\end{tabularx}

\paragraph{From an index to the two bond tables (Theorem~\ref{app:recur}).}
A letter has a fixed shape and up to three instruction labels, for the
true symbol and its two copies. For a pair of letters one update can
introduce zero or a successor. It suffices to test endpoints and equality
among six labels, their clipped successors and zero. The short-input
lookup stabilizes for long preambles. These finite tests give primitive
recursive tables (\code{Phase.Recurrence.finite_reduction}).
The halting example is \code{Phase.Recurrence.nonhalting_tables}.

\paragraph{Scope of the check.}
The 24 groups cover Parts I and II and Appendix A. A separate index
lists 213 declarations supporting the supplement. Matching prose to
formal statements requires judgment. Literature comparisons, physical
interpretations, the alternative estimate in Section~\ref{sec:pressure}
and sharper intermediate bounds at the end of Section~\ref{phase:section}
are outside the audit. The formal readout uses the analytic curvature bound.

\end{document}